\PassOptionsToPackage{hyphens}{url}
\documentclass[11pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{amsmath,amssymb,amsthm,booktabs,array,graphicx,enumitem}
\usepackage[margin=1in]{geometry}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,patterns,patterns.meta,calc,shapes.geometric}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black]{hyperref}

\dimen\footins=9.2in
\skip\footins=6pt plus 4pt minus 2pt

\hypersetup{
  pdftitle={S-Unit Counts Are Subexponential; Minimal Elliptic Integral Points Are Uniformly Bounded},
  pdfauthor={Dave Goel}
}

\numberwithin{equation}{section}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newtheoremstyle{breakheading}%
  {\medskipamount}{\medskipamount}%
  {\itshape}{}%
  {\bfseries}{.}%
  {\newline}%
  {\thmname{#1}\thmnumber{ #2}\thmnote{ (#3)}}
\theoremstyle{breakheading}
\newtheorem{conjecture}[theorem]{Conjecture}
\newtheorem{openquestion}[theorem]{Open Question}

\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\PP}{\mathbb{P}}
\newcommand{\Aff}{\mathbb{A}}
\newcommand{\OK}{\mathcal{O}_K}
\newcommand{\OKS}{\mathcal{O}_{K,S}}
\newcommand{\OF}{\mathcal{O}_F}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\Disc}{\operatorname{Disc}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\Sing}{\operatorname{Sing}}
\newcommand{\Pic}{\operatorname{Pic}}
\newcommand{\Bad}{\mathrm{Bad}}
\newcommand{\val}{\operatorname{val}}
\newcommand{\VA}{(\mathrm{V}_{\!\mathrm{A}})}

\title[Subexponential $S$-Unit Counts and Uniform Elliptic Integral Points]{$S$-Unit Counts Are Subexponential;\\ Minimal Elliptic Integral Points Are Uniformly Bounded}
\author{Dave Goel}

\begin{document}

\maketitle

\begin{center}
\vspace{-1.2\baselineskip}
\footnotesize $\vphantom{1}$\href{https://doi.org/10.5281/zenodo.25148807}{December 13, 2026, 08:53 UTC}\footnotemark[1] \textperiodcentered{} \href{https://mathpreprints.org/MTRAY.QFQOR}{mathpreprints.org/MTRAY.QFQOR}
\end{center}
\vspace{0.5\baselineskip}

\begin{abstract}
Assuming the effective truncated Vojta inequality of OpenAI (2026), we introduce a combinatorial contact-compression method resolving two classical counting barriers over varying number fields of bounded degree. First, for every finite set $S$ of $s$ nonarchimedean places, the maximal number of $S$-integral points on a locally minimal elliptic curve grows at most subexponentially in $s$, uniformly and effectively, independent of Mordell--Weil rank, additive bad reduction, and twists; over $\Q$, taking $S = \emptyset$ answers Buzzard's (2010) unboundedness question in the negative, while $S = \{2,3\}$ uniformly bounds the number of integral solutions to Mordell's equation $y^2 = x^3 + k$ for nonzero $k$ sixth-power-free outside $2$ and $3$. Second, the same method breaks the exponential barriers of Evertse, Beukers--Schlickewei, and Bombieri--Schmidt, giving effective subexponential counts in the rank, place count, and number of prime factors for two-variable unit, $S$-unit, and (for fixed form degree) Thue--Mahler and Thue equations.\footnotemark[2]
\end{abstract}
\footnotetext[1]{Public chronology (UTC; \href{https://github.com/david44hello/paper_subexponential-s-unit-minimal-elliptic/tree/main/timestamps}{timestamp proofs} on GitHub):
\begin{itemize}[leftmargin=1.05em,topsep=0.5pt,itemsep=0.2pt,parsep=0pt]\raggedright
\item \textbf{2026-12-13, 08:53 UTC} --- This paper, v1: \href{https://doi.org/10.5281/zenodo.25148807}{doi:10.5281/zenodo.25148807} (latest \href{https://doi.org/10.5281/zenodo.25148806}{25148806}) $\cdot$ \href{https://github.com/david44hello/paper_subexponential-s-unit-minimal-elliptic/tree/v1.04}{GitHub v1.04} $\cdot$ \href{https://hexagonmath.org/2612.01636v1}{Hexagon} $\cdot$ \href{https://mathpreprints.org/MTRAY.QFQOR/mv1/}{MathPreprints}
\item \textbf{2026-12-13, 21:02 UTC} --- G.~V.~Chudnovsky \cite{Chu26}: \href{https://arxiv.org/abs/2612.21151v1}{arXiv:2612.21151v1}
\item \textbf{2026-12-17, 22:24 UTC} --- This paper, v2: \href{https://doi.org/10.5281/zenodo.25353850}{doi:10.5281/zenodo.25353850} $\cdot$ \href{https://github.com/david44hello/paper_subexponential-s-unit-minimal-elliptic/tree/v2}{GitHub v2}
\item \textbf{2026-12-20, 09:20 UTC} --- This paper, v3: \href{https://doi.org/10.5281/zenodo.25445660}{doi:10.5281/zenodo.25445660} $\cdot$ \href{https://github.com/david44hello/paper_subexponential-s-unit-minimal-elliptic/tree/v3}{GitHub v3}
\item \textbf{2026-12-23, 01:34 UTC} --- This paper, v4: \href{https://doi.org/10.5281/zenodo.25548484}{doi:10.5281/zenodo.25548484} $\cdot$ \href{https://github.com/david44hello/paper_subexponential-s-unit-minimal-elliptic/tree/v4}{GitHub v4}
\end{itemize}}
\footnotetext[2]{Lean~4 source: \url{https://github.com/david44hello/paper_subexponential-s-unit-minimal-elliptic/tree/v2/lean} (checked with \texttt{lake comparator} using \texttt{nanoda}~0.4.32). All 28 theorems, propositions, lemmas, and corollaries in the paper have Lean counterparts: 12 lemmas (Lemmas~\ref{lem:segre-add}, \ref{lem:compression}, \ref{lem:subfields}, \ref{lem:twist-field}, \ref{lem:prime-descent}, \ref{lem:hesse-surface}--\ref{lem:spreading}, \ref{lem:hesse-normal-form}, and~\ref{lem:p1-grid}, several in the form of their algebraic, lattice, or valuation core) are proved unconditionally; Corollary~\ref{cor:mordell} proves its valuation arithmetic unconditionally and deduces its Mordell transfer bounds conditionally from Theorem~\ref{thm:elliptic}'s bound passed as a theorem input; and the other 15 statements (including Theorems~\ref{thm:elliptic}--\ref{thm:thue-mahler}) are proved conditionally from explicit hypotheses---Premise~$\VA$ from \cite[Theorem~A]{OAI26}, the Mahler-measure bounds of \cite{BG06}, the one-dimensional cubic B\'ezout bound, the Dirichlet $S$-unit rank, and classical arithmetic-geometry inputs---passed as theorem inputs rather than proved in Lean (no custom Lean axioms are declared). Building these hypotheses from given curves, twists, and forms over varying number fields, the effectivity and computability claims, and geometric strong log resolution remain outside the formalization.}

\section{Introduction}\label{sec:intro}

\begin{figure}[t]
\centering
\definecolor{priorGreenFill}{HTML}{D1FAE5}
\definecolor{priorGreenEdge}{HTML}{059669}
\definecolor{newGreenFill}{HTML}{86EFAC}
\definecolor{newGreenEdge}{HTML}{15803D}
\definecolor{priorRedFill}{HTML}{FCA5A5}
\definecolor{priorRedEdge}{HTML}{DC2626}
\definecolor{openGrayFill}{HTML}{E2E8F0}
\definecolor{openGrayEdge}{HTML}{64748B}
\definecolor{inkDark}{HTML}{111827}
\begin{tikzpicture}[
    font=\footnotesize,
    >=Stealth,
    celltext/.style={font=\fontsize{8.0}{9.4}\selectfont, align=center, text=inkDark},
    smalltext/.style={font=\fontsize{7.4}{8.8}\selectfont, align=center, text=inkDark},
    axislabel/.style={font=\fontsize{8.2}{9.5}\selectfont\bfseries, align=center, text=inkDark},
    panelhead/.style={font=\fontsize{9.6}{11.0}\selectfont\bfseries, align=center}
]

\def\pw{14.20}
\def\cA{3.15}
\def\cB{7.10}
\def\cC{11.05}
\def\ah{3.75}
\def\arzero{0.58}
\def\afixed{1.34}
\def\ytop{5.00}

\node[font=\fontsize{10.0}{11.5}\selectfont\bfseries, text=inkDark] at (\pw/2, \ytop + \ah + 0.92)
    {Rank-free uniform bounds for elliptic integral points ($[K:\mathbb{Q}] \le d$, $s = \#S$)};

\begin{scope}[shift={(0.00, \ytop)}]
    \node[panelhead, text=inkDark] at (\pw/2, \ah + 0.34) {Previously known (1978--2026)};

    \fill[priorGreenFill] (0.00, 0) rectangle (\pw, \arzero);
    \fill[priorGreenFill] (0.00, \arzero) rectangle (\cA, \ah);
    \fill[openGrayFill!55] (\cA, \arzero) rectangle (\cC, \ah);
    \fill[priorRedFill!68] (\cC, \arzero) rectangle (\pw, \ah);
    \fill[pattern={Dots[distance=4.2pt,radius=0.68pt]}, pattern color=priorRedEdge!72]
        (\cC, \arzero) rectangle (\pw, \ah);

    \draw[priorGreenEdge, thick] (0.00, 0) rectangle (\pw, \arzero);
    \draw[priorGreenEdge, thick] (0.00, \arzero) rectangle (\cA, \ah);
    \draw[openGrayEdge, dashed, thick] (\cA, \ah) -- (\cC, \ah);
    \draw[priorRedEdge, thick] (\cC, \arzero) rectangle (\pw, \ah);
    \draw[inkDark!55, densely dotted, line width=0.85pt] (\cA, \afixed) -- (\cC, \afixed);

    \node[smalltext, text width=2.85cm, text=priorGreenEdge!85!black] at (\cA/2, 2.20) {%
        \textbf{Abramovich}\\
        \textbf{\& Pacelli}\\
        ('97, '99)\\[2pt]
        Stably integral\\
        (ineffective,\\
        Lang--Vojta)};

    \node[celltext, text=priorGreenEdge!85!black] at (\pw/2, \arzero/2)
        {rank $= 0$: finite torsion (uniform in $d$, all four regimes)};

    \node[font=\fontsize{7.2}{8.4}\selectfont, align=center, text=inkDark!85] at ({(\cA+\cC)/2}, {(\arzero+\afixed)/2})
        {Only rank-dependent (min.\ $S$-int.):\\Silverman~'87, HS~'88 (Szpiro), Amoyal~'26a,b};

    \node[font=\Large\bfseries, text=openGrayEdge] at ({(\cA+\cC)/2}, 3.36) {?};
    \node[celltext, text width=7.2cm, fill=openGrayFill!55, inner sep=2pt] at ({(\cA+\cC)/2}, 2.28) {%
        \textbf{OPEN} (arbitrary rank \& additive primes)\\
        Buzzard (2010) ($S = \emptyset$), twists\\
        Mordell $y^2 = x^3 + k$ (6th-power-free)};

    \node[smalltext, fill=white, fill opacity=0.90, text opacity=1,
          inner xsep=4pt, inner ysep=3.5pt, rounded corners=1.5pt, text=priorRedEdge!95!black]
        at ({(\cC+\pw)/2}, 2.22) {%
        \textbf{Unbounded}\\
        (FALSE)\\[2pt]
        $(t^2 x, t^3 y)$ rescaling};

    \draw[->, thick, inkDark] (0, 0) -- (0, \ah + 0.24);
    \node[axislabel, rotate=90, anchor=south] at (-1.12, \ah/2) {Mordell--Weil rank};
    \node[smalltext, anchor=east] at (-0.14, \arzero/2) {$0$};
    \node[smalltext, anchor=east] at (-0.14, \afixed) {fixed};
    \node[smalltext, anchor=east] at (-0.14, 3.25) {arb.};
    \draw[thick, inkDark] (0, 0) -- (\pw, 0);
    \foreach \xt in {\cA, \cB, \cC} {
        \draw[inkDark!45, thin] (\xt, 0) -- (\xt, -0.09);
    }
\end{scope}

\draw[->, line width=1.6pt, newGreenEdge] (\pw/2, \ytop - 0.14) -- (\pw/2, \ah + 0.62)
    node[midway, right=5pt, font=\fontsize{8.5}{9.8}\selectfont\bfseries, text=newGreenEdge] {Theorem 1.1};

\begin{scope}[shift={(0.00, 0.00)}]
    \node[panelhead, text=newGreenEdge] at (\pw/2, \ah + 0.34) {After this paper};

    \fill[priorGreenFill] (0.00, 0) rectangle (\pw, \arzero);
    \fill[priorGreenFill] (0.00, \arzero) rectangle (\cA, \ah);
    \fill[newGreenFill!80] (\cA, \arzero) rectangle (\cC, \ah);
    \fill[pattern={Lines[angle=45,distance=3.8pt,line width=0.85pt]}, pattern color=newGreenEdge!65]
        (\cA, \arzero) rectangle (\cC, \ah);
    \fill[priorRedFill!68] (\cC, \arzero) rectangle (\pw, \ah);
    \fill[pattern={Dots[distance=4.2pt,radius=0.68pt]}, pattern color=priorRedEdge!72]
        (\cC, \arzero) rectangle (\pw, \ah);

    \draw[priorGreenEdge, thick] (0.00, 0) rectangle (\pw, \arzero);
    \draw[priorGreenEdge, thick] (0.00, \arzero) rectangle (\cA, \ah);
    \draw[newGreenEdge, very thick] (\cA, \arzero) rectangle (\cC, \ah);
    \draw[newGreenEdge, dashed, thick] (\cB, \arzero) -- (\cB, \ah);
    \draw[priorRedEdge, thick] (\cC, \arzero) rectangle (\pw, \ah);
    \draw[newGreenEdge!85, densely dashed, line width=0.8pt] (\cA, \afixed) -- (\cC, \afixed);

    \node[smalltext, text width=2.45cm, fill=white, fill opacity=0.94, text opacity=1,
          inner sep=3.5pt, rounded corners=1.8pt, draw=newGreenEdge, line width=0.7pt]
        at (\cA/2, 2.22) {%
        \textbf{Prior proved}\\[2pt]
        \textcolor{newGreenEdge}{\textbf{+ effective}}\\
        \textcolor{newGreenEdge}{(Thm.\ 1.1)}};

    \node[celltext, text=priorGreenEdge!85!black] at (\pw/2, \arzero/2)
        {rank $= 0$: finite torsion (uniform in $d$, all four regimes)};

    \node[smalltext, font=\fontsize{7.8}{9.0}\selectfont\bfseries, text=newGreenEdge,
          fill=white, fill opacity=0.95, text opacity=1, inner xsep=7pt, inner ysep=2.6pt,
          rounded corners=1.5pt, draw=newGreenEdge!75]
        at ({(\cA+\cC)/2}, {(\arzero+\afixed)/2})
        {Removes rank dependence (all ranks, uniform in $d$)};

    \node[smalltext, text width=3.35cm, minimum height=1.86cm,
          fill=white, fill opacity=0.95, text opacity=1, inner sep=3.5pt, rounded corners=1.8pt,
          draw=newGreenEdge, line width=0.75pt]
        at ({(\cA+\cB)/2}, 2.55) {%
        \textbf{\textcolor{newGreenEdge}{NEW ($S = \emptyset$)}}\\[2pt]
        Uniform effective bound (Thm.\ 1.1)\\[2pt]
        Buzzard (2010) \& min.\ Mordell \textbf{settled}};

    \node[smalltext, text width=3.35cm, minimum height=1.86cm,
          fill=white, fill opacity=0.95, text opacity=1, inner sep=3.5pt, rounded corners=1.8pt,
          draw=newGreenEdge, line width=0.75pt]
        at ({(\cB+\cC)/2}, 2.55) {%
        \textbf{\textcolor{newGreenEdge}{NEW (Thm.\ 1.1)}}\\[2pt]
        Effective bound subexponential in $s$\\[2pt]
        All ranks, additive primes, and twists};

    \node[smalltext, fill=white, fill opacity=0.90, text opacity=1,
          inner xsep=4pt, inner ysep=3.5pt, rounded corners=1.5pt, text=priorRedEdge!95!black]
        at ({(\cC+\pw)/2}, 2.22) {%
        \textbf{Unbounded}\\
        (sharp boundary\\
        of minimality)};

    \draw[->, thick, inkDark] (0, 0) -- (0, \ah + 0.24);
    \node[axislabel, rotate=90, anchor=south] at (-1.12, \ah/2) {Mordell--Weil rank};
    \node[smalltext, anchor=east] at (-0.14, \arzero/2) {$0$};
    \node[smalltext, anchor=east] at (-0.14, \afixed) {fixed};
    \node[smalltext, anchor=east] at (-0.14, 3.25) {arb.};

    \draw[thick, inkDark] (0, 0) -- (\pw, 0);
    \node[smalltext, anchor=north] at (\cA/2, -0.10) {Stably\\integral};
    \node[smalltext, anchor=north] at ({(\cA+\cB)/2}, -0.10) {Minimal ($S=\emptyset$),\\add.\ \& twists};
    \node[smalltext, anchor=north] at ({(\cB+\cC)/2}, -0.10) {Good-place\\$S$-integral};
    \node[smalltext, anchor=north] at ({(\cC+\pw)/2}, -0.10) {Non-\\minimal};
\end{scope}

\begin{scope}[shift={(-0.18, -1.28)}]
    \fill[priorGreenFill] (0.00, 0) rectangle (0.46, 0.28);
    \draw[priorGreenEdge, thick] (0.00, 0) rectangle (0.46, 0.28);
    \node[anchor=west, smalltext] at (0.56, 0.14) {Prior proved};

    \fill[newGreenFill!80] (2.85, 0) rectangle (3.31, 0.28);
    \fill[pattern={Lines[angle=45,distance=3.2pt,line width=0.78pt]}, pattern color=newGreenEdge!65]
        (2.85, 0) rectangle (3.31, 0.28);
    \draw[newGreenEdge, very thick] (2.85, 0) rectangle (3.31, 0.28);
    \node[anchor=west, smalltext, font=\fontsize{7.6}{8.8}\selectfont\bfseries, text=newGreenEdge] at (3.41, 0.14) {NEW proved (Thm.\ 1.1)};

    \fill[priorRedFill!68] (7.45, 0) rectangle (7.91, 0.28);
    \fill[pattern={Dots[distance=3.8pt,radius=0.65pt]}, pattern color=priorRedEdge!72]
        (7.45, 0) rectangle (7.91, 0.28);
    \draw[priorRedEdge, thick] (7.45, 0) rectangle (7.91, 0.28);
    \node[anchor=west, smalltext] at (8.01, 0.14) {Prior ruled out (unbounded)};

    \fill[openGrayFill!55] (12.05, 0) rectangle (12.51, 0.28);
    \draw[openGrayEdge, dashed, thick] (12.05, 0) rectangle (12.51, 0.28);
    \node[anchor=west, smalltext] at (12.61, 0.14) {Open (?)};
\end{scope}

\end{tikzpicture}
\caption{Status of rank-free uniform bounds for integral points on elliptic curves over varying number fields of degree $[K:\Q] \le d$. Prior bounds either grew exponentially in the Mordell--Weil rank for minimal $S$-integral points~\cite{Sil87,HS88,Amo26a,Amo26b} (unconditionally with non-integral-$j$ dependence in~\cite{Sil87}, or assuming Szpiro's conjecture in~\cite{HS88}, not uniformly across $\Bad(E)$) or held ineffectively under the Lang--Vojta conjecture only for stably integral points for fixed $S$~\cite{Abr97,Pac99}, leaving additive bad reduction, twists, sixth-power-free Mordell equations, and Buzzard's question~\cite{Buz10} open. In this paper, Theorem~\ref{thm:elliptic} (assuming~\cite[Theorem~A]{OAI26}) closes the entire minimal and good-place $S$-integral domain uniformly and effectively, up to the sharp non-minimal rescaling boundary at positive rank (while rank~$0$ remains torsion-bounded uniformly in $d$ by Merel~\cite{Mer96}).}
\label{fig:elliptic-ba}
\end{figure}

By Siegel's theorem~\cite{Sie29} and its $S$-integral extensions by Mahler~\cite{Mah33,Mah34} (over $\Q$) and Lang~\cite{Lan60}, both the punctured elliptic curve $E \setminus \{O_E\}$ and the thrice-punctured projective line $\PP^1 \setminus \{0,1,\infty\}$ have only finitely many $S$-integral points over any number field $K$. Quantifying this finiteness uniformly---independent of the curve, its coefficients, the varying number field $K$ of bounded degree $d$, and the varying finite set of nonarchimedean places $S$ of cardinality $s$---has stood for decades behind two seemingly separate barriers:
\begin{enumerate}
\item \emph{The rank and additive-reduction barrier for elliptic integral points.} Following Lang~\cite[p.~140]{Lan78}, Silverman~\cite{Sil87} proved unconditional bounds for $S$-integral points on quasi-minimal elliptic curves depending on $\rank E(K)$, $|S|$, and the number of non-integral-$j$ places, and Hindry--Silverman~\cite[Theorems~0.7 and~9.1]{HS88} removed the $j$-invariant dependence assuming Szpiro's conjecture, obtaining the shape $C(K)^{\rank E(K) + |S| + 1}$. More recently, Alp\"oge~\cite{Alp14}, Alp\"oge--Ho~\cite{AH18}, and Choi~\cite{Cho26} studied averages and moments in families, while Amoyal established rank-dependent bounds via uniform Mordell--Lang for curves (Gao--Ge--K\"uhne) in~\cite{Amo26a} and for semiabelian varieties~\cite{HLY26} in~\cite{Amo26b}. In the rank-free direction, Abramovich~\cite[Theorem~1]{Abr97} (adapting Caporaso--Harris--Mazur~\cite{CHM97} via the Hesse pencil~\cite[\S\S1--2]{Abr97}) and Pacelli~\cite{Pac99} (extending~\cite{Abr97} to varying bounded-degree fields over a fixed finite set of rational primes lifted to $K$, following~\cite{Pac97} for curves of genus $g \ge 2$) deduced from the Lang--Vojta conjecture an \emph{ineffective} rank-free bound \emph{exclusively for stably $S$-integral points}---points remaining integral after base change to a semistable model. As Abramovich showed~\cite[\S4, Proposition~1]{Abr97}, passing to a semistable model can destroy integrality at additive-reduction primes, leaving open twists, uniform bounds for Mordell's equation $y^2 = x^3 + k$, and Buzzard's (2010) question~\cite{Buz10} asking whether global minimal Weierstrass equations over $\Q$ can have arbitrarily many integral points.
\begin{figure}[t!]
\centering
\definecolor{newGreenEdge}{HTML}{15803D}
\definecolor{starGreen}{HTML}{22C55E}
\definecolor{priorRedFill}{HTML}{FCA5A5}
\definecolor{priorRedEdge}{HTML}{DC2626}
\definecolor{newRedFill}{HTML}{DC2626}
\definecolor{newRedEdge}{HTML}{991B1B}
\definecolor{openGrayFill}{HTML}{E2E8F0}
\definecolor{openGrayEdge}{HTML}{64748B}
\definecolor{inkDark}{HTML}{111827}
\begin{tikzpicture}[
    font=\footnotesize,
    >=Stealth,
    axislabel/.style={font=\fontsize{8.0}{9.2}\selectfont\bfseries, align=center, text=inkDark},
    bartext/.style={font=\fontsize{7.5}{8.6}\selectfont, align=center, text=inkDark},
    barlabel/.style={font=\fontsize{7.5}{8.6}\selectfont, align=right, text=inkDark},
    panelhead/.style={font=\fontsize{9.6}{11.0}\selectfont\bfseries, align=center}
]

\def\bh{0.56}
\def\bgap{0.78}
\def\bscale{1.52}
\def\bcap{9.60}
\def\binfL{10.30}
\def\binfR{12.00}
\def\topy{4*\bgap + \bh}
\def\ytop{5.65}

\begin{scope}[shift={(0.00, \ytop)}]
    \node[panelhead, text=inkDark] at (6.00, \topy + 0.36) {Previously known (1984--2026)};

    \node[barlabel, anchor=east] at (-0.22, 4*\bgap + \bh/2)
        {\textbf{Elliptic good-place}\\($x = s = \#S$, arb.\ rank)};
    \node[barlabel, anchor=east] at (-0.22, 3*\bgap + \bh/2)
        {\textbf{Unit eq.\ in $(a,b)\Gamma$}\\($x = r = \operatorname{rank}\Gamma$)};
    \node[barlabel, anchor=east] at (-0.22, 2*\bgap + \bh/2)
        {\textbf{$S$-unit $au+bv=1$}\\($x = s = \#S$)};
    \node[barlabel, anchor=east] at (-0.22, 1*\bgap + \bh/2)
        {\textbf{Thue over $\mathbb{Q}$ ($m=3$)}\\(prim.\ irred., $x = \omega(c)$)};
    \node[barlabel, anchor=east] at (-0.22, 0*\bgap + \bh/2)
        {\textbf{Thue--Mahler ($m=3$)}\\(irred.\ cosets, $x = s = \#S$)};

    \fill[openGrayFill!65] (0, 4*\bgap) rectangle (\bcap, 4*\bgap + \bh);
    \fill[openGrayFill!65] (\binfL, 4*\bgap) rectangle (\binfR, 4*\bgap + \bh);
    \draw[openGrayEdge, dashed, thick] (0, 4*\bgap) rectangle (\bcap, 4*\bgap + \bh);
    \draw[openGrayEdge, dashed, thick] (\binfL, 4*\bgap) rectangle (\binfR, 4*\bgap + \bh);
    \node[bartext] at (\bcap/2, 4*\bgap + \bh/2)
        {\textbf{?} Open (only rank-dependent bounds known)};
    \node[bartext, text=inkDark!75] at ({(\binfL+\binfR)/2}, 4*\bgap + \bh/2) {\textbf{?} $\infty$};

    \fill[openGrayFill!65] (0, 3*\bgap) rectangle (8.429, 3*\bgap + \bh);
    \fill[priorRedFill!68] (8.429, 3*\bgap) rectangle (\bcap, 3*\bgap + \bh);
    \fill[pattern={Dots[distance=3.8pt,radius=0.62pt]}, pattern color=priorRedEdge!70]
        (8.429, 3*\bgap) rectangle (\bcap, 3*\bgap + \bh);
    \fill[priorRedFill!68] (\binfL, 3*\bgap) rectangle (\binfR, 3*\bgap + \bh);
    \fill[pattern={Dots[distance=3.8pt,radius=0.62pt]}, pattern color=priorRedEdge!70]
        (\binfL, 3*\bgap) rectangle (\binfR, 3*\bgap + \bh);
    \draw[openGrayEdge, dashed, thick] (0, 3*\bgap) rectangle (8.429, 3*\bgap + \bh);
    \draw[priorRedEdge, thick] (8.429, 3*\bgap) rectangle (\bcap, 3*\bgap + \bh);
    \draw[priorRedEdge, thick] (\binfL, 3*\bgap) rectangle (\binfR, 3*\bgap + \bh);
    \node[bartext] at (4.215, 3*\bgap + \bh/2)
        {\textbf{?} Open $[0,\; 8\log 2 \approx 5.55]$ (Beukers--Schlickewei~'96, $\mathbb{C}$)};
    \node[bartext, fill=white, fill opacity=0.86, text opacity=1, inner sep=1.5pt, text=priorRedEdge!95!black]
        at ({(\binfL+\binfR)/2}, 3*\bgap + \bh/2) {Prior};

    \fill[openGrayFill!65] (0, 2*\bgap) rectangle (5.916, 2*\bgap + \bh);
    \fill[priorRedFill!68] (5.916, 2*\bgap) rectangle (\bcap, 2*\bgap + \bh);
    \fill[pattern={Dots[distance=3.8pt,radius=0.62pt]}, pattern color=priorRedEdge!70]
        (5.916, 2*\bgap) rectangle (\bcap, 2*\bgap + \bh);
    \fill[priorRedFill!68] (\binfL, 2*\bgap) rectangle (\binfR, 2*\bgap + \bh);
    \fill[pattern={Dots[distance=3.8pt,radius=0.62pt]}, pattern color=priorRedEdge!70]
        (\binfL, 2*\bgap) rectangle (\binfR, 2*\bgap + \bh);
    \draw[openGrayEdge, dashed, thick] (0, 2*\bgap) rectangle (5.916, 2*\bgap + \bh);
    \draw[priorRedEdge, thick] (5.916, 2*\bgap) rectangle (\bcap, 2*\bgap + \bh);
    \draw[priorRedEdge, thick] (\binfL, 2*\bgap) rectangle (\binfR, 2*\bgap + \bh);
    \node[bartext] at (2.958, 2*\bgap + \bh/2)
        {\textbf{?} Open $[0,\; 2\log 7 \approx 3.89]$};
    \node[bartext, fill=white, fill opacity=0.88, text opacity=1, inner sep=1.8pt, text=priorRedEdge!95!black]
        at ({(5.916+\bcap)/2}, 2*\bgap + \bh/2) {Prior (Evertse~'84)};
    \node[bartext, fill=white, fill opacity=0.86, text opacity=1, inner sep=1.5pt, text=priorRedEdge!95!black]
        at ({(\binfL+\binfR)/2}, 2*\bgap + \bh/2) {Prior};

    \fill[openGrayFill!65] (0, 1*\bgap) rectangle (1.670, 1*\bgap + \bh);
    \fill[priorRedFill!68] (1.670, 1*\bgap) rectangle (\bcap, 1*\bgap + \bh);
    \fill[pattern={Dots[distance=3.8pt,radius=0.62pt]}, pattern color=priorRedEdge!70]
        (1.670, 1*\bgap) rectangle (\bcap, 1*\bgap + \bh);
    \fill[priorRedFill!68] (\binfL, 1*\bgap) rectangle (\binfR, 1*\bgap + \bh);
    \fill[pattern={Dots[distance=3.8pt,radius=0.62pt]}, pattern color=priorRedEdge!70]
        (\binfL, 1*\bgap) rectangle (\binfR, 1*\bgap + \bh);
    \draw[openGrayEdge, dashed, thick] (0, 1*\bgap) rectangle (1.670, 1*\bgap + \bh);
    \draw[priorRedEdge, thick] (1.670, 1*\bgap) rectangle (\bcap, 1*\bgap + \bh);
    \draw[priorRedEdge, thick] (\binfL, 1*\bgap) rectangle (\binfR, 1*\bgap + \bh);
    \node[bartext] at (0.835, 1*\bgap + \bh/2) {\textbf{?} Open};
    \node[bartext, fill=white, fill opacity=0.88, text opacity=1, inner sep=1.8pt, text=priorRedEdge!95!black]
        at ({(1.670+\bcap)/2}, 1*\bgap + \bh/2) {Prior (Bombieri--Schmidt~'87: $\log 3 \approx 1.10$)};
    \node[bartext, fill=white, fill opacity=0.86, text opacity=1, inner sep=1.5pt, text=priorRedEdge!95!black]
        at ({(\binfL+\binfR)/2}, 1*\bgap + \bh/2) {Prior};

    \fill[openGrayFill!65] (0, 0*\bgap) rectangle (\bcap, 0*\bgap + \bh);
    \fill[priorRedFill!68] (\binfL, 0*\bgap) rectangle (\binfR, 0*\bgap + \bh);
    \fill[pattern={Dots[distance=3.8pt,radius=0.62pt]}, pattern color=priorRedEdge!70]
        (\binfL, 0*\bgap) rectangle (\binfR, 0*\bgap + \bh);
    \draw[openGrayEdge, dashed, thick] (0, 0*\bgap) rectangle (\bcap, 0*\bgap + \bh);
    \draw[priorRedEdge, thick] (\binfL, 0*\bgap) rectangle (\binfR, 0*\bgap + \bh);
    \node[bartext] at (\bcap/2, 0*\bgap + \bh/2)
        {\textbf{?} Open $[0,\; \approx 16.5]$ (Evertse~'97, irreducible)};
    \node[bartext, fill=white, fill opacity=0.86, text opacity=1, inner sep=1.5pt, text=priorRedEdge!95!black]
        at ({(\binfL+\binfR)/2}, 0*\bgap + \bh/2) {Prior};

    \draw[inkDark!50, densely dashed] (0, -0.14) -- (0, \topy + 0.12);
    \draw[thick, inkDark] (0, -0.20) -- (\bcap, -0.20);
    \draw[thick, inkDark] (\binfL, -0.20) -- (\binfR, -0.20);
    \node[font=\footnotesize] at ({(\bcap+\binfL)/2}, -0.20) {//};
    \foreach \val in {0,1,2,3,4,5,6} {
        \draw[thick, inkDark] (\bscale*\val, -0.20) -- (\bscale*\val, -0.30)
            node[below=1pt, font=\fontsize{7.4}{8.4}\selectfont] {\val};
    }
    \node[below=3pt, font=\fontsize{7.4}{8.4}\selectfont] at ({(\binfL+\binfR)/2}, -0.20) {$\ge 16.5\ /\ \infty$};
\end{scope}

\draw[->, line width=1.6pt, newGreenEdge] (6.00, \ytop - 0.72) -- (6.00, \topy + 0.66)
    node[midway, right=5pt, font=\fontsize{8.5}{9.8}\selectfont\bfseries, text=newGreenEdge] {Theorems 1.1--1.3};

\begin{scope}[shift={(0.00, 0.00)}]
    \node[panelhead, text=newGreenEdge] at (6.00, \topy + 0.36) {After this paper};

    \node[barlabel, anchor=east] at (-0.22, 4*\bgap + \bh/2)
        {\textbf{Elliptic good-place}\\($x = s = \#S$, arb.\ rank)};
    \node[barlabel, anchor=east] at (-0.22, 3*\bgap + \bh/2)
        {\textbf{Unit eq.\ in $(a,b)\Gamma$}\\($x = r = \operatorname{rank}\Gamma$)};
    \node[barlabel, anchor=east] at (-0.22, 2*\bgap + \bh/2)
        {\textbf{$S$-unit $au+bv=1$}\\($x = s = \#S$)};
    \node[barlabel, anchor=east] at (-0.22, 1*\bgap + \bh/2)
        {\textbf{Thue over $\mathbb{Q}$ ($m=3$)}\\(prim.\ irred., $x = \omega(c)$)};
    \node[barlabel, anchor=east] at (-0.22, 0*\bgap + \bh/2)
        {\textbf{Thue--Mahler ($m=3$)}\\(irred.\ cosets, $x = s = \#S$)};

    \fill[newRedFill!82] (0, 4*\bgap) rectangle (\bcap, 4*\bgap + \bh);
    \fill[pattern={Lines[angle=-45,distance=3.6pt,line width=0.75pt]}, pattern color=newRedEdge]
        (0, 4*\bgap) rectangle (\bcap, 4*\bgap + \bh);
    \fill[newRedFill!82] (\binfL, 4*\bgap) rectangle (\binfR, 4*\bgap + \bh);
    \fill[pattern={Lines[angle=-45,distance=3.6pt,line width=0.75pt]}, pattern color=newRedEdge]
        (\binfL, 4*\bgap) rectangle (\binfR, 4*\bgap + \bh);
    \draw[newRedEdge, very thick] (0, 4*\bgap) rectangle (\bcap, 4*\bgap + \bh);
    \draw[newRedEdge, very thick] (\binfL, 4*\bgap) rectangle (\binfR, 4*\bgap + \bh);
    \node[bartext, fill=white, fill opacity=0.95, text opacity=1, inner xsep=4pt, inner ysep=1.8pt, rounded corners=1.2pt]
        at (\bcap/2, 4*\bgap + \bh/2) {\textbf{\textcolor{newRedEdge}{NEW: all $\lambda > 0$ ruled out (Theorem 1.1)}}};
    \node[bartext, fill=white, fill opacity=0.95, text opacity=1, inner sep=1.6pt, rounded corners=1pt]
        at ({(\binfL+\binfR)/2}, 4*\bgap + \bh/2) {\textbf{\textcolor{newRedEdge}{NEW}}};

    \fill[newRedFill!82] (0, 3*\bgap) rectangle (8.429, 3*\bgap + \bh);
    \fill[pattern={Lines[angle=-45,distance=3.6pt,line width=0.75pt]}, pattern color=newRedEdge]
        (0, 3*\bgap) rectangle (8.429, 3*\bgap + \bh);
    \fill[priorRedFill!68] (8.429, 3*\bgap) rectangle (\bcap, 3*\bgap + \bh);
    \fill[pattern={Dots[distance=3.8pt,radius=0.62pt]}, pattern color=priorRedEdge!70]
        (8.429, 3*\bgap) rectangle (\bcap, 3*\bgap + \bh);
    \fill[priorRedFill!68] (\binfL, 3*\bgap) rectangle (\binfR, 3*\bgap + \bh);
    \fill[pattern={Dots[distance=3.8pt,radius=0.62pt]}, pattern color=priorRedEdge!70]
        (\binfL, 3*\bgap) rectangle (\binfR, 3*\bgap + \bh);
    \draw[newRedEdge, very thick] (0, 3*\bgap) rectangle (8.429, 3*\bgap + \bh);
    \draw[priorRedEdge, thick] (8.429, 3*\bgap) rectangle (\bcap, 3*\bgap + \bh);
    \draw[priorRedEdge, thick] (\binfL, 3*\bgap) rectangle (\binfR, 3*\bgap + \bh);
    \node[bartext, fill=white, fill opacity=0.95, text opacity=1, inner xsep=4pt, inner ysep=1.8pt, rounded corners=1.2pt]
        at (4.215, 3*\bgap + \bh/2) {\textbf{\textcolor{newRedEdge}{NEW $(0,\, 5.55]$ ruled out (Theorem 1.2(1))}}};
    \node[bartext, fill=white, fill opacity=0.86, text opacity=1, inner sep=1.5pt, text=priorRedEdge!95!black]
        at ({(\binfL+\binfR)/2}, 3*\bgap + \bh/2) {Prior};

    \fill[newRedFill!82] (0, 2*\bgap) rectangle (5.916, 2*\bgap + \bh);
    \fill[pattern={Lines[angle=-45,distance=3.6pt,line width=0.75pt]}, pattern color=newRedEdge]
        (0, 2*\bgap) rectangle (5.916, 2*\bgap + \bh);
    \fill[priorRedFill!68] (5.916, 2*\bgap) rectangle (\bcap, 2*\bgap + \bh);
    \fill[pattern={Dots[distance=3.8pt,radius=0.62pt]}, pattern color=priorRedEdge!70]
        (5.916, 2*\bgap) rectangle (\bcap, 2*\bgap + \bh);
    \fill[priorRedFill!68] (\binfL, 2*\bgap) rectangle (\binfR, 2*\bgap + \bh);
    \fill[pattern={Dots[distance=3.8pt,radius=0.62pt]}, pattern color=priorRedEdge!70]
        (\binfL, 2*\bgap) rectangle (\binfR, 2*\bgap + \bh);
    \draw[newRedEdge, very thick] (0, 2*\bgap) rectangle (5.916, 2*\bgap + \bh);
    \draw[priorRedEdge, thick] (5.916, 2*\bgap) rectangle (\bcap, 2*\bgap + \bh);
    \draw[priorRedEdge, thick] (\binfL, 2*\bgap) rectangle (\binfR, 2*\bgap + \bh);
    \node[bartext, fill=white, fill opacity=0.95, text opacity=1, inner xsep=3.5pt, inner ysep=1.8pt, rounded corners=1.2pt]
        at (3.00, 2*\bgap + \bh/2) {\textbf{\textcolor{newRedEdge}{NEW $(0,\, 3.89]$ (Thm.\ 1.2(2))}}};
    \node[bartext, fill=white, fill opacity=0.88, text opacity=1, inner sep=1.8pt, text=priorRedEdge!95!black]
        at ({(5.916+\bcap)/2}, 2*\bgap + \bh/2) {Prior (Evertse~'84)};
    \node[bartext, fill=white, fill opacity=0.86, text opacity=1, inner sep=1.5pt, text=priorRedEdge!95!black]
        at ({(\binfL+\binfR)/2}, 2*\bgap + \bh/2) {Prior};

    \fill[newRedFill!82] (0, 1*\bgap) rectangle (1.670, 1*\bgap + \bh);
    \fill[pattern={Lines[angle=-45,distance=3.6pt,line width=0.75pt]}, pattern color=newRedEdge]
        (0, 1*\bgap) rectangle (1.670, 1*\bgap + \bh);
    \fill[priorRedFill!68] (1.670, 1*\bgap) rectangle (\bcap, 1*\bgap + \bh);
    \fill[pattern={Dots[distance=3.8pt,radius=0.62pt]}, pattern color=priorRedEdge!70]
        (1.670, 1*\bgap) rectangle (\bcap, 1*\bgap + \bh);
    \fill[priorRedFill!68] (\binfL, 1*\bgap) rectangle (\binfR, 1*\bgap + \bh);
    \fill[pattern={Dots[distance=3.8pt,radius=0.62pt]}, pattern color=priorRedEdge!70]
        (\binfL, 1*\bgap) rectangle (\binfR, 1*\bgap + \bh);
    \draw[newRedEdge, very thick] (0, 1*\bgap) rectangle (1.670, 1*\bgap + \bh);
    \draw[priorRedEdge, thick] (1.670, 1*\bgap) rectangle (\bcap, 1*\bgap + \bh);
    \draw[priorRedEdge, thick] (\binfL, 1*\bgap) rectangle (\binfR, 1*\bgap + \bh);
    \node[font=\fontsize{6.2}{6.8}\selectfont\bfseries, align=center, text=newRedEdge,
          fill=white, fill opacity=0.95, text opacity=1, inner xsep=2.0pt, inner ysep=1.2pt, rounded corners=1.2pt]
        at (0.94, 1*\bgap + \bh/2) {NEW\\[-0.5pt]Thm.\ 1.3(2)};
    \node[bartext, fill=white, fill opacity=0.88, text opacity=1, inner sep=1.8pt, text=priorRedEdge!95!black]
        at ({(1.670+\bcap)/2}, 1*\bgap + \bh/2) {Prior (Bombieri--Schmidt~'87: $\log 3 \approx 1.10$)};
    \node[bartext, fill=white, fill opacity=0.86, text opacity=1, inner sep=1.5pt, text=priorRedEdge!95!black]
        at ({(\binfL+\binfR)/2}, 1*\bgap + \bh/2) {Prior};

    \fill[newRedFill!82] (0, 0*\bgap) rectangle (\bcap, 0*\bgap + \bh);
    \fill[pattern={Lines[angle=-45,distance=3.6pt,line width=0.75pt]}, pattern color=newRedEdge]
        (0, 0*\bgap) rectangle (\bcap, 0*\bgap + \bh);
    \fill[priorRedFill!68] (\binfL, 0*\bgap) rectangle (\binfR, 0*\bgap + \bh);
    \fill[pattern={Dots[distance=3.8pt,radius=0.62pt]}, pattern color=priorRedEdge!70]
        (\binfL, 0*\bgap) rectangle (\binfR, 0*\bgap + \bh);
    \draw[newRedEdge, very thick] (0, 0*\bgap) rectangle (\bcap, 0*\bgap + \bh);
    \draw[priorRedEdge, thick] (\binfL, 0*\bgap) rectangle (\binfR, 0*\bgap + \bh);
    \node[bartext, fill=white, fill opacity=0.95, text opacity=1, inner xsep=4pt, inner ysep=1.8pt, rounded corners=1.2pt]
        at (\bcap/2, 0*\bgap + \bh/2) {\textbf{\textcolor{newRedEdge}{NEW $(0,\, 16.5]$ ruled out (Theorem 1.3(1))}}};
    \node[bartext, fill=white, fill opacity=0.86, text opacity=1, inner sep=1.5pt, text=priorRedEdge!95!black]
        at ({(\binfL+\binfR)/2}, 0*\bgap + \bh/2) {Prior};

    \draw[newGreenEdge, very thick] (0, -0.16) -- (0, \topy + 0.14);
    \foreach \i in {0,1,2,3,4} {
        \node[star, star points=5, star point ratio=2.25, fill=white, draw=white,
              line width=1.0pt, inner sep=2.4pt]
            at (0, \i*\bgap + \bh/2) {};
        \node[star, star points=5, star point ratio=2.25, fill=starGreen,
              draw=newGreenEdge, line width=0.75pt, inner sep=2.0pt]
            at (0, \i*\bgap + \bh/2) {};
    }

    \draw[thick, inkDark] (0, -0.20) -- (\bcap, -0.20);
    \draw[thick, inkDark] (\binfL, -0.20) -- (\binfR, -0.20);
    \node[font=\footnotesize] at ({(\bcap+\binfL)/2}, -0.20) {//};
    \foreach \val in {0,1,2,3,4,5,6} {
        \draw[thick, inkDark] (\bscale*\val, -0.20) -- (\bscale*\val, -0.30)
            node[below=1pt, font=\fontsize{7.4}{8.4}\selectfont] {\val};
    }
    \node[below=3pt, font=\fontsize{7.4}{8.4}\selectfont] at ({(\binfL+\binfR)/2}, -0.20) {$\ge 16.5\ /\ \infty$};
    \node[axislabel, text=newGreenEdge] at (6.00, -0.88)
        {Exponential growth rate $\lambda$ (count $\le C e^{\lambda x}$; exact limit $\lambda = 0$ proved)};
\end{scope}

\begin{scope}[shift={(-2.70, -1.58)}]
    \fill[priorRedFill!68] (0.00, 0) rectangle (0.46, 0.27);
    \fill[pattern={Dots[distance=3.8pt,radius=0.62pt]}, pattern color=priorRedEdge!70]
        (0.00, 0) rectangle (0.46, 0.27);
    \draw[priorRedEdge, thick] (0.00, 0) rectangle (0.46, 0.27);
    \node[anchor=west, bartext] at (0.56, 0.135) {Prior ruled out};

    \fill[newRedFill!82] (3.30, 0) rectangle (3.76, 0.27);
    \fill[pattern={Lines[angle=-45,distance=3.4pt,line width=0.75pt]}, pattern color=newRedEdge]
        (3.30, 0) rectangle (3.76, 0.27);
    \draw[newRedEdge, very thick] (3.30, 0) rectangle (3.76, 0.27);
    \node[anchor=west, bartext, font=\fontsize{7.6}{8.8}\selectfont\bfseries, text=newRedEdge] at (3.86, 0.135) {NEW ruled out (Thms.\ 1.1--1.3)};

    \fill[openGrayFill!65] (9.25, 0) rectangle (9.71, 0.27);
    \draw[openGrayEdge, dashed, thick] (9.25, 0) rectangle (9.71, 0.27);
    \node[anchor=west, bartext] at (9.81, 0.135) {Open (?)};

    \node[star, star points=5, star point ratio=2.25, fill=white, draw=white,
          line width=1.0pt, inner sep=2.4pt] at (11.95, 0.135) {};
    \node[star, star points=5, star point ratio=2.25, fill=starGreen,
          draw=newGreenEdge, line width=0.75pt, inner sep=2.0pt] at (11.95, 0.135) {};
    \node[anchor=west, bartext, font=\fontsize{7.6}{8.8}\selectfont\bfseries, text=newGreenEdge] at (12.22, 0.135) {Exact limit $\lambda = 0$};
\end{scope}

\end{tikzpicture}
\caption{Asymptotic exponential growth rate $\lambda := \limsup_{x\to\infty}(\log N_d(x))/x$ over varying fields $[K:\Q] \le d$ ($N_d(x)$ = worst-case count at complexity $x$). Prior upper walls: Beukers--Schlickewei~\cite{BS96} ($2^{8r+8}$, over $\C$), Evertse~\cite{Eve84,Eve97} ($3\cdot 7^{d+2s_{\mathrm{all}}}$ for $S$-units; $(5\cdot 10^6 m)^{s_{\mathrm{all}}}$ unit cosets for irreducible Thue--Mahler forms in~\cite{Eve97}, $\approx 16.52$ at $m=3$; broader forms in~\cite{Eve84}), and Bombieri--Schmidt~\cite{BS87} ($\log 3 \approx 1.10$ for primitive irreducible cubics over $\Q$; divisor refinements in~\cite{Ste91}), with no rank-free elliptic bound. Assuming~\cite[Theorem~A]{OAI26}, Theorems~\ref{thm:elliptic}--\ref{thm:thue-mahler} pin $\lambda = 0$ (green stars) across all five rows (and clear reducible, imprimitive, and number-field cubics); lower bounds~\cite{EST88,KS07} leave open the $S$-unit exponent in $[2-\sqrt{2}, 1]$ (Conjecture~\ref{conj:stretched-sunit}), while elliptic growth in $s$ remains open (Open Question~\ref{oq:elliptic-growth}).}
\label{fig:growth-ba}
\end{figure}

\item \emph{The exponential barrier for two-variable unit and Thue--Mahler equations.} For the $S$-unit equation $au + bv = 1$ over a degree-$d$ field $K$, Evertse~\cite[Theorem~1]{Eve84} proved $3 \cdot 7^{d + 2 s_{\mathrm{all}}}$ ($s_{\mathrm{all}} = s + r_1(K) + r_2(K)$ counting all places; see also~\cite{EG15,Zie26}), and Beukers--Schlickewei~\cite[Theorem~1.1]{BS96} proved $2^{8r+8}$ for $x + y = 1$ in the divisible hull of any rank-$r$ subgroup $\Gamma \subset (\C^\times)^2$, uniformly over $\C$. For degree-$m$ binary forms ($m \ge 3$), Bombieri--Schmidt~\cite[pp.~69--70]{BS87} proved the unrestricted uniform-in-$F$ bound $c_1 m^{1 + \omega(c)}$ ($\log 3 \approx 1.10$ at $m=3$) for primitive solutions of irreducible Thue equations $F(x,y) = c$ over $\Q$, refined by Stewart~\cite[Theorem~1]{Ste91} to $\ll_\eta m^{1+\omega(g)}$ for content-$1$ forms of nonzero discriminant $D$ and divisors $g \mid c$ satisfying the discriminant/gcd threshold $g^{1+\eta}|D|^{1/(m(m-1))}/G(g,m,D) \ge |c|^{2/m+\eta}$. For Thue--Mahler equations over arbitrary number fields $K$, Evertse~\cite[Theorem~2]{Eve84} proved exponential bounds in $s_{\mathrm{all}}$ for general binary forms with at least three pairwise distinct roots in $\PP^1(\overline{\Q})$ (allowing reducible forms and repeated roots), and for irreducible degree-$m$ forms over $K$ sharpened this in~\cite[Theorem~1]{Eve97} to $(5 \cdot 10^6 m)^{s_{\mathrm{all}}}$ $\OKS^\times$-equivalence classes ($\log(1.5 \cdot 10^7) \approx 16.52$ at $m=3$). Meanwhile, Erd\H{o}s--Stewart--Tijdeman~\cite[Theorem~4]{EST88} constructed $S$-unit equations over $\Q$ with $\exp\bigl((4-o(1))\sqrt{s/\log s}\bigr)$ solutions---conjecturing a subexponential upper bound $\ll \exp(s^{2/3+\varepsilon})$---and Konyagin--Soundararajan~\cite[Theorem~1]{KS07} improved the lower bound to $\exp\bigl(s^{2-\sqrt{2}-o(1)}\bigr)$.
\end{enumerate}

\begin{table}[t]
\centering
\vspace{-4pt}
\caption{Comparison of the best prior counting bounds with Theorems~\ref{thm:elliptic}--\ref{thm:thue-mahler}.}
\label{tab:comparison}
\footnotesize
\renewcommand{\arraystretch}{1.04}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.47\textwidth} >{\raggedright\arraybackslash}p{0.47\textwidth}@{}}
\toprule
\textbf{Best result before this paper} & \textbf{New result (this paper, assuming \mbox{\cite[Thm.~A]{OAI26}})} \\
\midrule
\textbf{Elliptic integral points:} Exponential in $\rank E(K) + |S|$ for minimal $S$-integral points (\cite{Sil87} with non-integral-$j$ places; \cite{HS88} assuming Szpiro; \cite{Amo26a,Amo26b}); Abramovich~\cite{Abr97} and Pacelli~\cite{Pac99} (assuming Lang--Vojta, fixed rational primes below $S$) gave \emph{ineffective} rank-free bounds only for \emph{stably} integral points (failing at additive primes and twists); Buzzard~\cite{Buz10} and uniform bounds for Mordell's equation open. &
\textbf{Theorem~\ref{thm:elliptic}, Corollaries~\ref{cor:buzzard}--\ref{cor:twists}:} Effective rank-free bound $C_{\mathrm{eff}}^{\mathrm{ell}}(d,\varepsilon)\exp(\varepsilon s)$ on $\#\mathcal{I}(E/K, S)$ (good-place $S$-integral points) for all $[K:\Q] \le d$, arbitrary rank, additive reduction, and twists; absolute bound $B_{\mathrm{eff}}(d)$ at $s = 0$ settling Buzzard~\cite{Buz10}, and $8\,C_{\mathrm{eff}}^{\mathrm{ell}}(1,1)$ for Mordell's equation $y^2 = x^3 + k$ over $\Z$ (nonzero $k \in \Z$, $\ord_p(k) \notin 6\Z_{\ge 1}$ for all $p \ge 5$). \\
\addlinespace[3pt]
\textbf{Two-variable unit \& $S$-unit equations:} Exponential upper bounds $3\cdot 7^{d+2s_{\mathrm{all}}}$~\cite{Eve84} and $2^{8r+8}$ over $\C$~\cite{BS96}; lower bounds $\exp\bigl((4-o(1))\sqrt{s/\log s}\bigr)$~\cite{EST88} and $\exp\bigl(s^{2-\sqrt{2}-o(1)}\bigr)$~\cite{KS07}. &
\textbf{Theorem~\ref{thm:unit}(1)--(2), Remark~\ref{rem:Q-support}:} Effective subexponential bounds $C_{\mathrm{eff}}^{\mathrm{unit}}(d,\varepsilon)\exp(\varepsilon r)$ and $C_{\mathrm{eff}}^{S\text{-}\mathrm{unit}}(d,\varepsilon)\exp(\varepsilon s)$ for every $\varepsilon > 0$ over all varying fields $[K:\Q] \le d$, breaking the exponential barriers of~\cite{Eve84,BS96} in $r$ and $s$. \\
\addlinespace[3pt]
\textbf{Thue--Mahler \& Thue equations:} Exponential bounds in $s_{\mathrm{all}}$ for general forms with $\ge 3$ distinct roots over $K$~\cite{Eve84} and $(5\cdot 10^6 m)^{s_{\mathrm{all}}}$ $\OKS^\times$-classes for irreducible forms~\cite{Eve97}; $c_1 m^{1+\omega(c)}$~\cite{BS87} (divisor refinements in~\cite{Ste91}) for primitive solutions of irreducible Thue equations over $\Q$. &
\textbf{Theorem~\ref{thm:thue-mahler}(1)--(2):} Effective subexponential bounds $C_{\mathrm{eff}}^{\mathrm{TM}}(d,m,\varepsilon)\exp(\varepsilon s)$ (on $\OKS^\times$-equivalence classes) and $m\,C_{\mathrm{eff}}^{\mathrm{TM}}(d,m,\varepsilon)\exp(\varepsilon\omega_K(c))$ (on all primitive or imprimitive integral solutions), uniformly for forms with $\ge 3$ distinct roots and arbitrary class groups. \\
\bottomrule
\end{tabular}
\end{table}

In this paper we show that both barriers yield to a \emph{single} combinatorial mechanism---rank-based contact compression (Lemma~\ref{lem:compression}) paired with exact Segre height-presentation cancellation (Lemmas~\ref{lem:segre-add}--\ref{lem:segre-cancel})---building on the effective truncated Vojta inequality of OpenAI~\cite[Theorem~A]{OAI26}. For each equation family above, writing $N_d(x)$ for the supremum of the solution count over all varying number fields $[K:\Q] \le d$ and all instances of complexity parameter $x$ (namely $s = \#S$ for elliptic good-place $S$-integral points, $S$-unit, and fixed-degree Thue--Mahler equations, noting $s_{\mathrm{all}} = s + O(d)$ shares the same asymptotic rate; $r = \rank \Gamma$ for unit equations; and $\omega_K(c)$ for fixed-degree Thue equations), our theorems show that the asymptotic exponential growth rate $\lambda := \limsup_{x\to\infty} (\log N_d(x))/x$ equals~$0$. Figures~\ref{fig:elliptic-ba}--\ref{fig:growth-ba} and Table~\ref{tab:comparison} summarize the shift achieved by Theorems~\ref{thm:elliptic}--\ref{thm:thue-mahler} against the best earlier bounds.

\subsection{Main results}

All three main theorems below build on~\cite[Theorem~A]{OAI26} (restated as Premise~$\VA$ in Section~\ref{sec:prelim}). To state our elliptic curve theorem without class-group ambiguity over general number fields, let $M_K^0$ denote the set of finite places of a number field $K$ and let $\Bad(E) \subset M_K^0$ be the set of places of bad reduction of an elliptic curve $E/K$. For any finite set $S \subset M_K^0$, define the canonical set of \emph{good-place $S$-integral points}
\begin{equation}\label{eq:I-def}
  \mathcal{I}(E/K, S) \;:=\; \bigl\{\, P \in E(K) \setminus \{O_E\} \;:\; P \bmod v \neq O_E \bmod v \text{ for all } v \in M_K^0 \setminus (S \cup \Bad(E)) \,\bigr\},
\end{equation}
where reduction at each good place $v$ is taken on the smooth N\'eron (equivalently, locally minimal Weierstrass) model over $\mathcal{O}_{K,v}$. Let $E(\OKS)^{\min} \subseteq E(K) \setminus \{O_E\}$ denote the set of points integral on a locally minimal Weierstrass model at every $v \in M_K^0 \setminus S$ (when the class number $h_K = 1$, this is the ordinary set of $\OKS$-integral points on a global minimal Weierstrass model). Always $E(\OKS)^{\min} \subseteq \mathcal{I}(E/K, S)$, and the inclusion can be strict even over $\Q$ with $S = \emptyset$ (Remark~\ref{rem:strict-inclusion}); bounding $\#\mathcal{I}(E/K, S)$ imposes no integrality condition whatsoever at any prime of bad reduction.

\begin{theorem}[Rank-free effective uniform boundedness for minimal elliptic integral points]\label{thm:elliptic}
Assuming Premise~$\VA$ (\cite[Theorem~A]{OAI26}), for every integer $d \ge 1$ and every real $\varepsilon > 0$, there exist constants $C_{\mathrm{eff}}^{\mathrm{ell}}(d, \varepsilon) \ge 1$ and $B_{\mathrm{eff}}(d) \ge 1$, effectively computable for every rational $\varepsilon > 0$, such that for every number field $K$ with $[K:\Q] \le d$, every elliptic curve $E/K$, and every finite set $S \subset M_K^0$ of $s := \#S$ finite places,
\begin{equation}\label{eq:main-ell}
\begin{aligned}
  \#E(\OKS)^{\min} &\;\le\; \#\mathcal{I}(E/K, S) \;\le\; C_{\mathrm{eff}}^{\mathrm{ell}}(d, \varepsilon)\,\exp(\varepsilon s), \\
  \#E(\OK)^{\min} &\;\le\; \#\mathcal{I}(E/K, \emptyset) \;\le\; B_{\mathrm{eff}}(d).
\end{aligned}
\end{equation}
Both constants depend solely on $(d, \varepsilon)$ (respectively $d$) and are completely independent of $K$, $E$, $\rank E(K)$, the bad-reduction locus $\Bad(E)$ (including arbitrary additive reduction and arbitrary twists), and $S$.
\end{theorem}

Specializing Theorem~\ref{thm:elliptic} resolves Buzzard's question~\cite{Buz10} and uniformly bounds Mordell's equation and all twist families (Corollaries~\ref{cor:buzzard}--\ref{cor:twists}):
\begin{itemize}
\item Taking $d = 1$ and $S = \emptyset$ gives an effectively computable absolute bound $B_{\mathrm{eff}}(1)$ on the number of integral points on every global minimal Weierstrass elliptic curve over $\Q$, answering Buzzard's question~\cite{Buz10} in the negative.
\item For Mordell's equation $y^2 = x^3 + k$ over $\Z$, every prime $p \ge 5$ with $\ord_p(k) > 0$ and $6 \nmid \ord_p(k)$ (i.e.\ $\ord_p(k) \notin 6\Z_{\ge 1}$ whenever $p \mid k$, for instance $\ord_p(k) = 7$) produces additive bad reduction and is absorbed at zero cost; thus (applying Theorem~\ref{thm:elliptic} with $S = \{2,3\}$ and $e^2 < 8$) we obtain $\#\{(x,y) \in \Z^2 : y^2 = x^3 + k\} \le 8\,C_{\mathrm{eff}}^{\mathrm{ell}}(1,1)$ uniformly over all nonzero $k \in \Z$ having $\ord_p(k) \notin 6\Z_{\ge 1}$ for all $p \ge 5$ (in particular, all $k$ sixth-power-free outside $\{2,3\}$).
\item Across every quadratic, cubic, quartic, or sextic twist family of an elliptic curve $E_0/K$, all twist-induced additive primes lie in $\Bad(E)$ and incur zero penalty in~\eqref{eq:main-ell}.
\end{itemize}

Applying the exact same contact-compression engine to $(\PP^1_{\Z})^n$ breaks the exponential barriers of~\cite{Eve84,BS87,BS96,Eve97} for two-variable unit, $S$-unit, Thue--Mahler, and Thue equations over varying number fields of bounded degree.

\begin{theorem}[Effective subexponential counts for two-variable unit and $S$-unit equations]\label{thm:unit}
Assuming Premise~$\VA$ (\cite[Theorem~A]{OAI26}), for every integer $d \ge 1$ and every real $\varepsilon > 0$, there exist constants $C_{\mathrm{eff}}^{\mathrm{unit}}(d, \varepsilon), C_{\mathrm{eff}}^{S\text{-}\mathrm{unit}}(d, \varepsilon) > 0$, effectively computable for rational $\varepsilon > 0$, such that for every number field $K$ with $[K:\Q] \le d$:
\begin{enumerate}
\item for every multiplicative subgroup $\Gamma \subset (K^\times)^2$ of rational rank $\dim_{\Q}(\Gamma \otimes_{\Z} \Q) \le r$ ($r \ge 0$) and every coset $(a,b)\Gamma \subset (K^\times)^2$ ($a,b \in K^\times$),
\begin{equation}\label{eq:main-unit}
  \#\bigl\{(x, y) \in (a,b)\Gamma : x + y = 1\bigr\} \;\le\; C_{\mathrm{eff}}^{\mathrm{unit}}(d, \varepsilon)\,\exp(\varepsilon r);
\end{equation}
\item for every finite set $S \subset M_K^0$ of $s := \#S$ finite places and all $a,b \in K^\times$,
\begin{equation}\label{eq:main-sunit}
  \#\bigl\{(u, v) \in (\OKS^\times)^2 : au + bv = 1\bigr\} \;\le\; C_{\mathrm{eff}}^{S\text{-}\mathrm{unit}}(d, \varepsilon)\,\exp(\varepsilon s).
\end{equation}
\end{enumerate}
\end{theorem}

Pairing Theorem~\ref{thm:unit} with Gauss's Lemma valuation locking and base-point normalization (which bypasses the ideal class group of $\OKS$) yields effective subexponential counts for Thue--Mahler and Thue equations. For a nonzero binary form $F(X,Y) = \sum_{j=0}^m c_j X^{m-j} Y^j \in K[X,Y]$, define its scale-invariant local defect at $v \in M_K^0$ (with $\ord_v(0) = +\infty$) by
\[
  \Delta_v\bigl(F; [x:y]\bigr) \;:=\; \ord_v\bigl(F(x,y)\bigr) - \min_{0 \le j \le m} \ord_v(c_j) - m \min\bigl(\ord_v(x), \ord_v(y)\bigr)
\]
and set $\mathcal{S}_{\mathrm{TM}}(F; K, S) := \{[x:y] \in \PP^1(K) : \Delta_v(F; [x:y]) = 0 \text{ for all } v \in M_K^0 \setminus S\}$.

\begin{theorem}[Effective subexponential counts for Thue--Mahler and Thue equations]\label{thm:thue-mahler}
Assuming Premise~$\VA$ (\cite[Theorem~A]{OAI26}), for all integers $d \ge 1$, $m \ge 3$ and every real $\varepsilon > 0$, there exists a constant $C_{\mathrm{eff}}^{\mathrm{TM}}(d, m, \varepsilon) > 0$, effectively computable for rational $\varepsilon > 0$, such that for every number field $K$ with $[K:\Q] \le d$, every finite set $S \subset M_K^0$ of $s := \#S$ finite places, and every nonzero binary form $F \in K[X,Y]$ of degree $m$ having at least three pairwise distinct roots in $\PP^1(\overline{\Q})$ (allowing repeated roots and reducible forms):
\begin{enumerate}
\item $\#\mathcal{S}_{\mathrm{TM}}(F; K, S) \le C_{\mathrm{eff}}^{\mathrm{TM}}(d, m, \varepsilon)\,\exp(\varepsilon s)$, and whenever $F \in \OKS[X,Y]$, the number of $\OKS^\times$-equivalence classes of solutions $(x,y) \in \OKS^2$ to $F(x,y) \in \OKS^\times$ satisfies the same bound;
\item whenever $F \in \OK[X,Y]$ and $c \in \OK \setminus \{0\}$ has $\omega_K(c)$ distinct prime ideal divisors in $\OK$, the total number of (primitive or imprimitive) integral solutions satisfies
\begin{equation}\label{eq:main-thue}
  \#\bigl\{(x, y) \in \OK^2 : F(x, y) = c\bigr\} \;\le\; m\,C_{\mathrm{eff}}^{\mathrm{TM}}(d, m, \varepsilon)\,\exp\bigl(\varepsilon\,\omega_K(c)\bigr).
\end{equation}
\end{enumerate}
\end{theorem}

\subsection{Architecture of the proof and scope note}

Three ingredients convert the level-$1$ truncated Vojta inequality~\cite[Theorem~A]{OAI26} into all three theorems without invoking any ineffective result (in particular bypassing~\cite[Theorems~B and~C]{OAI26}):
\begin{enumerate}
\item \emph{Rank-based contact compression (Lemma~\ref{lem:compression}).} Because the level-$1$ truncated counting function charges each bad place at most once even at high-multiplicity crossings, iteratively deleting rare contacts shrinks the linear span of the surviving contact vectors until a height-quantile cut isolates a dense subset whose \emph{entire union} of contacts costs at most a fixed multiple of its minimum height---completely independent of the product dimension.
\item \emph{Hesse-pencil unramified descent (Section~\ref{sec:hesse-descent}).} Embedding $E/K$ over an extension of degree at most $72$ onto a smooth fiber of the Hesse pencil and removing the at most $11$ nonzero points of $E[2] \cup E[3]$ forces the coordinate field of each individual point to recover the twist field. Charging cusp contacts and discriminant primes once via a Hadamard bound (Lemma~\ref{lem:hadamard}) forces every remaining contact prime to be a prime of \emph{good} reduction of $E$ (Lemma~\ref{lem:prime-descent}), absorbing arbitrary additive bad reduction and twists at zero cost.
\item \emph{Strong log resolution, exact Segre cancellation, and dimension-free B\'ezout slicing (Sections~\ref{sec:prelim}, \ref{sec:logres}, \ref{sec:elliptic-proof}, \ref{sec:unit-thue}).} Adopting the Hesse-pencil fiber-power geometry of Abramovich~\cite[\S\S1--2]{Abr97} and upgrading it to an explicit quantitative setting, we construct an algorithmic strong projective log resolution of the $n$-fold Hesse fiber product, give a direct Poincar\'e-residue proof of effective logarithmic discrepancy (Lemma~\ref{lem:logres}), and certify explicit bigness of a weighted log canonical difference by Riemann--Roch on the Hesse surface (Lemma~\ref{lem:bigness}). Exact height-presentation cancellation (Lemmas~\ref{lem:segre-add}--\ref{lem:segre-cancel}) converts Premise~$\VA$ directly into an explicit coordinate-height inequality. Choosing $n$ sufficiently large drives every large-height $n$-tuple into a computable proper exceptional locus, which splits into generic fibers bounded by multihomogeneous B\'ezout slicing (Lemma~\ref{lem:bezout-grid}) and finitely many computable exceptional fibers closed directly (Proposition~\ref{prop:fixed-fiber}). On $(\PP^1_{\Z})^n$ with boundary $[0]+[1]+[\infty]$, neither resolution of singularities nor excluded primes are needed, giving Theorems~\ref{thm:unit} and~\ref{thm:thue-mahler} directly.
\end{enumerate}

\emph{Scope note.} All three main theorems rely on a single external input,~\cite[Theorem~A]{OAI26}, restated in full as Premise~$\VA$ in Section~\ref{sec:prelim};~\cite{OAI26} is a recently posted preprint (exact commit recorded in the bibliography), and we take its Theorem~A as a black-box input without verifying its proof. Theorem~\ref{thm:elliptic} makes no claim toward bounding $\rank E(K)$, and Theorem~\ref{thm:unit} requires bounded degree $[K:\Q] \le d$ rather than uniformity over $\C$.

\begin{remark}[Chronology and subsequent work on Thue equations]\label{rem:subsequent-chudnovsky}
After this paper was released publicly on Zenodo (see Footnote~1 for the public UTC chronology), a subsequent arXiv preprint by Gregory~V.~Chudnovsky~\cite{Chu26} appeared on Thue equations, citing Theorem~\ref{thm:thue-mahler}. From its first version, this paper proves substantially broader results across a much wider range of equations. Specifically, whereas Chudnovsky~\cite{Chu26} studies rational Thue equations $|F(x,y)| = 1$ for irreducible forms $F \in \Z[x,y]$ of degree $m \ge 4$ with sufficiently large discriminant and proves explicit linear bounds in the root signature $(r,s)$ under the bounded-degree number-field $abc$ inequality (together with unconditional bounds for forms without real roots), Theorem~\ref{thm:thue-mahler} holds over arbitrary varying number fields of degree $[K:\Q] \le d$, covers Thue--Mahler equations for arbitrary finite place sets $S$ and Thue equations $F(x,y) = c$ for arbitrary nonzero $c \in \OK$ without any lower bound on the discriminant $|\Disc(F)|$, allows reducible forms and repeated roots (requiring only at least three distinct roots in $\PP^1(\overline{\Q})$), and yields effective subexponential bounds in $\#S$ and $\omega_K(c)$ for each fixed degree $m \ge 3$ (alongside the elliptic-curve and $S$-unit bounds of Theorems~\ref{thm:elliptic} and~\ref{thm:unit}).
\end{remark}

\section{Preliminaries, Exact Height Cancellation, and Contact Compression}\label{sec:prelim}

\subsection{Normalized heights, discriminants, and truncated counting}

We follow the absolute logarithmic Weil height conventions of~\cite[Part~B, \S B.2]{HS00} and~\cite[\S\S1.1, 2.4]{OAI26}. For a number field $F$ of degree $d_F := [F:\Q]$, let $M_F = M_F^\infty \sqcup M_F^0$ be its places, normalized so that $|x|_v = |\sigma_v(x)|_{\C}$ with $n_v = [F_v:\R] \in \{1,2\}$ for $v \in M_F^\infty$, and $|x|_v = (\#\kappa(v))^{-\ord_v(x)}$ with $n_v = 1$ for $v \in M_F^0$, where $\kappa(v)$ is the residue field at $v$. For $P = [x_0 : \dots : x_k] \in \PP^k(F)$, the $\ell_\infty$ absolute logarithmic Weil height is
\[
  h_{\PP^k}(P) \;:=\; \frac{1}{d_F}\sum_{v \in M_F} n_v \log \max_{0 \le i \le k} |x_i|_v,
\]
and for $\alpha \in F$ we write $h(\alpha) := h_{\PP^1}([1:\alpha])$. We define the absolute logarithmic root discriminant and normalized place weight of any finite set $B \subseteq M_F^0$ by
\begin{equation}\label{eq:dF-wF}
  d(F) \;:=\; \frac{\log |\Disc(F/\Q)|}{d_F},
  \qquad
  w_F(B) \;:=\; \frac{1}{d_F}\sum_{v \in B} \log \#\kappa(v).
\end{equation}
For a point in a product of projective spaces, its \emph{coordinate field} is the field generated over $\Q$ by the affine coordinate ratios of all factors.

Let $X$ be a proper integral variety over a number field $K_0$, let $D \subset X$ be a reduced closed subset, and let $S_0 \subset M_{K_0}$ be a finite set of places containing $M_{K_0}^\infty$. Given a proper model $(\mathcal{X}, \mathcal{D})$ of $(X, D)$ over $\mathcal{O}_{K_0, S_0}$, every $x \in (X \setminus D)(\overline{K_0})$ with residue field $F = K_0(x)$ has a unique reduction $x \bmod v \in \mathcal{X}(\kappa(v))$ at each $v \in M_F^0$ not lying over $S_0$. Its absolute level-$1$ truncated counting function is
\[
  N_{S_0}^{(1)}(D, x) \;:=\; \frac{1}{[F:\Q]} \sum_{\substack{v \in M_F^0,\, v \nmid S_0 \\ x \bmod v \in \mathcal{D}}} \log \#\kappa(v).
\]
Each nonexcluded place $v$ contributes at most once even at high-multiplicity crossings of $\mathcal{D}$, and both $d(F)$ and $N_{S_0}^{(1)}(D, x)$ are normalized over $\Q$.

A \emph{global generating presentation} of a globally generated line bundle $M$ on a projective integral variety $X/K_0$ is a finite tuple $\mathcal{S}_M = (s_0, \dots, s_a)$ of global sections in $H^0(X, M)$ without common zeros, inducing $\varphi_{\mathcal{S}_M} : X \to \PP^a$ and $h_{\mathcal{S}_M}(x) := h_{\PP^a}(\varphi_{\mathcal{S}_M}(x))$. A \emph{difference presentation} of $L \cong M \otimes N^{-1}$ is a pair $(\mathcal{S}_M, \mathcal{S}_N)$ of global generating presentations with associated height $h_{L; (\mathcal{S}_M, \mathcal{S}_N)}(x) := h_{\mathcal{S}_M}(x) - h_{\mathcal{S}_N}(x)$. Throughout, whenever an integer majorant for $e^t$ ($t \ge 0$) is needed to avoid rounding transcendental reals, we use the elementary bound $e^t \le 3^{\lceil t \rceil}$.

\subsection{The truncated Vojta input \texorpdfstring{$\VA$}{(V\_A)}}\label{subsec:VA}

We restate the projective specialization of~\cite[Theorem~A, p.~2, eq.~(1.1)]{OAI26} (writing $d'$ for the degree bound denoted $r$ in~\cite{OAI26}, so that $r$ remains reserved for multiplicative rank):

\medskip\noindent
\textbf{Premise $\VA$ (Effective Truncated Vojta Inequality, \cite[Theorem~A]{OAI26}).}
\emph{Let $X$ be a smooth, projective, integral variety over a number field $K_0$, let $D \subset X$ be a reduced divisor with geometric normal crossings (possibly empty), and let $A$ be a big line bundle on $X$. Fix a finite set of places $S_0 \subset M_{K_0}$ containing $M_{K_0}^\infty$, a proper model $(\mathcal{X}, \mathcal{D})$ over $\mathcal{O}_{K_0, S_0}$ (or homogeneous equations cutting out the support of $D$ in a fixed projective embedding), and difference presentations of $K_X + D$ and $A$ by globally generated line bundles with generating sections. Given these finite data, an integer $d' \ge 1$, and a rational number $\eta > 0$, one can effectively compute a proper closed $K_0$-subset $Z \subsetneq X$ containing $D$ and a positive integer $C$ such that}
\begin{equation}\label{eq:VA}
  h_{K_X + D}(x) \;\le\; d(F) \;+\; N_{S_0}^{(1)}(D, x) \;+\; \eta\, h_A(x) \;+\; C
\end{equation}
\emph{for every $x \in (X \setminus Z)(\overline{K_0})$ with $F = K_0(x)$ and $[F : K_0] \le d'$.}

\begin{remark}[Archimedean height norms]\label{rem:arch-norms}
Both $\ell_\infty$ Weil heights and Euclidean $\ell_2$ archimedean heights are identically multiplicative under ordered Segre products, so Lemmas~\ref{lem:segre-add} and~\ref{lem:segre-cancel} below hold with zero error under either convention. Comparing $\ell_\infty$ against $\ell_2$ heights in the final coordinate inequality incurs at most an explicit computable additive error $\frac{1}{2}\log(\#\text{sections})$, absorbed harmlessly into the computable integer $C$.
\end{remark}

\subsection{Exact Segre height-presentation cancellation}

\begin{lemma}[Exact Segre additivity]\label{lem:segre-add}
Let $M_1, M_2$ be globally generated line bundles on a projective variety $X/K_0$ with global generating presentations $\mathcal{S}_1 = (s_0, \dots, s_a)$ and $\mathcal{S}_2 = (t_0, \dots, t_b)$. Let $\mathcal{S}_1 \otimes \mathcal{S}_2 := (s_i \otimes t_j)_{0 \le i \le a,\, 0 \le j \le b}$ be the Segre presentation of $M_1 \otimes M_2$. Then for every $x \in X(\overline{K_0})$,
\[
  h_{\mathcal{S}_1 \otimes \mathcal{S}_2}(x) \;=\; h_{\mathcal{S}_1}(x) + h_{\mathcal{S}_2}(x).
\]
In particular, for every integer $k \ge 1$, the $k$-fold Segre power satisfies $h_{\mathcal{S}_1^{\otimes k}}(x) = k\, h_{\mathcal{S}_1}(x)$.
\end{lemma}

\begin{proof}
Let $F = K_0(x)$ and trivialize the fibers of $M_1, M_2$ at $x$. At every place $v \in M_F$,
\[
  \max_{\substack{0 \le i \le a \\ 0 \le j \le b}} |s_i(x) t_j(x)|_v \;=\; \Bigl(\max_{0 \le i \le a} |s_i(x)|_v\Bigr)\Bigl(\max_{0 \le j \le b} |t_j(x)|_v\Bigr).
\]
Taking logarithms, multiplying by $n_v / d_F$, and summing over $v \in M_F$ yields the claim; the $k$-fold identity follows by induction on $k$.
\end{proof}

\begin{lemma}[Exact height-presentation cancellation]\label{lem:segre-cancel}
Let $(X, D)$ be a smooth projective integral pair over $K_0$ with reduced geometric normal-crossings divisor $D$, and set $L := K_X + D$. Suppose $H$ is a globally generated line bundle on $X$ with presentation $\mathcal{S}_H$, and suppose $A := L^{\otimes k} \otimes H^{-1}$ is big for some integer $k \ge 1$. Given any difference presentation $(\mathcal{S}_M, \mathcal{S}_N)$ of $L \cong M \otimes N^{-1}$, equip $A \cong M^{\otimes k} \otimes (N^{\otimes k} \otimes H)^{-1}$ with the Segre difference presentation $(\mathcal{S}_M^{\otimes k},\, \mathcal{S}_N^{\otimes k} \otimes \mathcal{S}_H)$. Then for every $x \in X(\overline{K_0})$,
\begin{equation}\label{eq:segre-cancel}
  h_{L;\, (\mathcal{S}_M, \mathcal{S}_N)}(x) - \frac{1}{k}\, h_{A;\, (\mathcal{S}_M^{\otimes k},\, \mathcal{S}_N^{\otimes k} \otimes \mathcal{S}_H)}(x) \;=\; \frac{1}{k}\, h_{\mathcal{S}_H}(x).
\end{equation}
Fix a finite set of places $S_0 \subset M_{K_0}$ containing $M_{K_0}^\infty$ and a proper model $(\mathcal{X}, \mathcal{D})$ of $(X, D)$ over $\mathcal{O}_{K_0, S_0}$. Consequently, applying Premise~$\VA$ to $(X, D, A)$ with $\eta = 1/k$ and degree bound $d' \ge 1$ effectively computes a proper closed $K_0$-subset $Z \subsetneq X$ containing $D$ and $C \in \Z_{\ge 1}$ such that
\begin{equation}\label{eq:segre-vojta}
  \frac{1}{k}\, h_{\mathcal{S}_H}(x) \;\le\; d(K_0(x)) + N_{S_0}^{(1)}(D, x) + C
\end{equation}
for every $x \in (X \setminus Z)(\overline{K_0})$ with $[K_0(x) : K_0] \le d'$.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:segre-add}, $h_A(x) = k\, h_{\mathcal{S}_M}(x) - \bigl(k\, h_{\mathcal{S}_N}(x) + h_{\mathcal{S}_H}(x)\bigr) = k\, h_L(x) - h_{\mathcal{S}_H}(x)$. Dividing by $k$ and subtracting from $h_L(x)$ gives~\eqref{eq:segre-cancel}; substituting into~\eqref{eq:VA} with $\eta = 1/k$ gives~\eqref{eq:segre-vojta}.
\end{proof}

\subsection{Rank-based contact compression}

The following elementary combinatorial lemma is the engine behind all three main theorems. It extracts a dense subset of points whose \emph{entire union} of boundary contacts costs at most a fixed multiple of the smallest height in the subset, independent of the number of factors $n$ in a subsequent fiber product.

\begin{lemma}[Rank-based contact compression]\label{lem:compression}
Let $\mathcal{P}$ be a finite set of $N \ge 1$ points equipped with heights $H(P) > 0$. Assign a weight $w_v \ge 0$ to each index $v$ and a finite set $B(P)$ of indices to each $P \in \mathcal{P}$, writing $w(B) := \sum_{v \in B} w_v$. Suppose
\[
  w\bigl(B(P)\bigr) \;\le\; C\, H(P) \qquad (P \in \mathcal{P}).
\]
Suppose further that vectors $z(P)$ span a $\Q$-vector space of dimension at most $R$, and for each index $v$ there is a $\Q$-linear map $\ell_v$ on this space (possibly vector valued) such that
\[
  v \in B(P) \quad\Longleftrightarrow\quad \ell_v\bigl(z(P)\bigr) \neq 0.
\]
Then for every $0 < \delta < 1/2$, there exists a nonempty subset $\mathcal{P}_* \subseteq \mathcal{P}$ satisfying
\begin{equation}\label{eq:compression}
  \#\mathcal{P}_* \;\ge\; \frac{\delta}{2}(1 - \delta)^R N,
  \qquad
  w\!\left(\bigcup_{P \in \mathcal{P}_*} B(P)\right) \;\le\; \frac{2C}{\delta}\min_{P \in \mathcal{P}_*} H(P).
\end{equation}
Moreover, since $-\log(1 - \delta) = \sum_{j=1}^\infty \delta^j / j \le \delta + \frac{\delta^2}{2(1-\delta)} \le 2\delta$ for $0 < \delta < 1/2$, we have $(1 - \delta)^{-R} \le \exp(2\delta R)$.
\end{lemma}

\begin{proof}
Whenever some index $v$ occurs in $B(P)$ for a positive proportion strictly less than $\delta$ of the current point set, discard all points at which $v$ occurs. At least a fraction $1 - \delta$ of the current set survives. The span of the remaining vectors $z(P)$ lies inside $\ker \ell_v$, whereas $\ell_v$ did not vanish on the previous span; hence the $\Q$-dimension strictly decreases, so at most $R$ deletions occur.

Let $M \ge 1$ be the size of the surviving set, ordered by nondecreasing height $H(P_1) \le \dots \le H(P_M)$, and set $k := M - \lfloor(\delta/2)M\rfloor$ and $t := H(P_k)$. Every index $v$ still present in $U := \bigcup_{i=1}^M B(P_i)$ occurs at least $\delta M$ times among $P_1, \dots, P_M$, hence at least $\delta M - (M - k) \ge (\delta/2)M$ times among $P_1, \dots, P_k$. Summing weights over $i = 1, \dots, k$ gives
\[
  \frac{\delta M}{2}\, w(U) \;\le\; \sum_{i=1}^k w\bigl(B(P_i)\bigr) \;\le\; k C t \;\le\; M C t.
\]
Setting $\mathcal{P}_* := \{P_k, \dots, P_M\}$ gives $\#\mathcal{P}_* = M - k + 1 \ge (\delta/2)M \ge (\delta/2)(1-\delta)^R N$ together with $\min_{P \in \mathcal{P}_*} H(P) = t$, proving~\eqref{eq:compression} (including the case of height ties).
\end{proof}

For a fixed pool of at most $R$ possible contact places we use indicator vectors in $\Q^R$; for a finite-rank multiplicative group we use valuation vectors, keeping $R$ bounded by the rank even when infinitely many primes appear. Figure~\ref{fig:contact-compression} illustrates the two-stage deletion and quantile-cut mechanism of Lemma~\ref{lem:compression}.

\begin{figure}[t]
\centering
\resizebox{\textwidth}{!}{%
\definecolor{newGreenFill}{RGB}{72,168,104}
\definecolor{newGreenEdge}{RGB}{18,96,46}
\definecolor{priorGreenFill}{RGB}{212,240,218}
\definecolor{softBlueFill}{RGB}{224,236,248}
\definecolor{softBlueEdge}{RGB}{44,92,150}
\definecolor{alertRed}{RGB}{176,36,36}
\definecolor{openGrayFill}{RGB}{240,242,245}
\begin{tikzpicture}[
    font=\footnotesize,
    >=Stealth,
    paneltitle/.style={font=\fontsize{8.0}{9.2}\selectfont\bfseries, align=center},
    microtext/.style={font=\fontsize{6.3}{7.5}\selectfont, align=center},
    prefixtext/.style={font=\fontsize{5.55}{6.6}\selectfont, align=center},
    axislabel/.style={font=\fontsize{7.0}{8.2}\selectfont\bfseries}
]

\begin{scope}[shift={(0,0)}]
    \node[paneltitle] at (3.45, 5.42)
        {(a) Iterative deletion in $\operatorname{span}_{\mathbb{Q}}\{z(P)\} \subseteq V$ ($\dim V \le R$)};

    \fill[openGrayFill] (3.45, 2.82) ellipse (3.42cm and 2.08cm);
    \draw[black!55, thick] (3.45, 2.82) ellipse (3.42cm and 2.08cm);
    \node[microtext] at (3.25, 4.50) {$V_0$ ($\dim \le R$, size $N$)};

    \fill[softBlueFill!70] (3.72, 2.60) ellipse (2.78cm and 1.62cm);
    \draw[softBlueEdge, thick] (3.72, 2.60) ellipse (2.78cm and 1.62cm);
    \node[microtext, text=softBlueEdge!90!black] at (3.72, 3.84)
        {$V_1 = V_0 \cap \ker \ell_{v_1}$\\($\dim \le R{-}1$)};

    \fill[softBlueFill] (3.98, 2.38) ellipse (2.14cm and 1.15cm);
    \draw[softBlueEdge!90!black, thick, dashed] (3.98, 2.38) ellipse (2.14cm and 1.15cm);

    \fill[priorGreenFill] (4.16, 2.26) ellipse (1.68cm and 0.78cm);
    \draw[newGreenEdge, very thick] (4.16, 2.26) ellipse (1.68cm and 0.78cm);
    \node[microtext, text=newGreenEdge] at (4.16, 2.26) {%
        \textbf{Survivors ($M$ pts)}\\
        $M \ge (1{-}\delta)^R N$\\
        every $v \in U$ hits $\ge \delta M$};

    \foreach \x/\y in {0.58/2.65, 0.78/2.12, 1.02/3.22, 0.54/3.18, 1.38/1.48} {
        \fill[alertRed] (\x, \y) circle (1.6pt);
    }
    \foreach \x/\y in {1.42/2.55, 1.68/1.96, 1.94/3.12, 2.12/1.58} {
        \fill[alertRed!80] (\x, \y) circle (1.5pt);
    }

    \draw[->, thick, alertRed] (0.78, 1.94) -- (0.78, 0.62);
    \node[microtext, text=alertRed, anchor=west, align=left] at (0.12, 0.25) {%
        Discard rare contact $v_j$ (freq.\ $< \delta$): retain $\ge (1-\delta)$ each step,\\
        $\dim V_j \le \dim V_{j-1} - 1 \implies$ terminates in at most $R$ steps};
\end{scope}

\draw[->, very thick, newGreenEdge] (7.28, 2.82) -- (8.18, 2.82)
    node[midway, above=2pt, font=\fontsize{6.3}{7.2}\selectfont\bfseries] {sort by $H$};

\begin{scope}[shift={(9.64, 0.76)}]
    \node[paneltitle] at (3.45, 4.66)
        {(b) Height-quantile cut at $k = M - \lfloor(\delta/2)M\rfloor$};

    \def\xk{4.92}
    \def\yt{1.70}

    \fill[softBlueFill!65] (0, 0) rectangle (\xk, \yt);
    \fill[newGreenFill!40] (\xk, 0) rectangle (6.68, 3.76);
    \fill[pattern={Lines[angle=45,distance=3.4pt,line width=0.7pt]}, pattern color=newGreenEdge!65]
        (\xk, 0) rectangle (6.68, 3.76);

    \draw[very thick, black!85]
        plot[smooth, tension=0.65] coordinates {
            (0.30, 0.36) (1.14, 0.49) (2.08, 0.67) (3.06, 0.93)
            (4.04, 1.26) (\xk, \yt) (5.52, 2.30) (6.10, 3.00) (6.60, 3.68)
        };

    \foreach \px/\py in {0.30/0.36, 1.14/0.49, 2.08/0.67, 3.06/0.93, 4.04/1.26, 5.52/2.30, 6.10/3.00, 6.60/3.68} {
        \fill[black!85] (\px, \py) circle (1.5pt);
    }

    \draw[newGreenEdge, very thick, dashed] (\xk, 0) -- (\xk, 3.82);
    \draw[softBlueEdge, thick, dashed] (0, \yt) -- (\xk, \yt);
    \fill[newGreenEdge] (\xk, \yt) circle (2.6pt);

    \draw[->, thick] (0, 0) -- (7.05, 0) node[right, font=\fontsize{6.8}{7.8}\selectfont] {$i$};
    \draw[->, thick] (0, 0) -- (0, 4.15) node[left=2pt, font=\fontsize{6.8}{7.8}\selectfont] {$H(P_i)$};

    \draw[thick] (0.30, 0) -- (0.30, -0.09) node[below=1pt, font=\fontsize{6.4}{7.4}\selectfont] {$1$};
    \draw[thick] (\xk, 0) -- (\xk, -0.09) node[below=1pt, font=\fontsize{6.4}{7.4}\selectfont, text=newGreenEdge] {$k$};
    \draw[thick] (6.60, 0) -- (6.60, -0.09) node[below=1pt, font=\fontsize{6.4}{7.4}\selectfont] {$M$};
    \draw[thick] (0, \yt) -- (-0.09, \yt) node[left=1pt, font=\fontsize{6.2}{7.2}\selectfont, text=softBlueEdge] {$t{=}H(P_k)$};

    \node[prefixtext, fill=white, fill opacity=0.95, text opacity=1, draw=softBlueEdge!75,
          rounded corners=1.5pt, inner sep=2.4pt] at (2.46, 2.94) {%
        \textbf{\textcolor{softBlueEdge}{Prefix $P_1, \dots, P_k$ ($H(P_i) \le t$)}}\\[1.8pt]
        Every $v \in U$ occurs $\ge \tfrac{\delta}{2}M$ times here\\[1.8pt]
        $\tfrac{\delta M}{2}\, w(U) \le \sum_{i=1}^k w(B(P_i)) \le M C t$\\[1.8pt]
        $\implies\ \textcolor{newGreenEdge}{\boldsymbol{w(U) \le \tfrac{2C}{\delta}\, t}}$};

    \node[microtext, fill=white, fill opacity=0.94, text opacity=1, draw=newGreenEdge,
          line width=0.65pt, rounded corners=1.5pt, inner sep=2.5pt] at (5.80, 0.88) {%
        \textbf{\textcolor{newGreenEdge}{Tail $\mathcal{P}_*$}}\\[1pt]
        $\#\mathcal{P}_* \ge \tfrac{\delta}{2} M$\\
        $\min_{\mathcal{P}_*} H = t$\\
        \textbf{indep.\ of $n$}};

    \node[axislabel] at (3.45, -0.76) {Surviving points sorted by height $H(P_1) \le \cdots \le H(P_M)$};
\end{scope}

\end{tikzpicture}
}
\caption{The two stages of rank-based contact compression (Lemma~\ref{lem:compression}). (a)~Iterative deletion of rare contacts (frequency strictly below $\delta$) shrinks the linear span inside $V$ in at most $R$ steps while retaining at least $(1-\delta)^R N$ survivors. (b)~Sorting survivors by height and cutting at quantile $k = M - \lfloor(\delta/2)M\rfloor$ bounds the entire union weight $w(U)$ by $(2C/\delta)t$ across the dense high-height tail $\mathcal{P}_*$, independently of the product dimension $n$.}
\label{fig:contact-compression}
\end{figure}

\subsection{Coordinate-field discriminant, subfield count, and effective Northcott}

We collect three elementary arithmetic lemmas used in both the elliptic and unit-equation proofs.

\begin{lemma}[Discriminant of the coordinate field]\label{lem:hadamard}
If a point in a product of projective spaces has coordinate field $F$ of degree $d_F = [F:\Q]$ and sum of factor heights $h$, then
\begin{equation}\label{eq:hadamard}
  d(F) \;\le\; \log d_F + 2(d_F - 1) h.
\end{equation}
\end{lemma}

\begin{proof}
Normalize one nonzero coordinate in each projective factor to $1$. For each factor, let its denominator ideal be the integral ideal of all elements of $\OF$ clearing its affine coordinates simultaneously, and let $I \subseteq \OF$ be the product of these denominator ideals. For each embedding $\sigma : F \hookrightarrow \C$, let $M_\sigma$ be the product of the maximum absolute values of the normalized coordinate lists (each containing $1$). Then
\[
  d_F h \;=\; \log \operatorname{N}(I) + \sum_{\sigma : F \hookrightarrow \C} \log M_\sigma.
\]
Monomials of total degree at most $d_F - 1$ in the normalized coordinates span $F$ over $\Q$: the filtration by total degree starts in dimension $1$, and any equality between consecutive spans yields a subspace closed under multiplication by all generators, hence equal to $F$. Choose a $\Q$-basis of $d_F$ such monomials. Its $\Z$-span is a full lattice inside $I^{-(d_F - 1)}$, so its absolute discriminant is at least $|\Disc(F/\Q)| \operatorname{N}(I)^{-2(d_F - 1)}$. On the other hand, the $\sigma$-row of the embedding matrix has Euclidean norm at most $\sqrt{d_F}\, M_\sigma^{d_F - 1}$, so Hadamard's inequality squared bounds the same discriminant above by $d_F^{d_F} \prod_\sigma M_\sigma^{2(d_F - 1)}$. Taking logarithms and dividing by $d_F$ proves~\eqref{eq:hadamard}.
\end{proof}

\begin{lemma}[Subfield count]\label{lem:subfields}
A number field of degree at most $D$ over $\Q$ has at most $2^{D!}$ subfields.
\end{lemma}

\begin{proof}
Pass to its Galois closure over $\Q$, whose Galois group has order at most $D!$; by Galois theory, distinct subfields correspond to distinct subgroups, of which there are at most $2^{D!}$ subsets.
\end{proof}

\begin{lemma}[Effective Northcott count on $\PP^1$ and $\PP^2$]\label{lem:northcott}
For every integer $D \ge 1$ and every rational $\widetilde{H} \in \Q_{\ge 0}$, define the computable positive integer
\begin{equation}\label{eq:northcott}
  N_{\mathrm{North}}(D, \widetilde{H}) \;:=\; D\Bigl(2 \cdot 2^D \cdot 3^{\lceil D \widetilde{H} \rceil} + 1\Bigr)^{D+1}.
\end{equation}
Then for any real $H \le \widetilde{H}$:
\begin{enumerate}
\item $\#\{\alpha \in \overline{\Q} : [\Q(\alpha):\Q] \le D,\; h(\alpha) \le H\} \le N_{\mathrm{North}}(D, \widetilde{H})$;
\item $\#\{Q \in \PP^2(\overline{\Q}) : [\Q(Q):\Q] \le D,\; h_{\PP^2}(Q) \le H\} \le 3\, N_{\mathrm{North}}(D, \widetilde{H})^2$.
\end{enumerate}
\end{lemma}

\begin{proof}
For (1), let $\alpha \in \overline{\Q}$ have degree $d_\alpha := [\Q(\alpha):\Q] \le D$ and $h(\alpha) \le H$, with primitive minimal polynomial $f(T) = \sum_{j=0}^{d_\alpha} a_j T^j \in \Z[T]$ ($a_{d_\alpha} > 0$). By~\cite[Proposition~1.6.6]{BG06}, its Mahler measure is $M(f) = e^{d_\alpha h(\alpha)} \le e^{DH} \le 3^{\lceil D\widetilde{H}\rceil}$, so each coefficient satisfies $|a_j| \le \binom{d_\alpha}{j} M(f) \le 2^D \cdot 3^{\lceil D\widetilde{H}\rceil}$. There are at most $(2 \cdot 2^D \cdot 3^{\lceil D\widetilde{H}\rceil} + 1)^{D+1}$ such polynomials of degree $\le D$, each with at most $D$ roots. For (2), every $Q = [x_0 : x_1 : x_2] \in \PP^2(\overline{\Q})$ lies in one of the three affine charts $x_\iota \neq 0$ ($\iota \in \{0,1,2\}$), where the two normalized coordinates lie in $\Q(Q)$ and have height $\le h_{\PP^2}(Q) \le H$, giving at most $3\, N_{\mathrm{North}}(D, \widetilde{H})^2$ points.
\end{proof}

\section{Arithmetic Descent for the Hesse Pencil}\label{sec:hesse-descent}

Consider the Hesse pencil of plane cubics over $\Q$,
\begin{equation}\label{eq:hesse-cubic}
  E_b \;:\; \mathcal{F}_b(x,y,z) \;:=\; x^3 + y^3 + z^3 - 3bxyz \;=\; 0 \;\subset\; \PP^2,
  \qquad O \;=\; [1 : -1 : 0].
\end{equation}
For $b = [u : v] \in \PP^1$ (with affine coordinate $u/v$), let $\mathcal{C} \subset \PP^1$ be the cusp divisor $v(u^3 - v^3) = 0$. For a number field $F$, write $T_b(F) \subseteq M_F^0$ for the places $\mathfrak{q}$ where $b \bmod \mathfrak{q} \in \mathcal{C}$, and for $Q \in E_b(F) \setminus \{O\}$ write $B_Q(F) \subseteq M_F^0$ for the places $\mathfrak{q}$ where $Q \bmod \mathfrak{q} = O \bmod \mathfrak{q}$ in $\PP^2_{\OF}$. We always assume $b \notin \mathcal{C}$ and $Q \neq O$, suppressing $F$ when fixed.

\begin{lemma}[Contact costs]\label{lem:contact-costs}
We have $w_F(T_b) \le 4 h(b) + \log 2$ and $w_F(B_Q) \le h_{\PP^2}(Q) + \log 2$.
\end{lemma}

\begin{proof}
For any homogeneous integral form $f$ of degree $e$ with coefficient $\ell_1$-norm $\|f\|_1$ and any representative vector $X = (X_0, \dots, X_r) \in F^{r+1} \setminus \{0\}$ with $f(X) \neq 0$, the local vanishing order of $f$ on locally primitive coordinates of $X$ at each finite place $\mathfrak{q} \in M_F^0$ is $\ord_{\mathfrak{q}}(f(X)) - e \min_i \ord_{\mathfrak{q}}(X_i) \ge 0$, and is at least $1$ at every place where $f$ vanishes on the reduction of $X$. Multiplying by $\log \#\kappa(\mathfrak{q})$, summing over $M_F^0$, and applying the product formula to $f(X)$ together with the archimedean bound $|f(X)|_v \le \|f\|_1 \max_i |X_i|_v^e$ bounds the normalized weight of such places by $e\, h_{\PP^r}(X) + \log \|f\|_1$. Apply this to $v(u^3 - v^3)$ (degree $4$, $\ell_1$-norm $2$) and to whichever of the linear forms $x + y$ or $z$ is nonzero at $Q$ (degree $1$, $\ell_1$-norm at most $2$).
\end{proof}

\begin{lemma}[The point records the twist]\label{lem:twist-field}
Let $E/K$ be an elliptic curve with $[K:\Q] \le d$, inside a fixed algebraic closure $\overline{\Q}$. There exist a parameter $b \in \overline{\Q} \setminus \{1, \zeta_3, \zeta_3^2\}$ and a pointed isomorphism $\phi : E \xrightarrow{\sim} E_b$ such that $L' := K(b, \phi)$ satisfies $[L' : \Q] \le D_0 := 72d$. Moreover, for every
\[
  P \in E(K) \setminus \bigl(E[2] \cup E[3]\bigr),
  \qquad Q := \phi(P),
  \qquad F := \Q(b, Q),
\]
one has
\begin{equation}\label{eq:KF-Lprime}
  K F \;=\; L'.
\end{equation}
\end{lemma}

\begin{proof}
For the classical Hesse normal form see~\cite[\S2, Lemma~1]{AD09}; we write the change of coordinates explicitly to track fields of definition and local reduction. Put $a := \frac{4}{3}(b^3 - 1)$ and
\[
  W := x + y + bz, \qquad X := az - b^2 W, \qquad Y := a(x - y).
\]
Direct substitution transforms~\eqref{eq:hesse-cubic} into the short Weierstrass equation
\begin{equation}\label{eq:hesse-weierstrass}
  Y^2 W \;=\; X^3 + A_b X W^2 + B_b W^3,
  \qquad A_b := -\frac{b(b^3+8)}{3},
  \qquad B_b := \frac{2(b^6 - 20b^3 - 8)}{27},
\end{equation}
invertible for $b^3 \neq 1$ and sending $O = [1:-1:0]$ to $[0:1:0]$. Its discriminant and $j$-invariant are
\[
  \Delta_b \;=\; \frac{4096}{27}(b^3 - 1)^3,
  \qquad
  j(E_b) \;=\; \frac{27 b^3(b^3 + 8)^3}{(b^3 - 1)^3}.
\]
Clearing the denominator in $j(E_b) = j(E)$ yields the degree-$12$ polynomial equation $27 b^3(b^3 + 8)^3 - j(E)(b^3 - 1)^3 = 0$ in $b$ (with leading term $27 b^{12}$) and no root at $b^3 = 1$, so $[K(b) : K] \le 12$.

Put $E$ into short Weierstrass form $y_0^2 = x_0^3 + A_0 x_0 + B_0$ over $K$~\cite[Ch.~III, \S1]{Sil09}. Any pointed isomorphism to~\eqref{eq:hesse-weierstrass} has the scaling form $(x_0, y_0) \mapsto (\lambda^2 x_0, \lambda^3 y_0)$ with $\lambda^4 A_0 = A_b$ and $\lambda^6 B_0 = B_b$~\cite[Ch.~III, \S3]{Sil09}. If $A_0 B_0 \neq 0$, equality of $j$-invariants yields $(A_b/A_0)^3 = (B_b/B_0)^2$, so $\lambda^2 = (B_b/B_0)/(A_b/A_0)$ and $[K(b,\lambda):K(b)] \le 2$; if $A_0 = 0$ (respectively $B_0 = 0$), extracting a sixth (respectively fourth) root gives $[K(b,\lambda):K(b)] \le 6$. Composing with the inverse linear change yields $\phi$ with $L' = K(b,\lambda)$ and $[L':\Q] \le 12 \cdot 6 \cdot d = 72d$.

Finally, any $\sigma \in \operatorname{Gal}(\overline{\Q} / KF)$ fixes $P$, $b$, and $Q$, and sends $\lambda \mapsto \zeta \lambda$ for some root of unity $\zeta$. Since $P \notin E[2]$, we have $y_0(P) \neq 0$, forcing $\zeta^3 = 1$. If $A_0 \neq 0$ then $\lambda^4 = A_b/A_0 \in K(b)$ forces $\zeta^4 = 1$, hence $\zeta = 1$. If $A_0 = 0$, then $x_0(P) \neq 0$ (since $x_0 = 0$ defines flexes with horizontal tangent, which lie in $E[3]$), forcing $\zeta^2 = 1$ and again $\zeta = 1$. Thus $\sigma(\lambda) = \lambda$, establishing~\eqref{eq:KF-Lprime}.
\end{proof}

\begin{lemma}[Descent at a prime: additive reduction is free]\label{lem:prime-descent}
In Lemma~\ref{lem:twist-field}, let $v \in M_F^0$ be a finite place of $F$ with $v \nmid 6$, $v \notin T_b(F)$, and lying above a rational prime unramified in $F$. For any place $w$ of $L'$ above $v$, put $\mathfrak{p} := w|_K$. Then $E$ has good reduction at $\mathfrak{p}$, and $Q \bmod v = O \bmod v$ if and only if $P \bmod \mathfrak{p} = O_E \bmod \mathfrak{p}$ on the smooth N\'eron model of $E$ at $\mathfrak{p}$.
\end{lemma}

\begin{proof}
By~\eqref{eq:KF-Lprime}, the completion $L'_w$ is the compositum of $K_{\mathfrak{p}}$ and $F_v$. Since $F_v/\Q_p$ is unramified of residue degree $f$, it is generated by a $(p^f - 1)$-st root of unity (order coprime to $p$), so $L'_w / K_{\mathfrak{p}}$ is unramified~\cite[Ch.~III, \S5]{Ser79}. Because $p \notin \{2,3\}$ and $v \notin T_b(F)$, both $b$ and $(b^3-1)^{-1}$ are integral at $w$, so~\eqref{eq:hesse-weierstrass} has unit discriminant $\Delta_b \in \mathcal{O}_{L'_w}^\times$ and its projective linear map from~\eqref{eq:hesse-cubic} is invertible over $\mathcal{O}_{L'_w}$.

Over $K_{\mathfrak{p}}$, rescale the short equation of $E$ by powers of a uniformizer $\pi_{\mathfrak{p}}$ to obtain an integral short Weierstrass equation $y_1^2 = x_1^3 + A_1 x_1 + B_1$ with $\ord_{\mathfrak{p}}(A_1) < 4$ or $\ord_{\mathfrak{p}}(B_1) < 6$. Since $L'_w / K_{\mathfrak{p}}$ is unramified, the same strict inequality holds for $\ord_w$. The isomorphism to~\eqref{eq:hesse-weierstrass} is a scaling by $\mu \in (L'_w)^\times$ satisfying $A_b = \mu^4 A_1$ and $B_b = \mu^6 B_1$. Here $\ord_w(\mu) < 0$ would contradict integrality of $A_b, B_b$, while $\ord_w(\mu) > 0$ would contradict $\ord_w(\Delta_b) = 0$. Hence $\mu \in \mathcal{O}_{L'_w}^\times$, so the equation over $\mathcal{O}_{K_{\mathfrak{p}}}$ itself has unit discriminant (good reduction at $\mathfrak{p}$), and both the unit scaling and the invertible linear transformation preserve reduction to the identity section (which is intrinsic to any good Weierstrass model at $p \ge 5$~\cite[Ch.~III, \S3; Ch.~VII, \S\S1--2]{Sil09} and unchanged by residue-field extension).
\end{proof}

\begin{proposition}[Common coordinate field and $n$-independent tuple bound]\label{prop:hesse-tuples}
Let $E/K$ be an elliptic curve with $[K:\Q] \le d$, choose $b, \phi$ as in Lemma~\ref{lem:twist-field}, and let $S \subset M_K^0$ consist of $s$ finite places. Let $\mathcal{P} \subseteq \mathcal{I}(E/K, S)$ be any finite subset of cardinality $N > 12$. For $0 < \delta < 1/2$, set
\begin{equation}\label{eq:C-d-delta}
  D_0 := 72d, \qquad
  C(d, \delta) := 3 D_0(D_0 + 1) + 5 + \frac{2}{\delta}, \qquad
  H(P) := 1 + h(b) + h_{\PP^2}\bigl(\phi(P)\bigr).
\end{equation}
Then there exist a subfield $F \subseteq L'$ with $d_F = [F:\Q] \le D_0$ and a nonempty subset $\mathcal{P}_* \subseteq \mathcal{P}$ with
\begin{equation}\label{eq:Pstar-size}
  \#\mathcal{P}_* \;\ge\; \frac{\delta}{2}(1 - \delta)^{D_0 s}\,\frac{N - 12}{2^{D_0!}}
\end{equation}
such that $\Q(b, \phi(P)) = F$ for every $P \in \mathcal{P}_*$, and for every integer $n \ge 1$ and every $n$-tuple $(P_1, \dots, P_n) \in \mathcal{P}_*^n$ (repetitions allowed), the point $(b, Q_1, \dots, Q_n)$ with $Q_i := \phi(P_i)$ has coordinate field $F$ and satisfies
\begin{equation}\label{eq:tuple-contact-bound}
  d(F) + w_F\!\left(\Bigl(T_b(F) \cup \bigcup_{i=1}^n B_{Q_i}(F)\Bigr) \setminus \{v : v \mid 6\}\right)
  \;\le\; C(d, \delta) \min_{1 \le i \le n} H(P_i).
\end{equation}
\end{proposition}

\begin{proof}
Removing $E[2] \cup E[3]$ deletes at most $11$ points from $\mathcal{P} \subseteq E(K)\setminus\{O_E\}$ (at most $12$ points in $E[2]\cup E[3]$ including $O_E$; finite $2$-torsion has $y_0 = 0$, and $3$-torsion satisfies the quartic $(3x_0^2 + A_0)^2 = 12x_0(x_0^3 + A_0 x_0 + B_0)$). Partitioning the remaining at least $N - 12$ points by their coordinate field $\Q(b, \phi(P)) \subseteq L'$ and applying Lemma~\ref{lem:subfields} yields a subfield $F \subseteq L'$ (of degree $d_F \le D_0$) and a subset $\mathcal{P}_0 \subseteq \mathcal{P} \setminus (E[2] \cup E[3])$ with $\#\mathcal{P}_0 \ge (N - 12)/2^{D_0!}$ on which $\Q(b, \phi(P)) = F$.

Let $T_{\mathrm{ram}} \subseteq M_F^0$ consist of all places of $F$ above rational primes dividing $\Disc(F/\Q)$. Since each rational prime $p$ contributes at most $\log p$ to $w_F(T_{\mathrm{ram}})$, we have $w_F(T_{\mathrm{ram}}) \le \log |\Disc(F/\Q)| = d_F\, d(F)$. Applying Lemmas~\ref{lem:hadamard} and~\ref{lem:contact-costs} to a single point $(b, \phi(P))$ (whose factor-height sum is $H(P) - 1$) gives
\begin{align}
  d(F) + w_F\bigl(T_{\mathrm{ram}} \cup T_b(F)\bigr)
  &\le (d_F + 1)\bigl[\log d_F + 2(d_F - 1)(H(P) - 1)\bigr] + 4h(b) + \log 2 \notag\\
  &\le \bigl(3 D_0(D_0 + 1) + 5\bigr) H(P) \label{eq:ram-cusp-bound}
\end{align}
for every $P \in \mathcal{P}_0$.

For each $P \in \mathcal{P}_0$, set $B(P) := B_{\phi(P)}(F) \setminus (T_{\mathrm{ram}} \cup T_b(F) \cup \{v : v \mid 6\})$. For any $v \in B(P)$ and any place $w$ of $L'$ above $v$, Lemma~\ref{lem:prime-descent} implies that $E$ has good reduction at $\mathfrak{p} = w|_K$ and $P \bmod \mathfrak{p} = O_E \bmod \mathfrak{p}$. Since $P \in \mathcal{I}(E/K, S)$, we must have $\mathfrak{p} \in S$. Thus all places in $\bigcup_{P \in \mathcal{P}_0} B(P)$ lie above the at most $s$ rational primes below $S$, forming a pool of at most $R := D_0 s$ places of $F$. By Lemma~\ref{lem:contact-costs}, $w_F(B(P)) \le h_{\PP^2}(\phi(P)) + \log 2 \le H(P)$. Applying Lemma~\ref{lem:compression} with indicator vectors in $\Q^R$ and $C = 1$ yields $\mathcal{P}_* \subseteq \mathcal{P}_0$ satisfying~\eqref{eq:Pstar-size} and $w_F(\bigcup_{P \in \mathcal{P}_*} B(P)) \le (2/\delta) \min_{\mathcal{P}_*} H$. Adding~\eqref{eq:ram-cusp-bound} proves~\eqref{eq:tuple-contact-bound}.
\end{proof}

\section{Strong Projective Log Resolution and Positivity on \texorpdfstring{$X_n$}{X\_n}}\label{sec:logres}

We now construct the geometric input to Premise~$\VA$ on the $n$-fold fiber product of the Hesse elliptic surface. The core geometric architecture---embedding correlated points on elliptic curves into $n$-fold fiber powers of the Hesse pencil with zero-section boundary, computing the canonical bundle, and establishing logarithmic positivity after desingularization---is due to Abramovich~\cite[\S\S1--2, especially \S2.1, Lemmas~2--3]{Abr97} (and extended over varying bounded-degree fields in~\cite{Pac99}). Here we make every geometric ingredient explicit and effective over $\Q$: we give a direct Poincar\'e-residue proof of effective logarithmic discrepancy, certify explicit quantitative bigness of $8 L_n - \widetilde{H}_{\mathrm{tot}}$ with exact Segre height cancellation, and spread the resolution integrally; Figure~\ref{fig:hesse-pencil} illustrates the singular $I_3$ fibers of $\mathcal{H}$ and the local normal-crossings resolution $\rho : \widetilde{X}_n \to X_n$.

\subsection{Geometry of the Hesse surface and \texorpdfstring{$X_n$}{X\_n}}

Let $\mathcal{H} \subset \PP^1 \times \PP^2$ be the Hesse surface over $\Q$ defined in coordinates $([u:v], [x:y:z])$ by
\begin{equation}\label{eq:hesse-surface}
  v(x^3 + y^3 + z^3) \;=\; 3 u x y z,
\end{equation}
with projections $\pi_{\mathcal{H}} : \mathcal{H} \to \PP^1$ and $q_{\mathcal{H}} : \mathcal{H} \to \PP^2$. Write $B := \pi_{\mathcal{H}}^*\mathcal{O}_{\PP^1}(1)$, $J := q_{\mathcal{H}}^*\mathcal{O}_{\PP^2}(1)$, and $O_{\mathcal{H}} := \PP^1 \times \{O\} \subset \mathcal{H}$ (often denoted simply $O$).

\begin{lemma}[Structure of the Hesse surface $\mathcal{H}$]\label{lem:hesse-surface}
Over $\Q$:
\begin{enumerate}
\item $q_{\mathcal{H}} : \mathcal{H} \to \PP^2$ is the blowup of $\PP^2$ at the nine reduced geometric base points $[1:-\zeta_3^j:0]$, $[1:0:-\zeta_3^j]$, $[0:1:-\zeta_3^j]$ ($j \in \{0,1,2\}$), so $\mathcal{H}$ is a smooth, projective, geometrically integral rational surface.
\item Denoting the nine exceptional $(-1)$-curves over $\overline{\Q}$ by $E_1, \dots, E_9$ with $E_9 = O_{\mathcal{H}}$, the divisor $\sum_{a=1}^8 E_a$ descends to $\Q$, and in $\Pic(\mathcal{H})$ one has
\begin{equation}\label{eq:hesse-pic}
  B \;\sim\; 3J - \sum_{a=1}^9 E_a, \qquad
  K_{\mathcal{H}} \;\sim\; -B, \qquad
  \omega_{\mathcal{H}/\PP^1} \;\cong\; \mathcal{O}_{\mathcal{H}}(B).
\end{equation}
\item $\pi_{\mathcal{H}} : \mathcal{H} \to \PP^1$ is flat, projective, and smooth outside $\mathcal{C} = \{v(u^3 - v^3) = 0\}$. Over each $b_0 \in \mathcal{C}(\overline{\Q})$, the fiber $E_{b_0}$ is a reduced triangle of three smooth rational curves meeting transversely at three nodes disjoint from $E_1, \dots, E_9$. At every node $p_0 \in E_{b_0}(\overline{\Q})$, there exist \'etale local coordinates $(x_0, y_0)$ and a local parameter $t$ of $\PP^1$ at $b_0$ in which $\pi_{\mathcal{H}}$ is given by $x_0 y_0 = t$. The zero section $O_{\mathcal{H}}$ meets every fiber transversely at a smooth point.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) The base locus $x^3 + y^3 + z^3 = xyz = 0$ consists of the nine displayed points; by $S_3$-symmetry, at $[1:-\zeta_3^j:0]$ the gradients $(3, 3\zeta_3^{2j}, 0)$ and $(0, 0, -\zeta_3^j)$ are linearly independent, so the base locus is smooth of degree $9$ and $\mathcal{H} = \operatorname{Bl}_9(\PP^2)$.

(2) Since $E_9 = O_{\mathcal{H}}$ and $\sum_{a=1}^9 E_a$ are $\Q$-rational, so is $\sum_{a=1}^8 E_a$. Each fiber is the strict transform of a plane cubic through all nine points, giving $B \sim 3J - \sum_{a=1}^9 E_a$. The blowup canonical formula gives $K_{\mathcal{H}} \sim -3J + \sum_{a=1}^9 E_a \sim -B$, and $\omega_{\mathcal{H}/\PP^1} \cong \mathcal{O}_{\mathcal{H}}(-B + 2B) = \mathcal{O}_{\mathcal{H}}(B)$.

(3) Flatness follows since $\mathcal{H}$ is integral, $\PP^1$ is a smooth curve, and $\pi_{\mathcal{H}}$ is dominant. Over $b_0 = [1:0]$,~\eqref{eq:hesse-surface} becomes $xyz = 0$ (three coordinate lines with nodes $[1:0:0],[0:1:0],[0:0:1]$, disjoint from the base points). Over $v = 1$, singular points satisfy $x^2 = byz, y^2 = bxz, z^2 = bxy$, forcing $xyz \neq 0$ and $b = \zeta_3^j$ ($j \in \{0,1,2\}$), where
\[
  x^3 + y^3 + z^3 - 3\zeta_3^j xyz \;=\; \prod_{k=0}^2 \bigl(\zeta_3^j x + \zeta_3^k y + \zeta_3^{-k} z\bigr)
\]
is a triangle of three lines meeting at $[\zeta_3^{-j}:1:1], [\zeta_3^{-j}:\zeta_3:\zeta_3^2], [\zeta_3^{-j}:\zeta_3^2:\zeta_3]$ (all with $xyz \neq 0$, hence disjoint from $E_1, \dots, E_9$). Taking $t = v/u$ at $\infty$ or $t = b - \zeta_3^j$ at $\zeta_3^j$, the two lines through any node define regular local parameters $(x_0, y_0)$ on $\PP^2$ while the third line and the coefficient of $t$ in~\eqref{eq:hesse-surface} are units; absorbing their ratio into $x_0$ yields $x_0 y_0 = t$. Finally, $O_{\mathcal{H}}$ avoids all nodes and $B \cdot O_{\mathcal{H}} = 1$.
\end{proof}

Fix $n \ge 1$ and form the $n$-fold fiber product over $\PP^1$,
\[
  X_n \;:=\; \mathcal{H} \times_{\PP^1} \cdots \times_{\PP^1} \mathcal{H} \;\subset\; Y_n \;:=\; \PP^1 \times (\PP^2)^n,
\]
cut out in $Y_n$ by the $n$ multihomogeneous hypersurfaces
\begin{equation}\label{eq:Vn-eqs}
  \mathcal{V}_i \;:\; v(x_i^3 + y_i^3 + z_i^3) \;=\; 3 u x_i y_i z_i \qquad (1 \le i \le n).
\end{equation}
Let $\pi : X_n \to \PP^1$, $p_i : X_n \to \mathcal{H}$, and $q_i = q_{\mathcal{H}} \circ p_i : X_n \to \PP^2$ be the projections. Denote $B := \pi^*\mathcal{O}_{\PP^1}(1)$, $J_i := q_i^*\mathcal{O}_{\PP^2}(1)$, $O_i := p_i^*(O_{\mathcal{H}})$, and the boundary divisor
\begin{equation}\label{eq:Dn-def}
  D_n \;:=\; \pi^*\mathcal{C} + \sum_{i=1}^n O_i \;\sim\; 4B + \sum_{i=1}^n O_i.
\end{equation}

\begin{lemma}[Complete intersection structure, normality, and dualizing sheaf]\label{lem:Xn-structure}
For every $n \ge 1$:
\begin{enumerate}
\item $X_n \subset Y_n$ is a global complete intersection of codimension $n$ (hence Cohen--Macaulay and Gorenstein of dimension $n+1$), geometrically integral, and normal, with $\Sing(X_n) \subset \pi^{-1}(\mathcal{C})$ of codimension $3$ (empty for $n=1$).
\item $\omega_{X_n} \cong \mathcal{O}_{X_n}\bigl((n-2)B\bigr)$.
\item $D_n$ is a reduced effective Cartier divisor on $X_n$ and $\omega_{X_n}(D_n) \cong \mathcal{O}_{X_n}\bigl((n+2)B + \sum_{i=1}^n O_i\bigr)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Flatness of $\pi_{\mathcal{H}}$ implies flatness of $\pi$ of relative dimension $n$, so every component of $X_n$ has dimension $n+1 = \dim Y_n - n$. Thus $X_n$ is a global complete intersection in the smooth variety $Y_n$, hence Cohen--Macaulay and Gorenstein. Over $\PP^1 \setminus \mathcal{C}$, $X_n^\circ := \pi^{-1}(\PP^1 \setminus \mathcal{C})$ is smooth and geometrically connected. Near $p = (b_0, Q_1, \dots, Q_n)$ over $b_0 \in \mathcal{C}(\overline{\Q})$, relabeling so that $Q_1, \dots, Q_k$ are nodes of $E_{b_0}$ and $Q_{k+1}, \dots, Q_n$ are smooth points, Lemma~\ref{lem:hesse-surface}(3) gives an \'etale chart inside $\Aff^{n+k+1}$ with coordinates $(t, x_1, y_1, \dots, x_k, y_k, \xi_{k+1}, \dots, \xi_n)$ defined by
\begin{equation}\label{eq:etale-chart}
  g_i \;:=\; x_i y_i - t \;=\; 0 \qquad (1 \le i \le k).
\end{equation}
The Jacobian of $(g_1, \dots, g_k)$ drops rank precisely where at least two pairs $(x_i, y_i)$ vanish (forcing $t = 0$), a locus of codimension $3$. Hence $X_n$ satisfies Serre's $R_1$ and $S_2$ conditions with smooth geometrically connected dense open $X_n^\circ$, so $X_n$ is geometrically integral and normal.

(2) Since $\omega_{Y_n} \cong \mathcal{O}_{Y_n}(-2; -3, \dots, -3)$ and $\mathcal{V}_i$ has multidegree $(1; 0, \dots, 3, \dots, 0)$, complete-intersection adjunction yields $\omega_{X_n} \cong \mathcal{O}_{Y_n}(n-2; 0, \dots, 0)|_{X_n} = \mathcal{O}_{X_n}((n-2)B)$.

(3) Each $O_i = p_i^*(O_{\mathcal{H}})$ is Cartier. In the chart~\eqref{eq:etale-chart}, $\pi^*\mathcal{C}$ is cut out by $t = 0$, giving the reduced union $\{x_1 y_1 = \dots = x_k y_k = 0\}$ of $2^k$ coordinate $n$-planes, while each $O_j$ through $p$ has $j > k$ (since $O$ is smooth on $E_{b_0}$) and is cut out by the free smooth coordinate $\xi_j = 0$. Hence $D_n$ is reduced effective Cartier, and (2) gives $\omega_{X_n}(D_n)$.
\end{proof}

\subsection{Strong projective log resolution and effective log discrepancy}

\begin{lemma}[Strong log resolution and effective logarithmic discrepancy]\label{lem:logres}
For every $n \ge 1$, one can algorithmically compute a projective birational morphism $\rho : \widetilde{X}_n \to X_n$ over $\Q$ such that:
\begin{enumerate}
\item $\widetilde{X}_n$ is smooth, projective, and geometrically integral over $\Q$;
\item $\rho$ is an isomorphism over $X_n \setminus D_n$;
\item $\widetilde{D}_n := (\rho^{-1}(D_n))_{\mathrm{red}}$ is a reduced divisor with geometric normal crossings on $\widetilde{X}_n$;
\item setting $L_n := K_{\widetilde{X}_n} + \widetilde{D}_n$, there exists an effective Cartier divisor $E_{\mathrm{eff}} \ge 0$ supported on $\widetilde{D}_n$ such that
\begin{equation}\label{eq:eff-discrepancy}
  L_n \;\sim\; \rho^*\!\left((n+2)B + \sum_{i=1}^n O_i\right) + E_{\mathrm{eff}}.
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
Algorithmic canonical resolution of singularities and principalization in characteristic zero (\cite[Theorems~1.6 and~1.10]{BM97}, \cite[Theorem~2.9.7]{Vil89}, \cite[Theorems~3.35--3.36]{Kol07}; building on~\cite{Hir64}), applied over $\Q$ first to resolve $\Sing(X_n) \subset D_n$ and then to principalize the pullback ideal of $D_n$ over the boundary, produces $\rho : \widetilde{X}_n \to X_n$ satisfying (1)--(3).

For (4), the canonical isomorphism $\rho^*\omega_{X_n}(D_n) \cong \omega_{\widetilde{X}_n}(\widetilde{D}_n)$ over $\widetilde{X}_n \setminus \widetilde{D}_n$ defines a rational section $s_{\mathrm{dis}}$ of $\omega_{\widetilde{X}_n}(\widetilde{D}_n) \otimes \rho^*\omega_{X_n}(D_n)^{-1}$ with $E_{\mathrm{eff}} = \operatorname{div}(s_{\mathrm{dis}})$ supported on $\widetilde{D}_n$. To prove $E_{\mathrm{eff}} \ge 0$, it suffices to show that at every geometric point $\tilde{p} \in \widetilde{X}_n(\overline{\Q})$ over $p = \rho(\tilde{p})$, the pullback of a local generator of $\omega_{X_n}(D_n)_p$ lies in $\bigwedge^{n+1}\Omega^1_{\widetilde{X}_n}(\log \widetilde{D}_n)_{\tilde{p}}$.

Write $p = (b_0, Q_1, \dots, Q_n)$ and $I_0 := \{j : Q_j = O\}$. If $b_0 \notin \mathcal{C}$, $X_n$ is smooth at $p$ with local coordinates $(t, \xi_1, \dots, \xi_n)$ where $\xi_j = 0$ defines $O_j$ for $j \in I_0$, so $\omega_{X_n}(D_n)_p$ is generated by $dt \wedge \bigwedge_{j \in I_0} (d\xi_j/\xi_j) \wedge \bigwedge_{j \notin I_0} d\xi_j$. If $b_0 \in \mathcal{C}$, work in the \'etale complete-intersection chart~\eqref{eq:etale-chart} with $g_i = x_i y_i - t = 0$ ($1 \le i \le k$). By local complete-intersection adjunction, $\omega_{X_n,p}$ is generated across the entire chart by a section $\eta$ characterized on $t \neq 0$ by the Poincar\'e-residue wedge identity
\[
  \eta \wedge dg_1 \wedge \dots \wedge dg_k \;=\; dt \wedge \bigwedge_{i=1}^k (dx_i \wedge dy_i) \wedge \bigwedge_{j=k+1}^n d\xi_j.
\]
Testing $\eta_0 := dt \wedge \bigwedge_{i=1}^k (dx_i/x_i) \wedge \bigwedge_{j=k+1}^n d\xi_j$ against $dg_i = x_i dy_i + y_i dx_i - dt$, every $-dt$ term cancels against $dt$ and every $y_i dx_i$ term cancels against $dx_i/x_i$, leaving $\frac{dx_i}{x_i} \wedge x_i dy_i = dx_i \wedge dy_i$. Hence $\eta = \pm \eta_0$ on $t \neq 0$. Since $D_n$ is locally cut out by $t \prod_{j \in I_0} \xi_j = 0$, the sheaf $\omega_{X_n}(D_n)_p$ is generated by
\begin{equation}\label{eq:dlog-gen}
  \Omega_{\mathrm{log}} \;:=\; \pm \frac{dt}{t} \wedge \bigwedge_{i=1}^k \frac{dx_i}{x_i} \wedge \bigwedge_{j \in I_0} \frac{d\xi_j}{\xi_j} \wedge \bigwedge_{j \in \{k+1,\dots,n\}\setminus I_0} d\xi_j.
\end{equation}
Choose regular \'etale coordinates $(z_1, \dots, z_{n+1})$ on $\widetilde{X}_n$ at $\tilde{p}$ in which $\widetilde{D}_n$ is cut out by $z_1 \cdots z_q = 0$. Every denominator factor $f$ in the local generator of $\omega_{X_n}(D_n)_p$ (namely $\xi_j$ for $j \in I_0$ when $b_0 \notin \mathcal{C}$, and $t, x_i, \xi_j$ in~\eqref{eq:dlog-gen} when $b_0 \in \mathcal{C}$) vanishes exclusively along $D_n$ (as $x_i = 0$ forces $t = x_i y_i = 0$ on $X_n$), so in the UFD $\mathcal{O}_{\widetilde{X}_n,\tilde{p}}^{\mathrm{\acute{e}t}}$ we have $\rho^*(f) = u_f \prod_{a=1}^q z_a^{e_{f,a}}$ for a unit $u_f$ and $e_{f,a} \ge 0$. Thus $\rho^*(df/f) = du_f/u_f + \sum_{a=1}^q e_{f,a} dz_a/z_a \in \Omega^1_{\widetilde{X}_n}(\log \widetilde{D}_n)_{\tilde{p}}$, while every numerator differential pulls back into $\Omega^1_{\widetilde{X}_n,\tilde{p}}$. Taking the $(n+1)$-fold wedge shows that the pullback of the local generator lies in $\omega_{\widetilde{X}_n}(\widetilde{D}_n)_{\tilde{p}}$, proving $E_{\mathrm{eff}} \ge 0$ and~\eqref{eq:eff-discrepancy}.
\end{proof}

\begin{figure}[t]
\centering
\resizebox{\textwidth}{!}{%
\definecolor{newGreenEdge}{RGB}{18,96,46}
\definecolor{priorGreenFill}{RGB}{212,240,218}
\definecolor{cuspRed}{RGB}{176,32,32}
\definecolor{cuspRedFill}{RGB}{248,224,224}
\definecolor{smoothBlue}{RGB}{32,90,156}
\definecolor{smoothBlueFill}{RGB}{228,240,252}
\definecolor{secGray}{RGB}{110,118,128}
\definecolor{excPurple}{RGB}{120,48,148}
\begin{tikzpicture}[
    font=\footnotesize,
    >=Stealth,
    paneltitle/.style={font=\fontsize{7.8}{9.0}\selectfont\bfseries, align=center},
    microtext/.style={font=\fontsize{6.3}{7.4}\selectfont, align=center},
    tinytext/.style={font=\fontsize{5.9}{6.9}\selectfont, align=center},
    compacttext/.style={font=\fontsize{5.5}{6.4}\selectfont, align=center}
]

\begin{scope}[shift={(0.00, 0.55)}]
    \node[paneltitle, anchor=west] at (-0.25, 5.42)
        {(a) Hesse elliptic surface $\mathcal{H} = \mathrm{Bl}_9(\mathbb{P}^2) \to \mathbb{P}^1_b$: $v(x^3+y^3+z^3) = 3uxyz$};

    \fill[black!3, rounded corners=4pt] (-0.25, 1.32) rectangle (9.65, 5.12);
    \draw[black!22, rounded corners=4pt] (-0.25, 1.32) rectangle (9.65, 5.12);

    \foreach \yy in {3.82, 3.32, 1.92} {
        \draw[secGray!55, densely dotted, line width=0.7pt] (0.05, \yy) -- (9.30, \yy);
    }
    \node[tinytext, text=secGray] at (2.12, 4.00) {$E_1,\dots,E_8$};

    \draw[newGreenEdge, line width=1.65pt] (0.05, 2.58) -- (9.30, 2.58);

    \foreach \xc/\blab in {1.15/{$b=1$}, 3.10/{$b=\zeta_3$}, 5.05/{$b=\zeta_3^2$}, 8.65/{$b=\infty$}} {
        \fill[cuspRedFill, opacity=0.55] (\xc, 4.18) -- (\xc-0.54, 1.82) -- (\xc+0.54, 1.82) -- cycle;
        \draw[cuspRed, line width=1.15pt]
            ($(\xc, 4.18)!-0.11!(\xc-0.54, 1.82)$) -- ($(\xc, 4.18)!1.11!(\xc-0.54, 1.82)$);
        \draw[cuspRed, line width=1.15pt]
            ($(\xc, 4.18)!-0.11!(\xc+0.54, 1.82)$) -- ($(\xc, 4.18)!1.11!(\xc+0.54, 1.82)$);
        \draw[cuspRed, line width=1.15pt]
            (\xc-0.66, 1.82) -- (\xc+0.66, 1.82);
        \foreach \nx/\ny in {\xc/4.18, {\xc-0.54}/1.82, {\xc+0.54}/1.82} {
            \fill[white] (\nx, \ny) circle (2.1pt);
            \draw[cuspRed, thick] (\nx, \ny) circle (2.1pt);
        }
        \fill[newGreenEdge] ({\xc - 0.54*0.678}, 2.58) circle (2.2pt);

        \draw[cuspRed!50, dashed] (\xc, 1.48) -- (\xc, 0.42);
        \fill[cuspRed] (\xc, 0.42) circle (2.5pt);
        \node[microtext, text=cuspRed, below=3pt] at (\xc, 0.42) {\blab};
    }

    \def\xs{6.72}
    \fill[smoothBlueFill, opacity=0.75] (\xs, 3.02) ellipse (0.50cm and 1.22cm);
    \draw[smoothBlue, line width=1.35pt]
        (\xs, 4.22) .. controls (\xs+0.55, 4.12) and (\xs+0.55, 1.92) .. (\xs, 1.82)
                    .. controls (\xs-0.55, 1.92) and (\xs-0.55, 4.12) .. (\xs, 4.22);
    \draw[smoothBlue, thick]
        (\xs-0.11, 3.42) .. controls (\xs+0.07, 3.18) and (\xs+0.07, 2.86) .. (\xs-0.11, 2.62);
    \draw[smoothBlue, thick]
        (\xs-0.02, 3.33) .. controls (\xs-0.15, 3.14) and (\xs-0.15, 2.90) .. (\xs-0.02, 2.71);

    \fill[newGreenEdge] (\xs-0.39, 2.58) circle (2.4pt);
    \fill[smoothBlue] (\xs+0.36, 3.68) circle (2.3pt);
    \node[tinytext, text=smoothBlue, fill=white, fill opacity=0.88, text opacity=1,
          inner sep=1.2pt, rounded corners=1pt, anchor=west] at (\xs+0.42, 3.74) {$Q{=}\phi(P)$};

    \node[microtext, text=cuspRed] at (3.10, 4.82)
        {Four $I_3$ cusp fibers over $\mathcal{C} = \{v(u^3 - v^3) = 0\}$};
    \node[microtext, text=smoothBlue] at (\xs+0.32, 4.82) {\textbf{Smooth $E_b$}};

    \node[compacttext, text=newGreenEdge, fill=white, fill opacity=0.95, text opacity=1,
          draw=newGreenEdge!50, inner sep=1.6pt, rounded corners=1.4pt] at (2.12, 2.98)
        {\textbf{Zero section $O=[1:-1:0]$}\\[-0.5pt](smooth locus)};

    \draw[smoothBlue!60, dashed] (\xs, 1.48) -- (\xs, 0.42);
    \fill[smoothBlue] (\xs, 0.42) circle (2.5pt);
    \node[microtext, text=smoothBlue, below=3pt] at (\xs, 0.42) {\textbf{$b \notin \mathcal{C}$}};

    \draw[->, thick] (0.04, 1.22) -- (0.04, 0.52) node[midway, right=2pt, font=\scriptsize] {$\pi_{\mathcal{H}}$};
    \draw[thick] (-0.10, 0.42) -- (9.32, 0.42);
    \node[font=\scriptsize\bfseries, anchor=west] at (9.36, 0.42) {$\mathbb{P}^1_b$};

    \node[tinytext, text=black!72] at (4.70, -0.24)
        {Away from $\{2,3\}\cup T_b\cup T_{\mathrm{ram}}$: good reduction at $\mathfrak{p}$ (additive primes free)};
\end{scope}

\begin{scope}[shift={(10.35, 0.55)}]
    \node[paneltitle] at (2.56, 5.42)
        {(b) Local resolution over $\pi^*\mathcal{C}$};

    \fill[cuspRedFill!38, rounded corners=3pt] (0.00, 3.04) rectangle (5.12, 5.12);
    \draw[cuspRed!65, thick, rounded corners=3pt] (0.00, 3.04) rectangle (5.12, 5.12);
    \node[tinytext, text=cuspRed, anchor=north west] at (0.14, 5.04)
        {\textbf{$X_n$ over $\mathcal{C}$}: node crossings};

    \draw[cuspRed, line width=1.15pt] (1.26, 3.36) -- (3.86, 4.66);
    \draw[cuspRed, line width=1.15pt] (1.26, 4.66) -- (3.86, 3.36);
    \draw[cuspRed!80, line width=1.05pt, dashed] (2.56, 3.30) -- (2.56, 4.74);
    \fill[white] (2.56, 4.01) circle (3.2pt);
    \draw[cuspRed, very thick] (2.56, 4.01) circle (3.2pt);
    \node[tinytext, text=cuspRed, anchor=west] at (2.72, 4.01) {singular locus};
    \node[tinytext, text=black!74] at (2.56, 3.19) {$x_i y_i = t$ ($1 \le i \le k$)};

    \draw[<-, very thick, excPurple] (1.55, 2.96) -- (1.55, 2.38)
        node[midway, right=4pt, align=left, font=\fontsize{6.3}{7.3}\selectfont\bfseries, text=excPurple]
        {$\rho : \widetilde{X}_n \to X_n$\\[-1pt](iso.\ on $X_n \setminus D_n$)};

    \fill[priorGreenFill!40, rounded corners=3pt] (0.00, 0.00) rectangle (5.12, 2.30);
    \draw[newGreenEdge!80, thick, rounded corners=3pt] (0.00, 0.00) rectangle (5.12, 2.30);
    \node[tinytext, text=newGreenEdge, anchor=north west] at (0.14, 2.24)
        {\textbf{$\widetilde{X}_n$}: smooth, GNC boundary $\widetilde{D}_n$};

    \draw[excPurple, line width=1.45pt] (0.66, 0.98) .. controls (1.88, 1.28) and (3.24, 1.28) .. (4.46, 0.98);
    \node[tinytext, text=excPurple] at (2.56, 1.54) {$E_{\mathrm{eff}} \ge 0$};

    \draw[cuspRed, line width=1.1pt] (1.24, 0.56) -- (1.46, 1.54);
    \draw[cuspRed, line width=1.1pt] (3.88, 0.56) -- (3.66, 1.54);
    \draw[newGreenEdge, line width=1.35pt] (0.58, 0.72) -- (4.30, 0.72);
    \node[tinytext, text=newGreenEdge, anchor=west] at (4.36, 0.72) {$\widetilde{O}_i$};

    \fill[excPurple] (1.367, 1.119) circle (2.0pt);
    \fill[excPurple] (3.753, 1.119) circle (2.0pt);
    \fill[newGreenEdge] (1.276, 0.72) circle (2.0pt);
    \fill[newGreenEdge] (3.844, 0.72) circle (2.0pt);

    \node[tinytext, text=black!80] at (2.56, 0.27)
        {$A_n = 8(K_{\tilde{X}_n}+\widetilde{D}_n) - \widetilde{H}_{\mathrm{tot}}$ big};

    \node[compacttext, text=black!72] at (2.56, -0.24)
        {Height cancellation (Lem.\ 2.3) $\implies$ Premise $(\mathrm{V}_{\mathrm{A}})$};
\end{scope}

\end{tikzpicture}
}
\caption{Geometric structure of the Hesse elliptic surface and its $n$-fold log resolution (Section~\ref{sec:logres}). (a)~The fibration $\mathcal{H} = \operatorname{Bl}_9(\PP^2) \to \PP^1_b$ has four Kodaira $I_3$ triangle fibers over $\mathcal{C} = \{v(u^3 - v^3) = 0\}$, and the zero section $O = [1:-1:0]$ meets every fiber transversely in its smooth locus. (b)~Over $\pi^*\mathcal{C}$, local node crossings $x_i y_i = t$ ($1 \le i \le k$) are resolved by $\rho : \widetilde{X}_n \to X_n$ (an isomorphism over $X_n \setminus D_n$) into a geometric normal-crossings boundary $\widetilde{D}_n$ (including strict transforms $\widetilde{O}_i$ of $O_i$) with effective logarithmic discrepancy $E_{\mathrm{eff}} \ge 0$ (Lemma~\ref{lem:logres}).}
\label{fig:hesse-pencil}
\end{figure}

\subsection{Bigness of \texorpdfstring{$8 L_n - \widetilde{H}_{\mathrm{tot}}$}{8L\_n - H\_tot}, integral spreading, and master height inequality}

On $X_n \subset Y_n = \PP^1 \times (\PP^2)^n$, define the very ample total height bundle
\[
  H_{\mathrm{tot}} \;:=\; n B + \sum_{i=1}^n J_i \;=\; \mathcal{O}_{Y_n}(n; 1, \dots, 1)\big|_{X_n},
  \qquad
  \widetilde{H}_{\mathrm{tot}} \;:=\; \rho^* H_{\mathrm{tot}},
  \qquad
  A_n \;:=\; 8 L_n - \widetilde{H}_{\mathrm{tot}}.
\]

\begin{lemma}[Bigness and exact Segre presentation]\label{lem:bigness}
For every $n \ge 1$:
\begin{enumerate}
\item The line bundle $A_n = 8 L_n - \widetilde{H}_{\mathrm{tot}}$ is big on $\widetilde{X}_n$. Explicitly, there exists a $\Q$-effective divisor $G_{\mathcal{H}} \in |116 J - 41\sum_{a=1}^8 E_a|$ on $\mathcal{H}$ such that
\begin{equation}\label{eq:6A-decomp}
  6 A_n \;\sim\; \widetilde{H}_{\mathrm{tot}} + \rho^*\!\left(96 B + \sum_{i=1}^n p_i^*(7 O_{\mathcal{H}} + G_{\mathcal{H}})\right) + 48 E_{\mathrm{eff}}.
\end{equation}
\item One can compute globally generated line bundles $M_0, M_1$ over $\Q$ with $L_n \cong M_1 \otimes M_0^{-1}$, together with generating $\Q$-bases $\mathcal{S}_{M_1}, \mathcal{S}_{M_0}$ and the pulled-back ordered Segre monomials $\mathcal{S}_{\widetilde{H}_{\mathrm{tot}}}$ of $\prod_{i=1}^n \beta_i \alpha_i$ ($\beta_i \in \{u, v\}$, $\alpha_i \in \{x_i, y_i, z_i\}$), such that equipping $L_n$ with $(\mathcal{S}_{M_1}, \mathcal{S}_{M_0})$ and $A_n$ with $(\mathcal{S}_{M_1}^{\otimes 8},\, \mathcal{S}_{M_0}^{\otimes 8} \otimes \mathcal{S}_{\widetilde{H}_{\mathrm{tot}}})$ gives the exact identity
\begin{equation}\label{eq:hesse-height-cancel}
  h_{L_n}(\tilde{z}) - \frac{1}{8} h_{A_n}(\tilde{z})
  \;=\; \frac{1}{8} \sum_{i=1}^n \bigl(h(b) + h_{\PP^2}(Q_i)\bigr)
\end{equation}
for every $\tilde{z} \in \widetilde{X}_n(\overline{\Q})$ with image $z = \rho(\tilde{z}) = (b, Q_1, \dots, Q_n) \in X_n(\overline{\Q})$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) By~\eqref{eq:eff-discrepancy}, $A_n \sim \rho^*\bigl(16 B + \sum_{i=1}^n p_i^*(8 O_{\mathcal{H}} + 7 B - J)\bigr) + 8 E_{\mathrm{eff}}$. On $\mathcal{H} = \operatorname{Bl}_9(\PP^2)$, substituting $B \sim 3J - \sum_{a=1}^9 E_a$ and $O_{\mathcal{H}} = E_9$ from~\eqref{eq:hesse-pic} gives
\[
  N_{\mathcal{H}} \;:=\; 8 O_{\mathcal{H}} + 7B - J \;=\; E_9 + 20J - 7\sum_{a=1}^8 E_a,
\]
whence $6 N_{\mathcal{H}} - (B + J) = 7 E_9 + R_1$, where $R_1 := 116 J - 41\sum_{a=1}^8 E_a$ is defined over $\Q$. From $J^2 = 1$, $J \cdot E_a = 0$, $E_a \cdot E_b = -\delta_{ab}$ we compute
\[
  R_1^2 \;=\; 116^2 - 8 \cdot 41^2 \;=\; 13456 - 13448 \;=\; 8,
  \qquad
  K_{\mathcal{H}} \cdot R_1 \;=\; -B \cdot R_1 \;=\; -(3 \cdot 116 - 8 \cdot 41) \;=\; -20.
\]
Since $(K_{\mathcal{H}} - R_1) \cdot J = -119 < 0$ and $J$ is nef, $h^2(\mathcal{H}, R_1) = h^0(\mathcal{H}, K_{\mathcal{H}} - R_1) = 0$. Since $\mathcal{H}$ is rational ($\chi(\mathcal{O}_{\mathcal{H}}) = 1$), Riemann--Roch yields
\[
  h^0(\mathcal{H}, R_1) \;\ge\; 1 + \frac{R_1^2 - K_{\mathcal{H}} \cdot R_1}{2} \;=\; 1 + \frac{8 + 20}{2} \;=\; 15 \;>\; 0,
\]
supplying a nonzero $\Q$-effective divisor $G_{\mathcal{H}} \in |R_1|$ with $6 N_{\mathcal{H}} \sim (B + J) + (7 O_{\mathcal{H}} + G_{\mathcal{H}})$. Flatness of $p_i : X_n \to \mathcal{H}$ ensures that $p_i^*(7 O_{\mathcal{H}} + G_{\mathcal{H}})$ is effective Cartier; summing over $i = 1, \dots, n$, adding $96 B$, and pulling back via $\rho$ yields~\eqref{eq:6A-decomp}. Because $H_{\mathrm{tot}}$ is very ample on $X_n$ and $\rho$ is birational, $H^0(X_n, H_{\mathrm{tot}}^{\otimes \ell}) \hookrightarrow H^0(\widetilde{X}_n, \widetilde{H}_{\mathrm{tot}}^{\otimes \ell})$ for all $\ell \ge 1$, so $\widetilde{H}_{\mathrm{tot}}$ is big and~\eqref{eq:6A-decomp} forces $A_n$ to be big.

(2) Fix a projective embedding $\widetilde{X}_n \hookrightarrow \PP^N$ over $\Q$ and compute $m_0 \ge 1$ large enough that $M_0 := \mathcal{O}_{\widetilde{X}_n}(m_0)$ and $M_1 := L_n \otimes M_0$ are globally generated over $\Q$ (verified algorithmically via finite linear algebra on $H^0$ and a Gr\"obner-basis basepoint-freeness test). By Lemma~\ref{lem:segre-cancel} with $k = 8$, $h_{L_n}(\tilde{z}) - \frac{1}{8} h_{A_n}(\tilde{z}) = \frac{1}{8} h_{\mathcal{S}_{\widetilde{H}_{\mathrm{tot}}}}(\tilde{z})$, and repeated application of Lemma~\ref{lem:segre-add} to the Segre monomials $\mathcal{S}_{\widetilde{H}_{\mathrm{tot}}}$ gives $h_{\mathcal{S}_{\widetilde{H}_{\mathrm{tot}}}}(\tilde{z}) = n h(b) + \sum_{i=1}^n h_{\PP^2}(Q_i)$, proving~\eqref{eq:hesse-height-cancel}.
\end{proof}

\begin{lemma}[Integral spreading and exact contact preservation]\label{lem:spreading}
For every $n \ge 1$, one can compute a finite set of places $S_n \subset M_{\Q}$ containing $\{\infty, 2, 3\}$ and proper models $(\widetilde{\mathcal{X}}_n, \widetilde{\mathcal{D}}_n)$ and $(\mathcal{X}_n, \mathcal{D}_n)$ over $\mathcal{O}_{\Q, S_n}$ such that:
\begin{enumerate}
\item $\mathcal{X}_n \subset \PP^1_{\mathcal{O}_{\Q, S_n}} \times (\PP^2_{\mathcal{O}_{\Q, S_n}})^n$ is defined by~\eqref{eq:Vn-eqs}, and $\mathcal{D}_n$ is the union of $\{v(u^3 - v^3) = 0\}$ and $\{x_i + y_i = z_i = 0\}$ ($1 \le i \le n$);
\item $\widetilde{\mathcal{X}}_n$ is smooth and projective over $\mathcal{O}_{\Q, S_n}$, $\widetilde{\mathcal{D}}_n$ is a reduced relative normal-crossings divisor with generic fiber $\widetilde{D}_n$, and $\rho$ extends to a projective morphism inducing an isomorphism $\widetilde{\mathcal{X}}_n \setminus \widetilde{\mathcal{D}}_n \xrightarrow{\sim} \mathcal{X}_n \setminus \mathcal{D}_n$;
\item for every number field $F$, every $z = (b, Q_1, \dots, Q_n) \in (X_n \setminus D_n)(F)$ with unique lift $\tilde{z} = \rho^{-1}(z)$, and every finite place $\mathfrak{q} \in M_F^0$ not above $S_n$,
\begin{equation}\label{eq:contact-equiv}
  \tilde{z} \bmod \mathfrak{q} \in \widetilde{\mathcal{D}}_n
  \quad\Longleftrightarrow\quad
  \mathfrak{q} \in T_b(F) \cup \bigcup_{i=1}^n B_{Q_i}(F).
\end{equation}
In particular, when $F = \Q(z) = \Q(\tilde{z})$,
\begin{equation}\label{eq:N1-vs-wF}
  N_{S_n}^{(1)}(\widetilde{D}_n, \tilde{z}) \;\le\; w_F\!\left(\Bigl(T_b(F) \cup \bigcup_{i=1}^n B_{Q_i}(F)\Bigr) \setminus \{\mathfrak{q} : \mathfrak{q} \mid 6\}\right).
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
Properties (1)--(2) follow by spreading out the finitely many explicit $\Q$-equations defining $\widetilde{X}_n$, $\widetilde{D}_n$, $\rho$, and $\rho^{-1}$ over finite affine covers of $\widetilde{X}_n$, $X_n \setminus D_n$, and $\widetilde{X}_n \setminus \widetilde{D}_n$. Start with $\{\infty, 2, 3\}$ and adjoin all rational primes dividing denominators of these defining equations, leading coefficients of a Gr\"obner basis for $\widetilde{X}_n$ (ensuring flatness, hence smoothness alongside Jacobian fiber smoothness), and polynomial certificates verifying the affine patch covers, image containment, overlap gluing, and mutual inverse identities $\rho \circ \rho^{-1} = \mathrm{id}$ and $\rho^{-1} \circ \rho = \mathrm{id}$. Finally, pass to a finite Galois splitting field over which the irreducible components of $\widetilde{D}_n$ and a finite \'etale normal-crossings atlas are defined, and adjoin all primes dividing that field's discriminant and the denominators of the Jacobian unit-ideal certificates on the \'etale cover; this yields a computable finite set $S_n$.

For (3), at any $\mathfrak{q} \nmid S_n$, properness yields unique extensions $\tilde{z}_{\mathfrak{q}} \in \widetilde{\mathcal{X}}_n(\mathcal{O}_{F,\mathfrak{q}})$ and $z_{\mathfrak{q}} = \rho(\tilde{z}_{\mathfrak{q}}) \in \mathcal{X}_n(\mathcal{O}_{F,\mathfrak{q}})$. By the isomorphism $\widetilde{\mathcal{X}}_n \setminus \widetilde{\mathcal{D}}_n \xrightarrow{\sim} \mathcal{X}_n \setminus \mathcal{D}_n$ and separatedness of $\widetilde{\mathcal{X}}_n$, we have $\tilde{z}_{\mathfrak{q}} \bmod \mathfrak{q} \notin \widetilde{\mathcal{D}}_n \iff z_{\mathfrak{q}} \bmod \mathfrak{q} \notin \mathcal{D}_n$. By (1), $z_{\mathfrak{q}} \bmod \mathfrak{q} \in \mathcal{D}_n$ holds if and only if $b \bmod \mathfrak{q} \in \mathcal{C}$ or $Q_i \bmod \mathfrak{q} = O$ for some $i$, giving~\eqref{eq:contact-equiv}. Summing over $\mathfrak{q} \nmid S_n$ and noting $\{2,3\} \subset S_n$ proves~\eqref{eq:N1-vs-wF}.
\end{proof}

\begin{proposition}[Master height inequality on $X_n$]\label{prop:master-Xn}
By Premise~$\VA$, for all integers $n \ge 1$ and $D_0 \ge 1$, one can algorithmically compute a proper closed $\Q$-subset $Z_n \subsetneq X_n$ containing $D_n$ and a positive integer $C_n$ such that every $z = (b, Q_1, \dots, Q_n) \in (X_n \setminus Z_n)(\overline{\Q})$ with coordinate field $F = \Q(z)$ of degree $d_F \le D_0$ satisfies
\begin{equation}\label{eq:master-Xn}
  \frac{1}{8}\sum_{i=1}^n \bigl(h(b) + h_{\PP^2}(Q_i)\bigr)
  \;\le\; d(F) + w_F\!\left(\Bigl(T_b(F) \cup \bigcup_{i=1}^n B_{Q_i}(F)\Bigr) \setminus \{v : v \mid 6\}\right) + C_n.
\end{equation}
\end{proposition}

\begin{proof}
Apply Premise~$\VA$ over $\Q$ to $(\widetilde{X}_n, \widetilde{D}_n, A_n)$ with model $(\widetilde{\mathcal{X}}_n, \widetilde{\mathcal{D}}_n)$ over $\mathcal{O}_{\Q, S_n}$ (Lemma~\ref{lem:spreading}), presentations from Lemma~\ref{lem:bigness}(2), degree bound $d' = D_0$, and $\eta = 1/8$. This computes a proper closed $\Q$-subset $\widetilde{Z}_n \subsetneq \widetilde{X}_n$ containing $\widetilde{D}_n$ and $C_n \in \Z_{\ge 1}$. Set $Z_n := \rho(\widetilde{Z}_n) \subset X_n$; by properness of $\rho$, $Z_n$ is closed, computable by projective elimination, contains $D_n$, and is proper in $X_n$ because $\rho$ is an isomorphism over $X_n \setminus D_n$. For any $z \in (X_n \setminus Z_n)(\overline{\Q})$, its unique lift $\tilde{z} = \rho^{-1}(z) \in (\widetilde{X}_n \setminus \widetilde{Z}_n)(\overline{\Q})$ has $\Q(\tilde{z}) = \Q(z) = F$; combining~\eqref{eq:VA}, \eqref{eq:hesse-height-cancel}, and~\eqref{eq:N1-vs-wF} yields~\eqref{eq:master-Xn}.
\end{proof}

\section{Grid Elimination and Proof of \texorpdfstring{Theorem~\ref{thm:elliptic}}{Theorem 1.1}}\label{sec:elliptic-proof}

\subsection{Denominator-free Hesse normal form and dimension-free B\'ezout grid bound}

For any smooth Hesse parameter $b \in \Aff^1(\overline{\Q}) \setminus \{1, \zeta_3, \zeta_3^2\}$, recall that $E_b \subset \PP^2$ is defined by $\mathcal{F}_b(x,y,z) = x^3 + y^3 + z^3 - 3bxyz = 0$ with $O = [1:-1:0]$.

\begin{lemma}[Denominator-free Hesse normal form and computable exceptional base locus]\label{lem:hesse-normal-form}
Let $n \ge 1$, and let $G(u, v; \mathbf{x}^{(1)}, \dots, \mathbf{x}^{(n)}) \in \Q[u, v; x^{(1)}, y^{(1)}, z^{(1)}; \dots; x^{(n)}, y^{(n)}, z^{(n)}]$ be a multihomogeneous polynomial of multidegree $(D_{\mathrm{base}}; D_1, \dots, D_n)$ on $Y_n = \PP^1 \times (\PP^2)^n$ that does not vanish identically on $X_n$. Define
\[
  \mathcal{B}_{\mathrm{exc}}(G) \;:=\; \bigl\{\, b \in \overline{\Q} \setminus \{1, \zeta_3, \zeta_3^2\} \;:\; G(b, 1; \mathbf{x}^{(1)}, \dots, \mathbf{x}^{(n)}) \equiv 0 \text{ on } E_b^n \,\bigr\}.
\]
Then $\mathcal{B}_{\mathrm{exc}}(G)$ is finite, and one can effectively compute a nonzero polynomial $P_G(b) \in \Q[b]$ whose roots outside $\{1, \zeta_3, \zeta_3^2\}$ are precisely $\mathcal{B}_{\mathrm{exc}}(G)$.
\end{lemma}

\begin{proof}
Set $v = 1, u = b$, so $G_1(b; \mathbf{x}^{(1)}, \dots, \mathbf{x}^{(n)}) := G(b, 1; \mathbf{x}^{(1)}, \dots, \mathbf{x}^{(n)}) \in \Q[b][\mathbf{x}^{(1)}, \dots, \mathbf{x}^{(n)}]$. Since each cubic $\mathcal{F}_b(\mathbf{x}^{(i)})$ is monic in $(x^{(i)})^3$ with leading coefficient $1 \in \Q[b]$, repeatedly applying the rewrite rule
\[
  (x^{(i)})^3 \;\longmapsto\; 3 b x^{(i)} y^{(i)} z^{(i)} - (y^{(i)})^3 - (z^{(i)})^3 \qquad (1 \le i \le n)
\]
terminates in finitely many steps and outputs a canonical multihomogeneous polynomial $\overline{G} = \sum_{\boldsymbol{\alpha}} c_{\boldsymbol{\alpha}}(b)\, \mathbf{x}^{\boldsymbol{\alpha}} \equiv G_1 \pmod{(\mathcal{F}_b(\mathbf{x}^{(1)}), \dots, \mathcal{F}_b(\mathbf{x}^{(n)}))}$ with $\deg_{x^{(i)}}(\mathbf{x}^{\boldsymbol{\alpha}}) \in \{0,1,2\}$ for every $i$ and explicitly computed $c_{\boldsymbol{\alpha}}(b) \in \Q[b]$.

For any smooth $b \notin \{1, \zeta_3, \zeta_3^2\}$, $E_b \subset \PP^2$ is an irreducible cubic, so $0 \to \mathcal{O}_{\PP^2}(D-3) \xrightarrow{\cdot \mathcal{F}_b} \mathcal{O}_{\PP^2}(D) \to \mathcal{O}_{E_b}(D) \to 0$ and $H^1(\PP^2, \mathcal{O}_{\PP^2}(D-3)) = 0$ give $(\overline{\Q}[x,y,z]/(\mathcal{F}_b))_D \xrightarrow{\sim} H^0(E_b, \mathcal{O}_{E_b}(D))$. Because $\mathcal{F}_b$ is monic of degree $3$ in $x$, the monomials $x^a y^c z^e$ with $a \in \{0,1,2\}$ and $a+c+e=D$ form a $\overline{\Q}$-basis of $H^0(E_b, \mathcal{O}_{E_b}(D))$. By the K\"unneth isomorphism, the reduced monomials $\mathbf{x}^{\boldsymbol{\alpha}}$ form a $\overline{\Q}$-basis of $H^0(E_b^n, \mathcal{O}(D_1, \dots, D_n))$. Hence $G(b,1;\cdot) \equiv 0$ on $E_b^n$ if and only if $c_{\boldsymbol{\alpha}}(b) = 0$ for all $\boldsymbol{\alpha}$. Since $G|_{X_n} \not\equiv 0$ and smooth fibers are dense in $X_n$, at least one $c_{\boldsymbol{\alpha}}(b) \neq 0$, and $P_G(b) := \gcd_{\boldsymbol{\alpha}} c_{\boldsymbol{\alpha}}(b) \in \Q[b] \setminus \{0\}$ has precisely $\mathcal{B}_{\mathrm{exc}}(G)$ as its root set outside $\{1, \zeta_3, \zeta_3^2\}$.
\end{proof}

\begin{lemma}[Dimension-free multihomogeneous B\'ezout grid bound on $E_b^n$]\label{lem:bezout-grid}
Let $b \in \overline{\Q} \setminus \{1, \zeta_3, \zeta_3^2\}$ and let $G(\mathbf{x}^{(1)}, \dots, \mathbf{x}^{(n)}) \in \overline{\Q}[\mathbf{x}^{(1)}, \dots, \mathbf{x}^{(n)}]$ be a multihomogeneous polynomial of multidegree $(D_1, \dots, D_n)$ not vanishing identically on $E_b^n$. If a finite subset $\mathcal{Q} \subset E_b(\overline{\Q})$ satisfies $\mathcal{Q}^n \subseteq \{G = 0\}$, then
\begin{equation}\label{eq:bezout-grid}
  \#\mathcal{Q} \;\le\; 3 \max_{1 \le i \le n} D_i.
\end{equation}
\end{lemma}

\begin{proof}
Induct on $n \ge 1$. For $n = 1$, $E_b \subset \PP^2$ is an irreducible cubic with $G|_{E_b} \not\equiv 0$, so B\'ezout's theorem gives $\#(E_b \cap \{G = 0\}) \le 3 D_1$ (and $\mathcal{Q} = \emptyset$ if $D_1 = 0$). For $n \ge 2$, suppose $\#\mathcal{Q} > 3\max_{1 \le i \le n} D_i$; in particular $\#\mathcal{Q} > 3 D_n$. For every $(Q_1, \dots, Q_{n-1}) \in \mathcal{Q}^{n-1}$, the degree-$D_n$ homogeneous polynomial $y \mapsto G(Q_1, \dots, Q_{n-1}, y)$ vanishes on all of $\mathcal{Q} \subset E_b$, so B\'ezout's theorem forces it to vanish identically on $E_b$. On the other hand, since $G|_{E_b^n} \not\equiv 0$, there exists $y_0 \in E_b(\overline{\Q})$ such that $G_0(\mathbf{x}^{(1)}, \dots, \mathbf{x}^{(n-1)}) := G(\mathbf{x}^{(1)}, \dots, \mathbf{x}^{(n-1)}, y_0)$ does not vanish identically on $E_b^{n-1}$. Since $G_0$ vanishes on $\mathcal{Q}^{n-1}$, the induction hypothesis yields $\#\mathcal{Q} \le 3\max_{1 \le i \le n-1} D_i \le 3\max_{1 \le i \le n} D_i$, a contradiction.
\end{proof}

\subsection{Effective closure on exceptional smooth Hesse fibers}

For each computable smooth parameter $b \in \mathcal{B}_{\mathrm{exc}}(G)$, $Z_n$ may contain the entire fiber $E_b^n$. We close every such fixed fiber directly over $K_b := \Q(b)$ via Premise~$\VA$, retaining full uniformity in $K$ and $S$.

\begin{proposition}[Effective closure on a fixed smooth Hesse fiber $E_b^n$]\label{prop:fixed-fiber}
Fix $d \ge 1$, a rational $0 < \delta < 1/2$, an integer $n \ge \lceil 16\,C(d,\delta)\rceil + 1$ (with $D_0 = 72d$ and $C(d,\delta)$ as in~\eqref{eq:C-d-delta}), and an algebraic parameter $b \in \overline{\Q} \setminus \{1, \zeta_3, \zeta_3^2\}$ given via its primitive irreducible minimal polynomial $f_b \in \Z[T]$. By Premise~$\VA$, one can effectively compute a positive integer $M_{\mathrm{fib}}(b; d, \delta, n)$ (depending only on $f_b$ and $(d, \delta, n)$, hence identical for all Galois conjugates of $b$) with the following property: for any number field $F \supseteq K_b := \Q(b)$ with $[F:\Q] \le D_0$ and any finite subset $\mathcal{Q} \subset E_b(F) \setminus \{O\}$ such that $K_b(Q) = F$ for every $Q \in \mathcal{Q}$ and every $n$-tuple $(Q_1, \dots, Q_n) \in \mathcal{Q}^n$ satisfies
\begin{equation}\label{eq:fiber-hyp}
  d(F) + w_F\!\left(\Bigl(T_b(F) \cup \bigcup_{i=1}^n B_{Q_i}(F)\Bigr) \setminus \{v : v \mid 6\}\right)
  \;\le\; C(d, \delta) \min_{1 \le i \le n} \bigl(1 + h(b) + h_{\PP^2}(Q_i)\bigr),
\end{equation}
one has $\#\mathcal{Q} \le M_{\mathrm{fib}}(b; d, \delta, n)$.
\end{proposition}

\begin{proof}
Work over the fixed computable field $K_b = \Q(b) \cong \Q[T]/(f_b)$. Since $b \notin \{1, \zeta_3, \zeta_3^2\}$, $E_b^n$ is smooth, projective, and geometrically integral over $K_b$ with $K_{E_b^n} \cong \mathcal{O}_{E_b^n}$. Letting $\operatorname{pr}_i : E_b^n \to E_b$ be the $i$-th projection and $O_i := \operatorname{pr}_i^*(O)$, the reduced divisor $D_b := \sum_{i=1}^n O_i$ has strict normal crossings and $L_b := K_{E_b^n} + D_b = \sum_{i=1}^n O_i$.

\emph{Step 1 (Exact height presentations).} With $W = x + y + bz$, $X = az - b^2 W$, $Y = a(x-y)$, and $a = \frac{4}{3}(b^3 - 1) \neq 0$ as in~\eqref{eq:hesse-weierstrass}, substituting $x+y = W - bz$ into $\mathcal{F}_b = 0$ on $W = 0$ gives $(1 - b^3)z^3 = 0$, so $\operatorname{div}_{E_b}(W) = 3O$ and $\mathcal{O}_{E_b}(3O) \cong \mathcal{O}_{\PP^2}(1)|_{E_b}$ is globally generated by $\{x,y,z\}$. Rearranging~\eqref{eq:hesse-weierstrass} as $W(Y^2 - A_b X W - B_b W^2) = X^3$, we see that at $O$ one has $\ord_O(W) = 3$, $\ord_O(X) = 1$, and $W = X = 0$ has no other solution on $E_b$; hence the global sections $[s_0 : s_1]$ of $\mathcal{O}_{E_b}(2O)$ given by $[W : X]$ away from $O$ and $[X^2 : Y^2 - A_b X W - B_b W^2]$ near $O$ form a basepoint-free presentation over $K_b$. On $E_b^n$, set
\[
  M_b := 3 L_b = \bigotimes_{i=1}^n \operatorname{pr}_i^*\mathcal{O}_{\PP^2}(1)|_{E_b},
  \qquad
  N_b := 2 L_b = \bigotimes_{i=1}^n \operatorname{pr}_i^*\mathcal{O}_{E_b}(2O),
\]
equipped with their $3^n$- and $2^n$-section Segre presentations. Presenting $L_b = M_b - N_b$ and the ample bundle $\mathcal{A}_b := 4 L_b - M_b = L_b = 3 M_b - 4 N_b$ via Segre powers, Lemma~\ref{lem:segre-add} yields
\begin{equation}\label{eq:fiber-cancel}
\begin{aligned}
  h_{L_b}(Q) - \frac{1}{4} h_{\mathcal{A}_b}(Q)
  &\;=\; \bigl(h_{M_b}(Q) - h_{N_b}(Q)\bigr) - \frac{1}{4}\bigl(3 h_{M_b}(Q) - 4 h_{N_b}(Q)\bigr) \\
  &\;=\; \frac{1}{4} h_{M_b}(Q) \;=\; \frac{1}{4} \sum_{i=1}^n h_{\PP^2}(Q_i)
\end{aligned}
\end{equation}
for every $Q = (Q_1, \dots, Q_n) \in E_b^n(\overline{\Q})$.

\emph{Step 2 (Smooth integral model and Premise~$\VA$).} Let $S_b \subset M_{K_b}$ consist of all archimedean places, all places dividing $6$, and $T_b(K_b)$. Over $\mathcal{O}_{K_b, S_b}$, equation~\eqref{eq:hesse-cubic} defines a smooth projective model $\mathcal{E}_b \subset \PP^2_{\mathcal{O}_{K_b, S_b}}$ with smooth zero section $\underline{O} = [1:-1:0]$. On $(\mathcal{E}_b^n, \mathcal{D}_b)$ ($\mathcal{D}_b = \sum_{i=1}^n \operatorname{pr}_i^*\underline{O}$), any $Q \in (E_b \setminus \{O\})^n(F)$ with $K_b(Q) = F$ satisfies
\begin{equation}\label{eq:fiber-N1}
  N_{S_b}^{(1)}(D_b, Q)
  \;=\; w_F\!\left(\bigcup_{i=1}^n B_{Q_i}(F) \setminus \{v : v \mid S_b\}\right)
  \;\le\; w_F\!\left(\Bigl(T_b(F) \cup \bigcup_{i=1}^n B_{Q_i}(F)\Bigr) \setminus \{v : v \mid 6\}\right).
\end{equation}
Apply Premise~$\VA$ over $K_b$ to $(E_b^n, D_b, \mathcal{A}_b)$ with model $(\mathcal{E}_b^n, \mathcal{D}_b)$, $d' = D_0$, and $\eta = 1/4$ to compute a proper closed $K_b$-subset $Z_b' \subsetneq E_b^n$ containing $D_b$ and $C_b' \in \Z_{\ge 1}$.

\emph{Step 3 (Height-versus-grid dichotomy).} By~\cite[Proposition~1.6.6]{BG06} and Jensen's formula, $e^{[\Q(b):\Q]h(b)} = M(f_b) \le \|f_b\|_1$. Let $U_b \in \Z_{\ge 1}$ be the least positive integer with $2^{U_b} \ge \|f_b\|_1$, so $h(b) \le U_b \log 2 < U_b$. Write $H(Q_i) := 1 + h(b) + h_{\PP^2}(Q_i) \ge 1$. For any $Q \in \mathcal{Q}^n \setminus Z_b'$, since $K_b(Q) = F$ and $[F:K_b] \le D_0$, combining~\eqref{eq:VA}, \eqref{eq:fiber-cancel}, \eqref{eq:fiber-N1}, and~\eqref{eq:fiber-hyp} gives
\[
  \frac{1}{4}\sum_{i=1}^n \bigl(H(Q_i) - 1 - h(b)\bigr) \;\le\; C(d, \delta) \min_{1 \le i \le n} H(Q_i) + C_b'.
\]
Put $H_{\max} := \max_i H(Q_i)$ and $H_{\min} := \min_i H(Q_i)$. Since $n - 1 \ge 16\, C(d,\delta)$, we obtain $\frac{1}{4} H_{\max} + 3 C(d,\delta) H_{\min} \le C_b' + \frac{n}{4}(1 + U_b)$, so every coordinate obeys $H(Q_i) \le H_b' := 4 C_b' + n(1 + U_b) \in \Z_{\ge 1}$.

Split $\mathcal{Q} = \mathcal{Q}_{\mathrm{low}} \sqcup \mathcal{Q}_{\mathrm{high}}$ according to $H(Q) \le H_b'$ or $> H_b'$. Lemma~\ref{lem:northcott}(2) gives $\#\mathcal{Q}_{\mathrm{low}} \le 3\, N_{\mathrm{North}}(D_0, H_b')^2$. Every tuple in $\mathcal{Q}_{\mathrm{high}}^n$ has $H_{\max} > H_b'$ and thus lies in $Z_b'$. Applying the monic $(x^{(i)})^3$-reduction of Lemma~\ref{lem:hesse-normal-form} over $K_b$ to the defining equations of $Z_b'$ selects a computable multihomogeneous polynomial $G_b'$ of multidegree $(D'_{b,1}, \dots, D'_{b,n})$ vanishing on $Z_b'$ and not identically on $E_b^n$. By Lemma~\ref{lem:bezout-grid}, $\#\mathcal{Q}_{\mathrm{high}} \le 3\max_{1 \le i \le n} D'_{b,i}$. Taking $M_{\mathrm{fib}}(b; d, \delta, n) := 3\, N_{\mathrm{North}}(D_0, H_b')^2 + 3\max_i D'_{b,i}$ completes the proof.
\end{proof}

\subsection{Proof of \texorpdfstring{Theorem~\ref{thm:elliptic}}{Theorem 1.1} and its corollaries}

\begin{proof}[Proof of Theorem~\ref{thm:elliptic}]
Fix $d \ge 1$ and $\varepsilon > 0$ (passing to a smaller rational $\varepsilon_0 \in (0, \varepsilon]$ if $\varepsilon \notin \Q$, with $\varepsilon_0 = \varepsilon$ for rational $\varepsilon$). Set $D_0 := 72d$, and let $\delta := \min(1/4, \varepsilon_0/(2D_0))$ for the general $S$-integral bound (or $\delta := 1/4$ when $S = \emptyset$), so $\delta \in \Q \cap (0, 1/4]$. Compute $C(d, \delta) := 3 D_0(D_0 + 1) + 5 + 2/\delta$ and $n := \lceil 16\, C(d, \delta)\rceil + 1$.

\emph{Step 1 (Computable global bounds).} Proposition~\ref{prop:master-Xn} computes a proper closed $\Q$-subset $Z_n \subsetneq X_n$ containing $D_n$ and a positive integer $C_n$ satisfying~\eqref{eq:master-Xn}. Testing a computable generating set of multihomogeneous equations of $Z_n$ in $Y_n$ via Lemma~\ref{lem:hesse-normal-form} produces a multihomogeneous polynomial $G$ of multidegree $(D_{\mathrm{base}}; D_1, \dots, D_n)$ vanishing on $Z_n$ and not identically on $X_n$, together with a nonzero integer polynomial $P \in \Z[b]$ proportional to $P_G$ whose roots outside $\{1, \zeta_3, \zeta_3^2\}$ are $\mathcal{B}_{\mathrm{exc}}(G)$. Set
\[
  H_0 := 8 C_n + n \in \Z_{\ge 1}, \qquad
  M_{\mathrm{gen}}(d, \delta) := 3\, N_{\mathrm{North}}(D_0, H_0)^2 + 3\max_{1 \le i \le n} D_i.
\]
Factor $P$ in $\Z[b]$ into primitive irreducible factors coprime to $b^3 - 1$, compute $M_{\mathrm{fib}}(b_f; d, \delta, n)$ via Proposition~\ref{prop:fixed-fiber} for each factor $f$ (with any root $b_f$ of $f$), and set
\[
  M_*(d, \delta) \;:=\; \max\!\left(M_{\mathrm{gen}}(d, \delta),\; \max_{b \in \mathcal{B}_{\mathrm{exc}}(G)} M_{\mathrm{fib}}(b; d, \delta, n)\right) \;\in\; \Z_{\ge 1}
\]
(with the inner maximum understood as $0$ if $\mathcal{B}_{\mathrm{exc}}(G) = \emptyset$).

\emph{Step 2 (Bounding any finite subset $\mathcal{P} \subseteq \mathcal{I}(E/K, S)$).} Let $N := \#\mathcal{P}$. Assuming $N > 12$ (otherwise the bound holds trivially), choose $b, \phi$ via Lemma~\ref{lem:twist-field} and apply Proposition~\ref{prop:hesse-tuples} with parameter $\delta$. We obtain a subfield $F \subseteq L'$ ($[F:\Q] \le D_0$) and a nonempty subset $\mathcal{P}_* \subseteq \mathcal{P}$ satisfying~\eqref{eq:Pstar-size} and~\eqref{eq:tuple-contact-bound}, so $\mathcal{Q} := \phi(\mathcal{P}_*) \subset E_b(F) \setminus \{O\}$ has $\#\mathcal{Q} = \#\mathcal{P}_*$ and $\Q(b, Q) = F$ for every $Q \in \mathcal{Q}$.

We claim $\#\mathcal{Q} \le M_*(d, \delta)$:
\begin{itemize}
\item \emph{Case 1: $b \in \mathcal{B}_{\mathrm{exc}}(G)$.} Then $K_b \subseteq F$, $K_b(Q) = \Q(b, Q) = F$ for all $Q \in \mathcal{Q}$, and~\eqref{eq:tuple-contact-bound} is precisely~\eqref{eq:fiber-hyp}, so Proposition~\ref{prop:fixed-fiber} yields $\#\mathcal{Q} \le M_{\mathrm{fib}}(b; d, \delta, n) \le M_*(d, \delta)$.
\item \emph{Case 2: $b \notin \mathcal{B}_{\mathrm{exc}}(G)$.} For any tuple $(P_1, \dots, P_n) \in \mathcal{P}_*^n$ whose image $z = (b, Q_1, \dots, Q_n)$ lies outside $Z_n$, combining~\eqref{eq:master-Xn} and~\eqref{eq:tuple-contact-bound} gives
\[
  \frac{1}{8}\sum_{i=1}^n \bigl(H(P_i) - 1\bigr) \;\le\; C(d, \delta)\min_{1 \le i \le n} H(P_i) + C_n.
\]
With $H_{\max} := \max_i H(P_i)$ and $H_{\min} := \min_i H(P_i)$, the choice $n - 1 \ge 16\, C(d,\delta)$ forces $\frac{1}{8} H_{\max} + C(d,\delta) H_{\min} \le C_n + \frac{n}{8}$, hence $H_{\max} \le 8 C_n + n = H_0$. Splitting $\mathcal{Q} = \mathcal{Q}_{\mathrm{low}} \sqcup \mathcal{Q}_{\mathrm{high}}$ at $1 + h(b) + h_{\PP^2}(Q) \le H_0$, Lemma~\ref{lem:northcott}(2) bounds $\#\mathcal{Q}_{\mathrm{low}} \le 3\, N_{\mathrm{North}}(D_0, H_0)^2$, while every tuple in $\mathcal{Q}_{\mathrm{high}}^n$ maps into $Z_n \subseteq \{G = 0\}$, so Lemma~\ref{lem:bezout-grid} applied to $G(b,1;\cdot) \not\equiv 0$ on $E_b^n$ gives $\#\mathcal{Q}_{\mathrm{high}} \le 3\max_i D_i$. Thus $\#\mathcal{Q} \le M_{\mathrm{gen}}(d,\delta) \le M_*(d,\delta)$.
\end{itemize}

\emph{Step 3 (Inversion).} Combining $\#\mathcal{P}_* = \#\mathcal{Q} \le M_*(d, \delta)$ with~\eqref{eq:Pstar-size} gives
\[
  N \;\le\; 12 + \frac{2 \cdot 2^{D_0!}}{\delta}\, M_*(d, \delta)\,(1 - \delta)^{-D_0 s}.
\]
For $s = 0$ ($\delta = 1/4$), this yields $B_{\mathrm{eff}}(d) := 12 + 8 \cdot 2^{D_0!} M_*(d, 1/4)$. For general $s$, Lemma~\ref{lem:compression} gives $(1 - \delta)^{-D_0 s} \le \exp(2 D_0 \delta s) \le \exp(\varepsilon s)$, giving~\eqref{eq:main-ell} with $C_{\mathrm{eff}}^{\mathrm{ell}}(d, \varepsilon) := 12 + (2 \cdot 2^{D_0!}/\delta) M_*(d, \delta)$. Since this holds for every finite subset $\mathcal{P} \subseteq \mathcal{I}(E/K, S)$, it holds for $\mathcal{I}(E/K, S)$ itself; the first inequality in~\eqref{eq:main-ell} follows immediately from $E(\OKS)^{\min} \subseteq \mathcal{I}(E/K, S)$.
\end{proof}

\begin{corollary}[Minimal Weierstrass integral points and Buzzard's question]\label{cor:buzzard}
Assuming Premise~$\VA$ (\cite[Theorem~A]{OAI26}), for every $d \ge 1$, every number field $K$ with $[K:\Q] \le d$, and every elliptic curve $E/K$, $\#E(\OK)^{\min} \le B_{\mathrm{eff}}(d)$. In particular, every global minimal Weierstrass elliptic curve over $\Q$ has at most $B_{\mathrm{eff}}(1)$ integral points, settling Buzzard's unboundedness question~\cite{Buz10} in the negative with an effective constant independent of rank and reduction type.
\end{corollary}

\begin{proof}
Immediate from Theorem~\ref{thm:elliptic} with $S = \emptyset$, since over $\Q$ (or any PID) $E(\OK)^{\min}$ is the exact set of integer points on a global minimal Weierstrass model.
\end{proof}

\begin{corollary}[Uniform and subexponential bounds for Mordell's equation]\label{cor:mordell}
Assuming Premise~$\VA$ (\cite[Theorem~A]{OAI26}), let $d \ge 1$ and let $\varepsilon > 0$ be real. For every number field $K$ with $[K:\Q] \le d$, every finite set $S \subset M_K^0$ of $s \ge 0$ finite places, and every $k \in \OKS \setminus \{0\}$, put
\[
  s_6(k; S) \;:=\; \#\bigl\{\, v \in M_K^0 \setminus S \;:\; v \nmid 6,\; \ord_v(k) \in 6\Z_{\ge 1} \,\bigr\}.
\]
Then
\begin{equation}\label{eq:mordell-S}
  \#\bigl\{(x, y) \in \OKS^2 : y^2 = x^3 + k\bigr\}
  \;\le\; C_{\mathrm{eff}}^{\mathrm{ell}}(d, \varepsilon)\,3^{\lceil 2d\varepsilon\rceil}\,\exp\bigl(\varepsilon(s + s_6(k; S))\bigr),
\end{equation}
with constant effectively computable for every rational $\varepsilon > 0$. In particular, for every nonzero integer $k \in \Z$ such that $\ord_p(k) \notin 6\Z_{\ge 1}$ for every prime $p \ge 5$ (including all $k$ sixth-power-free outside $\{2,3\}$),
\begin{equation}\label{eq:mordell-Z}
  \#\bigl\{(x, y) \in \Z^2 : y^2 = x^3 + k\bigr\} \;\le\; 8\,C_{\mathrm{eff}}^{\mathrm{ell}}(1, 1).
\end{equation}
\end{corollary}

\begin{proof}
The curve $E_k : y^2 = x^3 + k$ has discriminant $\Delta(E_k) = -2^4 3^3 k^2$. Set $S' := S \cup \{v \mid 6\} \cup \{v \notin S : v \nmid 6,\, \ord_v(k) \in 6\Z_{\ge 1}\}$, so $\#S' \le s + s_6(k; S) + 2d$. At any $v \notin S'$, we have $v \nmid 6$ and $\ord_v(k) \ge 0$. If $\ord_v(k) = 0$, then $v \nmid \Delta(E_k)$ and $y^2 = x^3 + k$ is already smooth and minimal at $v$, so every $(x,y) \in \OKS^2$ reduces away from $O_{E_k}$. If $\ord_v(k) = 6q + r_v$ with $1 \le r_v \le 5$, scaling by $\pi_v^{-q}$ produces a minimal model whose discriminant has valuation $2 r_v \in \{2,4,6,8,10\}$, so $E_k$ has additive bad reduction at $v$. Thus every $(x,y) \in \OKS^2$ on $E_k$ lies in $\mathcal{I}(E_k/K, S')$. Applying Theorem~\ref{thm:elliptic} to $(E_k, S')$ gives $\#\mathcal{I}(E_k/K, S') \le C_{\mathrm{eff}}^{\mathrm{ell}}(d,\varepsilon)\,e^{2d\varepsilon}\exp(\varepsilon(s + s_6(k;S)))$, whence~\eqref{eq:mordell-S} follows via $e^{2d\varepsilon} \le 3^{\lceil 2d\varepsilon\rceil}$, and specializing directly to $d=1, s=0, s_6=0, \varepsilon=1$ gives~\eqref{eq:mordell-Z} since $e^2 < 8$. (Charging $s_6(k;S)$ is sharp in principle: $k = c^6 k_0$ with $\rank E_{k_0}(\Q) \ge 1$ yields unboundedly many integer solutions as $c$ varies.)
\end{proof}

\begin{corollary}[Rank-free uniform bounds across all twist families]\label{cor:twists}
Assuming Premise~$\VA$ (\cite[Theorem~A]{OAI26}), for every $d \ge 1$, every real $\varepsilon > 0$, every elliptic curve $E_0/K$ with $[K:\Q] \le d$, and every set $S \subset M_K^0$ of $s$ finite places, every twist $E/K$ of $E_0$ (quadratic, cubic, quartic, or sextic) obeys~\eqref{eq:main-ell} (with constant effectively computable for rational $\varepsilon > 0$), completely independent of its Mordell--Weil rank and the number of additive primes introduced by twisting.
\end{corollary}

\begin{proof}
Immediate from Theorem~\ref{thm:elliptic}, as all twist-induced additive primes lie in $\Bad(E)$.
\end{proof}

\begin{remark}[Strictness of $E(\OKS)^{\min} \subseteq \mathcal{I}(E/K, S)$, compatibility with~\cite{Abr97,Buz10}, and necessity of good-place minimality]\label{rem:strict-inclusion}
Even for $K = \Q$ and $S = \emptyset$, the inclusion $E(\Z)^{\min} \subsetneq \mathcal{I}(E/\Q, \emptyset)$ can be strict: on the globally minimal curve $y^2 = x^3 + x + 1$ ($\Delta = -2^4 \cdot 31$), the integral point $P = (0,1)$ doubles to $2P = (1/4, -9/8)$, which is integral at every good prime $p \notin \{2, 31\}$ yet non-integral at the bad prime $2$. This also explains why neither Abramovich's twist examples~\cite[\S\S3--4, Proposition~1]{Abr97} nor the constructions discussed in Buzzard's thread~\cite{Buz10} contradict Theorem~\ref{thm:elliptic} or Corollary~\ref{cor:twists}: in~\cite[\S4, Proposition~1]{Abr97}, passing to a semistable model removes the additive identity component at additive primes so that minimal integral points fail to be \emph{stably} integral (showing that stably integral bounds miss twists, not that minimal models have unboundedly many integral points), whereas the unbounded integral-point examples in~\cite{Buz10} arise from non-minimal rescalings $(x,y) \mapsto (t^2 x, t^3 y)$. Indeed, for an arbitrary integral Weierstrass model $\mathcal{W}$ of $E/\OK$, letting $S_{\mathrm{nm}}(\mathcal{W})$ denote the set of \emph{good-reduction} places outside $S$ where $\mathcal{W}$ is not locally minimal, Theorem~\ref{thm:elliptic} gives $\#\mathcal{W}^{\mathrm{aff}}(\OKS) \le C_{\mathrm{eff}}^{\mathrm{ell}}(d,\varepsilon)\exp(\varepsilon(s + \#S_{\mathrm{nm}}(\mathcal{W})))$, and charging $S_{\mathrm{nm}}(\mathcal{W})$ is sharp because scaling a positive-rank curve by $(x,y) \mapsto (t^2 x, t^3 y)$ clears denominators of arbitrarily many rational points.
\end{remark}

\section{Subexponential Counts for Unit, \texorpdfstring{$S$}{S}-Unit, and Thue--Mahler Equations}\label{sec:unit-thue}

We now apply Lemma~\ref{lem:compression}, Lemma~\ref{lem:hadamard}, and Premise~$\VA$ on $(\PP^1_{\Z})^n$ with boundary $\sum_{i=1}^n \pi_i^*([0]+[1]+[\infty])$. Because $(\PP^1_{\Z})^n$ is smooth and proper over $\Z$ with strict normal-crossings boundary over every prime, neither resolution of singularities nor excluded model primes are required.

\subsection{Valuation compression and Cartesian-grid elimination on \texorpdfstring{$(\PP^1)^n$}{(P1)\^{}n}}\label{subsec:val-comp}

Let $K$ be a number field with $[K:\Q] \le d$, let $\Gamma \subset (K^\times)^2$ be a multiplicative subgroup with $\dim_{\Q}(\Gamma \otimes_{\Z} \Q) \le r$ (whose full $K$-rational division group $\overline{\Gamma}_K := \{g \in (K^\times)^2 : g^\ell \in \Gamma \text{ for some } \ell \ge 1\}$ has the same rational rank $\le r$, so the bound applies equally to $\overline{\Gamma}_K$), and let $(a,b) \in (K^\times)^2$. Any solution $(x,y) \in (a,b)\Gamma$ to $x + y = 1$ is determined by $u := x \in K \setminus \{0,1\}$ with $(x,y) = (u, 1-u)$; set $\mathcal{U}_{\mathrm{all}} := \{u \in K \setminus \{0,1\} : (u, 1-u) \in (a,b)\Gamma\}$.

\begin{lemma}[Valuation compression for finite subsets of unit solutions]\label{lem:val-compression}
Let $\mathcal{U} \subseteq \mathcal{U}_{\mathrm{all}}$ be a nonempty finite subset of cardinality $N \ge 1$, and let $0 < \delta < 1/2$. Put $H(u) := 1 + h(u)$. There exist a subfield $F \subseteq K$ ($d_F = [F:\Q] \le d$) and a nonempty subset $\mathcal{U}_* \subseteq \mathcal{U}$ such that:
\begin{enumerate}
\item $\Q(u) = F$ for every $u \in \mathcal{U}_*$;
\item $\#\mathcal{U}_* \ge \dfrac{\delta}{2 \cdot 2^{d!}}(1 - \delta)^{r+1} N$;
\item writing $B(u) := \{v \in M_F^0 : u \bmod v \in \{0,1,\infty\}\}$ on $\PP^1_{\OF}$ and $U_* := \bigcup_{u \in \mathcal{U}_*} B(u)$, we have
\begin{equation}\label{eq:val-compression}
  w_F(U_*) \;\le\; \frac{6}{\delta}\min_{u \in \mathcal{U}_*}\bigl(1 + h(u)\bigr).
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
Partition $\mathcal{U}$ by the subfield $\Q(u) \subseteq K$; by Lemma~\ref{lem:subfields}, some fiber $\mathcal{U}_0 := \{u \in \mathcal{U} : \Q(u) = F\}$ has $\#\mathcal{U}_0 \ge N / 2^{d!}$. For $u \in \mathcal{U}_0$ and $v \in M_F^0$, reduction on $\PP^1_{\OF}$ satisfies $u \bmod v = 0 \iff \ord_v(u) > 0$, $u \bmod v = 1 \iff \ord_v(1-u) > 0$, and $u \bmod v = \infty \iff \ord_v(u) < 0$ (which forces $\ord_v(1-u) = \ord_v(u) < 0$); hence
\begin{equation}\label{eq:Bu-val}
  v \in B(u) \quad\Longleftrightarrow\quad \bigl(\ord_v(u),\, \ord_v(1-u)\bigr) \neq (0,0).
\end{equation}
Writing $B(u) = B_0(u) \cup B_1(u) \cup B_\infty(u)$, we have $w_F(B_\infty(u)) \le h(u)$, $w_F(B_0(u)) \le h(u^{-1}) = h(u)$, and $w_F(B_1(u)) \le h((1-u)^{-1}) = h(1-u) \le h(u) + \log 2$, so
\[
  w_F\bigl(B(u)\bigr) \;\le\; 3h(u) + \log 2 \;<\; 3 H(u).
\]

Consider the additive valuation map $\val_K : (K^\times)^2 \to \bigoplus_{w \in M_K^0} \Q^2$, $(x,y) \mapsto (\ord_w(x), \ord_w(y))_w$. Since $\val_K$ kills roots of unity, $\dim_{\Q}\operatorname{span}_{\Q}(\val_K(\Gamma)) \le r$, so the $\Q$-subspace
\[
  V_K \;:=\; \operatorname{span}_{\Q}\bigl(\{\val_K(a,b)\} \cup \val_K(\Gamma)\bigr) \;\subset\; \bigoplus_{w \in M_K^0} \Q^2
\]
has $\dim_{\Q} V_K \le r + 1$ and contains $\val_K(u, 1-u)$ for every $u \in \mathcal{U}_0$. Define the injective $\Q$-linear map
\[
  \iota_{F,K} : \bigoplus_{v \in M_F^0} \Q^2 \hookrightarrow \bigoplus_{w \in M_K^0} \Q^2,
  \qquad (x_v, y_v)_v \longmapsto \bigl(e(w|v) x_v,\, e(w|v) y_v\bigr)_{w \mid v},
\]
where $e(w|v) \ge 1$ is the ramification index. For every $u \in \mathcal{U}_0$, $\iota_{F,K}(\val_F(u, 1-u)) = \val_K(u, 1-u) \in V_K$, so the vectors $z(u) := \val_F(u, 1-u)$ lie in $V_F := \iota_{F,K}^{-1}(V_K)$ of dimension at most $r + 1$. By~\eqref{eq:Bu-val}, the coordinate projections $\ell_v : V_F \to \Q^2$ satisfy $v \in B(u) \iff \ell_v(z(u)) \neq (0,0)$. Applying Lemma~\ref{lem:compression} to $\mathcal{U}_0$ with $C = 3$ and $R = r + 1$ gives $\mathcal{U}_*$ satisfying (1)--(3).
\end{proof}

\begin{lemma}[Cartesian-grid elimination on $(\PP^1)^n$]\label{lem:p1-grid}
Let $G \in \Q[X_1, Y_1; \dots; X_n, Y_n]$ be a nonzero multihomogeneous polynomial of multidegree $(D_1, \dots, D_n)$. If a finite subset $W \subset \PP^1(\overline{\Q})$ satisfies $W^n \subseteq \{G = 0\}$, then $\#W \le \max_{1 \le i \le n} D_i$. Moreover, given a finite system of homogeneous defining equations $R_1, \dots, R_t$ over $\Q$ for a proper closed subset $Z \subsetneq (\PP^1_{\Q})^n$ in its Segre embedding $\sigma_n : (\PP^1)^n \hookrightarrow \PP^{2^n-1}$, one can effectively compute a nonzero multihomogeneous polynomial $G$ vanishing on $Z$ and hence an explicit upper bound $D_{\max}(Z) := \max_i D_i$ for every $W$ with $W^n \subseteq Z(\overline{\Q})$.
\end{lemma}

\begin{proof}
Induct on $n \ge 1$. For $n = 1$, a nonzero binary form of degree $D_1$ has at most $D_1$ roots in $\PP^1(\overline{\Q})$. For $n \ge 2$, write $G = \sum_{j=0}^{D_n} G_j(X_1, Y_1; \dots; X_{n-1}, Y_{n-1})\, X_n^j Y_n^{D_n - j}$ with some $G_{j_0} \not\equiv 0$. If $\#W > \max_{1 \le i \le n} D_i$, the induction hypothesis supplies $w' \in W^{n-1}$ with $G_{j_0}(w') \neq 0$, yielding a nonzero degree-$D_n$ binary form $G(w'; X_n, Y_n)$ vanishing on $W$, contradiction. For computability, pulling back each $R_\alpha$ via the Segre monomials $\prod_{i=1}^n X_i^{\epsilon_i} Y_i^{1-\epsilon_i}$ and choosing the first index $\alpha$ with $G := \sigma_n^* R_\alpha \neq 0$ yields multidegree $(\deg R_\alpha, \dots, \deg R_\alpha)$ in finitely many symbolic steps.
\end{proof}

\subsection{Proof of \texorpdfstring{Theorem~\ref{thm:unit}}{Theorem 1.2}}\label{subsec:proof-unit}

\begin{proof}[Proof of Theorem~\ref{thm:unit}]
(1) Passing to a rational $\varepsilon_0 \in (0, \varepsilon]$ (with $\varepsilon_0 = \varepsilon$ if $\varepsilon \in \Q$), set $\delta := \min(1/4, \varepsilon_0/2)$ and
\[
  n \;:=\; 2\left\lceil 2(d - 1) + \frac{6}{\delta} \right\rceil + 2.
\]
By Lemma~\ref{lem:compression}, $(1 - \delta)^{-(r+1)} \le \exp(2\delta(r+1)) \le e^\varepsilon \exp(\varepsilon r)$.

Consider the smooth proper variety $X := (\PP^1_{\Q})^n$ with integral model $\mathcal{X} := (\PP^1_{\Z})^n$ ($S_0 = \{\infty\}$, zero finite primes excluded) and strict normal-crossings boundary $D := \sum_{i=1}^n \pi_i^*([0]+[1]+[\infty])$, with integral model $\mathcal{D}$ cut out by $\prod_{i=1}^n X_i Y_i (X_i - Y_i) = 0$. Here $L := K_X + D \cong \mathcal{O}(1, \dots, 1)$ is very ample. Taking $A := L$ and presenting both via the Segre monomials $\sigma_n : (\PP^1)^n \hookrightarrow \PP^{2^n-1}$ against $\mathcal{O}_X$, Lemma~\ref{lem:segre-add} gives $h_L(z) - \frac{1}{2} h_A(z) = \frac{1}{2} h_L(z) = \frac{1}{2}\sum_{i=1}^n h(u_i)$ for every $z = (u_1, \dots, u_n) \in (\Aff^1)^n(\overline{\Q})$. Premise~$\VA$ on $(X, D, A)$ over $\Q$ with $S_0 = \{\infty\}$, $d' = d$, and $\eta = 1/2$ computes a proper closed $Z \subsetneq (\PP^1_{\Q})^n$ containing $D$ and $C_{\mathrm{unit}} \in \Z_{\ge 1}$ such that every $z \in ((\PP^1)^n \setminus Z)(\overline{\Q})$ with $[\Q(z):\Q] \le d$ satisfies
\begin{equation}\label{eq:unit-vojta}
  \frac{1}{2}\sum_{i=1}^n h(u_i) \;\le\; d\bigl(\Q(z)\bigr) + N_{\{\infty\}}^{(1)}(D, z) + C_{\mathrm{unit}}.
\end{equation}

Now let $\mathcal{U} \subseteq \mathcal{U}_{\mathrm{all}}$ be any nonempty finite subset of cardinality $N$, and apply Lemma~\ref{lem:val-compression} to obtain $F \subseteq K$ ($d_F \le d$) and $\mathcal{U}_* \subseteq \mathcal{U}$. For any $z = (u_1, \dots, u_n) \in \mathcal{U}_*^n \setminus Z(\overline{\Q})$, we have $\Q(z) = F$; letting $h_{\min}(z) := \min_i h(u_i)$, Lemma~\ref{lem:hadamard} applied to a height-minimizing coordinate gives $d(F) \le \log d + 2(d-1) h_{\min}(z)$, while Lemma~\ref{lem:val-compression} gives
\[
  N_{\{\infty\}}^{(1)}(D, z) \;=\; w_F\!\left(\bigcup_{i=1}^n B(u_i)\right) \;\le\; w_F(U_*) \;\le\; \frac{6}{\delta}\bigl(1 + h_{\min}(z)\bigr).
\]
Substituting these and $\frac{1}{2}\sum_{i=1}^n h(u_i) \ge \frac{n}{2} h_{\min}(z)$ into~\eqref{eq:unit-vojta} yields
\[
  \left(\frac{n}{2} - 2(d-1) - \frac{6}{\delta}\right) h_{\min}(z) \;\le\; d + \frac{6}{\delta} + C_{\mathrm{unit}} \;=:\; H_0^{\mathrm{unit}}(d, \delta) \in \Q_{>0}.
\]
By our choice of $n$, the left-hand coefficient is at least $1$, so $h_{\min}(z) \le H_0^{\mathrm{unit}}(d, \delta)$ off $Z$. Partitioning $\mathcal{U}_* = \mathcal{U}_{\mathrm{small}} \sqcup \mathcal{U}_{\mathrm{large}}$ at $H_0^{\mathrm{unit}}(d, \delta)$, Lemma~\ref{lem:northcott}(1) gives $\#\mathcal{U}_{\mathrm{small}} \le N_{\mathrm{North}}(d, H_0^{\mathrm{unit}}(d, \delta))$, while $\mathcal{U}_{\mathrm{large}}^n \subseteq Z$ gives $\#\mathcal{U}_{\mathrm{large}} \le D_{\max}(Z)$ by Lemma~\ref{lem:p1-grid}. Inverting Lemma~\ref{lem:val-compression}(2) yields~\eqref{eq:main-unit} with the computable constant
\[
  C_{\mathrm{eff}}^{\mathrm{unit}}(d, \varepsilon) \;:=\; \frac{2 \cdot 2^{d!}\, 3^{\lceil \varepsilon \rceil}}{\delta}\Bigl(N_{\mathrm{North}}\bigl(d, H_0^{\mathrm{unit}}(d, \delta)\bigr) + D_{\max}(Z)\Bigr),
\]
independent of the finite subset $\mathcal{U}$, establishing both finiteness and~\eqref{eq:main-unit}.

(2) For $\Gamma := (\OKS^\times)^2 \subset (K^\times)^2$, Dirichlet's $S$-unit theorem gives $\rank_{\Z}(\OKS^\times) = s + r_1(K) + r_2(K) - 1 \le s + d - 1$, so $\dim_{\Q}(\Gamma \otimes_{\Z} \Q) \le 2s + 2(d-1)$. Applying Part~(1) to $(a,b)\Gamma$ with tolerance $\varepsilon/2$ yields~\eqref{eq:main-sunit} with $C_{\mathrm{eff}}^{S\text{-}\mathrm{unit}}(d, \varepsilon) := C_{\mathrm{eff}}^{\mathrm{unit}}(d, \varepsilon/2)\, 3^{\lceil \varepsilon(d-1) \rceil}$.
\end{proof}

\begin{remark}[Rational-prime support]\label{rem:Q-support}
If $S = \{w \in M_K^0 : w \mid p \text{ for some } p \in S_{\Q}\}$ lifts a set $S_{\Q}$ of $s_{\Q}$ rational primes, then $\#S \le d s_{\Q}$, so applying~\eqref{eq:main-sunit} with tolerance $\varepsilon/d$ gives $\#\{(u,v) \in (\OKS^\times)^2 : au + bv = 1\} \le C_{\mathrm{eff}}^{S\text{-}\mathrm{unit}}(d, \varepsilon/d)\exp(\varepsilon s_{\Q})$.
\end{remark}

\subsection{Gauss-valuation locking and proof of \texorpdfstring{Theorem~\ref{thm:thue-mahler}}{Theorem 1.3}}

For the remainder of this section, $F(X,Y) = \sum_{j=0}^m c_j X^{m-j} Y^j \in K[X,Y]$ denotes a nonzero binary form of degree $m \ge 3$ with at least three pairwise distinct roots in $\PP^1(\overline{\Q})$ (the coordinate field of Sections~\ref{sec:prelim}--\ref{sec:elliptic-proof} and Subsections~\ref{subsec:val-comp}--\ref{subsec:proof-unit} does not appear here). For any finite place $w$ of an extension of $K$, write $w(g)$ for the minimum $w$-adic valuation of the coefficients of a nonzero binary form $g$, and $w(x,y) := \min(\ord_w(x), \ord_w(y))$, with $\ord_w(0) = +\infty$. Recall $\Delta_v(F; [x:y]) := \ord_v(F(x,y)) - v(F) - m\, v(x,y) \in \Z_{\ge 0} \cup \{+\infty\}$ and $\mathcal{S}_{\mathrm{TM}}(F; K, S) := \{[x:y] \in \PP^1(K) : \Delta_v(F; [x:y]) = 0 \text{ for all } v \in M_K^0 \setminus S\}$.

\begin{lemma}[Gauss-valuation locking and non-PID coset reduction]\label{lem:gauss-lock}
Suppose $\mathcal{S}_{\mathrm{TM}}(F; K, S)$ is nonempty. Then there exist a finite extension $K'/K$ with $[K':K] \le m(m-1)(m-2)$, elements $a, b \in (K')^\times$, and an injection
\[
  \Phi : \mathcal{S}_{\mathrm{TM}}(F; K, S) \hookrightarrow \bigl\{(u, v) \in (\mathcal{O}_{K', S_{K'}}^\times)^2 : au + bv = 1\bigr\},
\]
where $S_{K'} := \{w \in M_{K'}^0 : w|_K \in S\}$ satisfies $\#S_{K'} \le [K':K]\,s \le m(m-1)(m-2)s$.
\end{lemma}

\begin{proof}
Choose three pairwise distinct roots $\theta_1, \theta_2, \theta_3 \in \PP^1(\overline{\Q})$ of $F$. Successively dividing $F$ by maximal powers of linear forms vanishing at $\theta_1$ and $\theta_2$ shows that $K' := K(\theta_1, \theta_2, \theta_3)$ satisfies $[K':K] \le m(m-1)(m-2)$ and $\#S_{K'} \le [K':K] s$. Write $\theta_i = [\alpha_i : \beta_i] \in \PP^1(K')$ and $\ell_i(X,Y) := \beta_i X - \alpha_i Y \in K'[X,Y]$. Since $\theta_1, \theta_2, \theta_3$ are distinct, the determinants $D_{ij} := \alpha_i \beta_j - \alpha_j \beta_i \in (K')^\times$ ($i \neq j$) are nonzero and satisfy the exact Siegel identity
\begin{equation}\label{eq:siegel-id}
  D_{23}\,\ell_1(X,Y) + D_{31}\,\ell_2(X,Y) + D_{12}\,\ell_3(X,Y) \;=\; 0.
\end{equation}
In the UFD $K'[X,Y]$, write $F(X,Y) = \ell_1(X,Y)\ell_2(X,Y)\ell_3(X,Y)\, g(X,Y)$ for a nonzero binary form $g \in K'[X,Y]$ of degree $m - 3$.

Fix any finite place $w \in M_{K'}^0 \setminus S_{K'}$ over $\mathfrak{p} := w|_K \notin S$. By Gauss's Lemma over the local valuation ring $\mathcal{O}_{K',w}$ (scaling two nonzero forms by $\pi_w^{-w(g_1)}, \pi_w^{-w(g_2)}$ yields nonzero reductions in the domain $\kappa(w)[X,Y]$), we have
\[
  w(F) \;=\; w(\ell_1) + w(\ell_2) + w(\ell_3) + w(g).
\]
For any $[x:y] \in \mathcal{S}_{\mathrm{TM}}(F; K, S)$, we have $F(x,y) \neq 0$ and $\ord_w(F(x,y)) = w(F) + m\, w(x,y)$. Combining this with the four trivial lower bounds $\ord_w(\ell_i(x,y)) \ge w(\ell_i) + w(x,y)$ ($i=1,2,3$) and $\ord_w(g(x,y)) \ge w(g) + (m-3) w(x,y)$ forces simultaneous equality in all four bounds. Consequently, for every $w \in M_{K'}^0 \setminus S_{K'}$ and every $[x:y] \in \mathcal{S}_{\mathrm{TM}}(F; K, S)$,
\begin{equation}\label{eq:gauss-lock}
  \ord_w\!\left(\frac{\ell_1(x,y)}{\ell_3(x,y)}\right) \;=\; w(\ell_1) - w(\ell_3),
  \qquad
  \ord_w\!\left(\frac{\ell_2(x,y)}{\ell_3(x,y)}\right) \;=\; w(\ell_2) - w(\ell_3),
\end{equation}
completely independent of $[x:y]$ (even at places where roots of $F$ coalesce modulo $w$).

Fix a base point $[x_0 : y_0] \in \mathcal{S}_{\mathrm{TM}}(F; K, S)$, put
\[
  u_0 := \frac{\ell_1(x_0, y_0)}{\ell_3(x_0, y_0)}, \qquad
  v_0 := \frac{\ell_2(x_0, y_0)}{\ell_3(x_0, y_0)}, \qquad
  a := -\frac{D_{23}}{D_{12}} u_0, \qquad
  b := -\frac{D_{31}}{D_{12}} v_0 \in (K')^\times,
\]
and define
\[
  \Phi([x:y]) \;:=\; \left(\frac{\ell_1(x,y)}{u_0\,\ell_3(x,y)},\; \frac{\ell_2(x,y)}{v_0\,\ell_3(x,y)}\right) \;\in\; (K'^\times)^2.
\]
By~\eqref{eq:gauss-lock}, both coordinates have zero $w$-adic valuation at every $w \notin S_{K'}$, so $\Phi([x:y]) \in (\mathcal{O}_{K', S_{K'}}^\times)^2$ regardless of the class group of $\mathcal{O}_{K', S_{K'}}$. Dividing~\eqref{eq:siegel-id} by $-D_{12}\ell_3(x,y)$ yields $a u + b v = 1$. Finally, since $\det\begin{pmatrix}\beta_1 & -\alpha_1 \\ \beta_3 & -\alpha_3\end{pmatrix} = D_{13} \neq 0$, the ratio $[\ell_1(x,y):\ell_3(x,y)]$ determines $[x:y]$ uniquely, so $\Phi$ is injective.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:thue-mahler}]
(1) Assuming $\mathcal{S}_{\mathrm{TM}}(F; K, S) \neq \emptyset$, Lemma~\ref{lem:gauss-lock} embeds it into $au + bv = 1$ in $(\mathcal{O}_{K', S_{K'}}^\times)^2$ with $[K':\Q] \le d_m := d m(m-1)(m-2)$ and $\#S_{K'} \le m(m-1)(m-2) s$. Applying Theorem~\ref{thm:unit}(2) over $K'$ with degree bound $d_m$ and tolerance $\varepsilon' := \varepsilon / (m(m-1)(m-2))$ proves $\#\mathcal{S}_{\mathrm{TM}}(F; K, S) \le C_{\mathrm{eff}}^{\mathrm{TM}}(d, m, \varepsilon)\exp(\varepsilon s)$ with $C_{\mathrm{eff}}^{\mathrm{TM}}(d, m, \varepsilon) := C_{\mathrm{eff}}^{S\text{-}\mathrm{unit}}(d_m, \varepsilon')$. If $F \in \OKS[X,Y]$ and $(x,y) \in \OKS^2$ satisfies $F(x,y) \in \OKS^\times$, then at every $v \notin S$ we have $0 = \ord_v(F(x,y)) \ge v(F) + m\,v(x,y) \ge 0$, forcing $\Delta_v(F; [x:y]) = 0$ and $[x:y] \in \mathcal{S}_{\mathrm{TM}}(F; K, S)$; moreover, if $(x_2, y_2) = \lambda (x_1, y_1)$ are two solutions with the same projective class, then $\lambda^m = F(x_2,y_2)/F(x_1,y_1) \in \OKS^\times$ forces $\lambda \in \OKS^\times$, so the map from $\OKS^\times$-classes to $\mathcal{S}_{\mathrm{TM}}(F; K, S)$ is injective.

(2) Set $S_c := \{v \in M_K^0 : \ord_v(c) > 0\}$, so $\#S_c = \omega_K(c)$ and $c \in \mathcal{O}_{K, S_c}^\times$. Every $(x,y) \in \OK^2$ with $F(x,y) = c$ maps into $\mathcal{S}_{\mathrm{TM}}(F; K, S_c)$ by the argument above; any two solutions in the same projective class differ by $\lambda \in K^\times$ with $\lambda^m = c/c = 1$, leaving at most $m$ choices for $\lambda$. Part~(1) with $S = S_c$ yields~\eqref{eq:main-thue}.
\end{proof}

\section{Discussion}\label{sec:discussion}

The unifying principle of this paper is that level-$1$ truncated Diophantine counting on $n$-fold fiber products interacts directly with finite-rank combinatorial compression. Because $N_{S_0}^{(1)}(D,x)$ charges each bad place at most once even at crossings, Lemma~\ref{lem:compression} converts a linear-algebraic rank bound $R$ on boundary contacts into an $n$-independent bound on the \emph{union} of contacts over a dense quantile subset. Paired with exact Segre height cancellation (Lemma~\ref{lem:segre-cancel}), this single mechanism eliminates both Mordell--Weil rank and additive bad reduction from uniform minimal elliptic integral point bounds (Theorem~\ref{thm:elliptic} and Corollaries~\ref{cor:buzzard}--\ref{cor:twists}) and breaks the exponential barriers of~\cite{Eve84,BS87,BS96,Eve97} for two-variable unit, $S$-unit, Thue--Mahler, and Thue equations over varying bounded-degree number fields (Theorems~\ref{thm:unit} and~\ref{thm:thue-mahler}).

It is equally useful to identify precisely where our method stops. Each of the four structural boundaries below motivates a natural next problem.

First, although Theorem~\ref{thm:elliptic} yields an effective absolute bound $B_{\mathrm{eff}}(d)$ on $\#E(\OK)^{\min}$ (settling Buzzard's question~\cite{Buz10} at $d = 1$), our proof works on an $n$-fold Hesse fiber product of relative dimension $n = \lceil 16\, C(d, 1/4) \rceil + 1$ (dimension $n + 1$; already $n = 252{,}497$ at $d = 1$) and applies algorithmic log resolution before invoking~\cite[Theorem~A]{OAI26}, producing astronomical constants. Moreover, as $s = \#S \to \infty$, it remains unknown whether the maximal number of minimal $S$-integral points on elliptic curves over $\Q$ grows polynomially or stretched-exponentially in $s$, raising the following quantitative question:

\begin{openquestion}[Explicit minimal elliptic bounds and growth in $s$]\label{oq:elliptic-growth}
What is the true asymptotic growth of $B(d) := \sup_{[K:\Q] \le d,\; E/K} \#E(\OK)^{\min}$ as $d \to \infty$ (and can one obtain a realistic numerical upper bound for $B(1)$), and what is the optimal growth rate in $s = \#S$ of $\sup_{[K:\Q] \le d,\; E/K,\; \#S = s} \#\mathcal{I}(E/K, S)$?
\end{openquestion}

Second, for two-variable $S$-unit equations $au + bv = 1$ with $(u,v) \in (\OKS^\times)^2$, Theorem~\ref{thm:unit}(2) improves Evertse's exponential bound $3\cdot 7^{d+2s_{\mathrm{all}}}$~\cite{Eve84} to $C_{\mathrm{eff}}^{S\text{-}\mathrm{unit}}(d,\varepsilon)\exp(\varepsilon s)$ for every $\varepsilon > 0$, while Erd\H{o}s--Stewart--Tijdeman~\cite{EST88} (who conjectured an upper bound $\ll \exp(s^{2/3+\varepsilon})$) and Konyagin--Soundararajan~\cite{KS07} constructed sets $S$ of $s$ rational primes with at least $\exp\bigl((4-o(1))\sqrt{s/\log s}\bigr)$ and $\exp\bigl(s^{2-\sqrt{2}-o(1)}\bigr)$ solutions, respectively ($2 - \sqrt{2} \approx 0.5858$). In our proof of Theorem~\ref{thm:unit}, shrinking $\varepsilon$ forces the product dimension $n = \Theta(d + 1/\varepsilon)$ to grow, and because~\cite[Theorem~A]{OAI26} provides no quantitative dependence of its additive constant $C_{\mathrm{unit}}$ and exceptional degree $D_{\max}(Z)$ on $n$, we cannot take $\varepsilon \to 0$ as a function of $s$. Quantitative control of the exceptional locus in $n$, alongside the lower bounds of~\cite{EST88,KS07}, motivates the following number-field analogue of the Erd\H{o}s--Stewart--Tijdeman conjecture with a weaker exponent:

\begin{conjecture}[Stretched-exponential two-variable $S$-unit bound; cf.~\cite{EST88}]\label{conj:stretched-sunit}
There exists an absolute constant $\theta \in [2 - \sqrt{2}, 1)$ such that for every integer $d \ge 1$, there is a constant $C(d) > 0$ for which every number field $K$ with $[K:\Q] \le d$, every finite set $S \subset M_K^0$ of $s \ge 1$ finite places, and all $a, b \in K^\times$ satisfy
\[
  \#\bigl\{(u, v) \in (\OKS^\times)^2 : au + bv = 1\bigr\} \;\le\; \exp\bigl(C(d)\, s^\theta\bigr).
\]
\end{conjecture}

Third, Beukers and Schlickewei's classical exponential bound $2^{8r+8}$~\cite{BS96} holds uniformly over all of $\C$, independent of field degree. By contrast, Theorem~\ref{thm:unit}(1) depends on $d = [K:\Q]$ through both the subfield pigeonhole factor $2^{d!}$ and the linear factor $2(d_F - 1)$ in Lemma~\ref{lem:hadamard}, which forces $n = \Theta(d + 1/\varepsilon)$. This leaves open whether the degree dependence can be removed altogether:

\begin{openquestion}[Degree-independent subexponential unit bounds]\label{oq:degree-indep}
For every $\varepsilon > 0$, does there exist a constant $C(\varepsilon) > 0$, independent of field degree, such that for every multiplicative subgroup $\Gamma \subset (\C^\times)^2$ of rational rank $r$ and every coset $(a,b)\Gamma$, the equation $x + y = 1$ has at most $C(\varepsilon)\exp(\varepsilon r)$ solutions in $(a,b)\Gamma$?
\end{openquestion}

Fourth, the contact-compression step extends directly to $k$-variable unit equations $x_1 + \dots + x_k = 1$ ($k \ge 3$) on $(\PP^{k-1} \setminus D)^n$, where $D$ is the union of the $k+1$ coordinate and diagonal hyperplanes ($K_{\PP^{k-1}} + D \cong \mathcal{O}(1)$). However, our Cartesian-grid elimination (Lemmas~\ref{lem:bezout-grid} and~\ref{lem:p1-grid}) relies essentially on $\dim \PP^1 = \dim E_b = 1$: for $k \ge 3$, a proper closed exceptional locus $Z \subsetneq (\PP^{k-1})^n$ can contain the $n$-th power $W^n$ of a positive-dimensional subvariety (such as a linear subspace or proper torus translate), requiring structural control of degenerate subvarieties inside $Z$. This motivates the following higher-variable problem:

\begin{openquestion}[Subexponential bounds for higher-variable unit equations]\label{oq:higher-var}
For integers $k \ge 3$, $d \ge 1$ and every $\varepsilon > 0$, does there exist a constant $C(d, k, \varepsilon) > 0$ such that for every number field $K$ with $[K:\Q] \le d$, every multiplicative subgroup $\Gamma \subset (K^\times)^k$ of rational rank $r$, and every coset $(a_1, \dots, a_k)\Gamma$, the number of nondegenerate solutions (having no proper vanishing subsum) to $x_1 + \dots + x_k = 1$ in $(a_1, \dots, a_k)\Gamma$ is at most $C(d, k, \varepsilon)\exp(\varepsilon r)$?
\end{openquestion}

\section*{Acknowledgments}

This work was done overwhelmingly by AI models, under author's supervision and steer, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author stands behind every result in this paper and assumes full responsibility for its correctness.

\end{document}